\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\DeclareFontFamily{U}{msb}{}
\DeclareFontShape{U}{msb}{m}{n}{<-> msbm10}{}
\DeclareFontFamily{U}{msa}{}
\DeclareFontShape{U}{msa}{m}{n}{<-> msam10}{}
\DeclareMathSizes{10.95}{10.95}{8}{6}
\DeclareMathSizes{10}{10}{8}{6}
\DeclareMathSizes{9}{9}{8}{6}
\DeclareMathSizes{8}{8}{6}{6}
\calclayout
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={A Lindemann-type measure for Böttcher values},
  pdfsubject={Transcendence measures in arithmetic dynamics},
  pdfkeywords={Böttcher coordinates, polynomial orbits, transcendence measures, multiplicative independence, dynamical Bogomolov}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{problem}[theorem]{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\title[A Lindemann-type measure for B\"ottcher values]{A Lindemann-type measure\\
for B\"ottcher values}

\author{Sean Litsey}
\email{sean.litsey.math@gmail.com}

\date{December 20, 2026}
\begin{document}
\begin{abstract}
Let $f,g$ be monic polynomials of a common degree $d\ge2$ with
algebraic coefficients, neither affinely conjugate to a power map or
a signed Chebyshev polynomial. We obtain Mahler-type measures for B\"ottcher values and identify a limitation of the resulting common-argument value estimate. Let
$a,b$ be algebraic numbers whose orbits escape to infinity and whose
orbit pair is Zariski dense in the affine plane. Let $w,v$ be values of
the B\"ottcher coordinates compatible with the escaping orbits. For
integers $m,n$ not both zero and every nonzero algebraic $\beta$ of
degree $\Delta$ we prove, for positive values,
$\log|w^mv^n-\beta|\ge-C(2+|m|+|n|+h(\beta))^{9}\Delta^{36}$
with $C$ effective. For arbitrary values the two exponents increase
by $\log_2 d$ and $4\log_2 d$. The proof rests on an effective escape
estimate for orbits of split polynomial maps along plane curves. We
extend the measure to products of several values, to maps of different
degrees when one class of multiplicatively dependent degrees is active. For inverse values at positive rational powers of a B\"ottcher value, with a positive algebraic multiplier, we characterize the algebraic cases and give a measure in the remaining cases under the stated exterior-chart hypotheses. For the inverse coordinates at a common argument we bound the order at infinity of a polynomial test by a power of its degree with the optimal exponent, using a multiplicity estimate of Zorin. This gives a value estimate when the argument is large compared with the test. The threshold depends on the test, so the estimate gives no independence assertion for unrestricted tests at a fixed argument.
For inverse coordinates of nonexceptional maps of the same degree with no common polynomial semiconjugacy of iterates, fix an argument $a$ in their common exterior domain. If the argument is algebraic and there are two maps, we prove that every nonzero polynomial relation with algebraic coefficients between their values at $a^{d^j}$ has projective height at least $c\,d^{2j}$ for large $j$, with no restriction on its degree or its field of coefficients. If $s$ values at $a$ are minimally dependent, the minimum degree and the infimum of the projective heights of a relation at $a^{d^j}$ have the orders $d^{(s-1)j}$ and $d^{sj}$, and one irreducible equation minimizes the degree and attains the optimal height order. The height bound rests on the
dynamical Bogomolov theorem of Ghioca, Nguyen and Ye. We isolate the
estimate at explicit algebraic points that would settle Nguyen's
question on the independence of two such values.
\end{abstract}
\maketitle

\section{Introduction}
Let $f$ be a monic polynomial of degree $d\ge2$. Near infinity there
is a unique germ $\phi_f(z)\sim z$ with
$\phi_f(f(z))=\phi_f(z)^d$. It is the B\"ottcher coordinate of $f$ and
conjugates $f$ to the power map. For $f$ with algebraic coefficients, Becker and Bergweiler
\cite[Theorem~2]{BB} showed that $\phi_f(a)$ is transcendental at
algebraic arguments $a$ of sufficiently large modulus when $f$ is
nonexceptional. This extends to algebraic points on escaping orbits:
every compatible branch value at $a$ has a $d^m$-th power equal to the
exterior value at a sufficiently late iterate $f^{\circ m}(a)$. Nguyen \cite{Ng} and Xie \cite{Xi} proved that an
algebraic product of integer powers of such values is a root of
unity under suitable hypotheses. We prove a quantitative version. It bounds from below the distance from
$w^mv^n$ to every algebraic number, uniformly in the integer
exponents and in the algebraic number.

We first prove measures for products of B\"ottcher values along escaping orbits (Theorem~\ref{measure} and its extensions). For inverse coordinates at a common argument, an optimal order bound yields a value estimate when the argument is large compared with the test (Theorem~\ref{inverseorder}). At a fixed algebraic argument, the value estimate has a precise limitation. A relation at the fixed argument persists along the forward orbit. For a minimally dependent list, Theorem~\ref{fixlist} determines the optimal orders of degree and height on that orbit. Even the defining equation exceeds the threshold of the common-argument value estimate. Theorem~\ref{fixpair} gives the height bound for pairs at algebraic arguments. Problem~\ref{pairproblem} reformulates the pair independence question.

The title refers to Lindemann's theorem, with $\phi_f$ in the role of
the exponential function. The statement itself, a lower bound for a
product of integer powers uniform in the exponents, is closer to
Baker's theorem on linear forms in logarithms \cite{BW,Matveev}.

\subsection{The measure for two values}
We regard $\Qbar$ as a subfield of $\C$. Let $f,g\in\Qbar[X]$ be
monic of the same degree $d\ge2$. For $a,b\in\Qbar$ write
\[
              x_j=f^{\circ j}(a),\qquad y_j=g^{\circ j}(b).
\]
Suppose that both orbits escape, that is $|x_j|,|y_j|\to\infty$.
For $\pi=f,g$ the normalized B\"ottcher coordinate at infinity
is the unique germ satisfying
\[
       \phi_\pi(z)\sim z,\qquad \phi_\pi(\pi(z))=\phi_\pi(z)^d.
\]
Fix an index $\kappa$ such that $x_\kappa$ and $y_\kappa$ lie in
invariant exterior domains of $\phi_f$ and $\phi_g$. Take any
$w,v\in\C$ with
\begin{equation}\label{values}
             w^{d^\kappa}=\phi_f(x_\kappa),\qquad
             v^{d^\kappa}=\phi_g(y_\kappa).
\end{equation}
The functional equation gives $\phi_f(x_j)=w^{d^j}$ and
$\phi_g(y_j)=v^{d^j}$ for all $j\ge \kappa$, and $|w|,|v|>1$. For real
coefficients and real orbits tending to $+\infty$ the positive
roots $w=\phi_f(a)$ and $v=\phi_g(b)$ are the usual choice.

Write $C_d(z+z^{-1})=z^d+z^{-d}$ for the Chebyshev polynomial
in monic normalization. We call a polynomial \emph{exceptional}
if it is affinely conjugate over $\C$ to $X^d$ or $\pm C_d$.
For algebraic coefficients this is equivalent to conjugacy over
$\Qbar$. Indeed the equations for the translation, the slope
and its inverse have algebraic coefficients. The Nullstellensatz
gives the assertion. Write $h$ for the absolute logarithmic Weil
height. For polynomials we use the projective height of the
coefficient vector.

\begin{theorem}\label{measure}
Suppose that neither $f$ nor $g$ is exceptional and that
$\{(x_j,y_j):j\ge0\}$ is Zariski dense in the affine plane.
For $(m,n)\in\Z^2\setminus\{(0,0)\}$ and
$\beta\in\Qbar^\times$ put
\[
 T=2+|m|+|n|+h(\beta),\qquad \Delta=[\Q(\beta):\Q],\qquad
 \delta=\log_2 d .
\]
There is an effective constant $C>0$ depending only on
$f,g,a,b$ and $\kappa$ such that the following holds.
\begin{enumerate}
\item If $w^{d^\kappa}$ and $v^{d^\kappa}$ are positive real numbers, then
\begin{equation}\label{main}
 \log|w^m v^n-\beta|\ge -C\,T^{9}\Delta^{36}.
\end{equation}
\item For arbitrary $w,v$ satisfying \eqref{values},
\begin{equation}\label{maincomplex}
 \log|w^m v^n-\beta|\ge -C\,T^{9+\delta}\Delta^{36+4\delta}.
\end{equation}
\end{enumerate}
\end{theorem}

Thus every such product is transcendental. In terms of the single
size $T+\Delta$ the exponent is $45$ in \eqref{main} and
$45+5\log_2 d$ in \eqref{maincomplex}. Part~(i) applies in
particular when $w,v>1$. Theorem~\ref{uniform} gives a version
uniform in the starting points. There $\Delta$ is replaced by
$[K(a,b,\beta):\Q](1+h(a)+h(b))$, where $K$ is the field of the
coefficients of $f$ and $g$.

The qualitative content of Theorem~\ref{measure} is known. Nguyen
\cite[Theorem~1.4]{Ng} shows that an algebraic product of integer
powers of such values is a root of unity, and Xie
\cite[Theorem~1.10]{Xi} determines the lattice of exponents for which
this happens. The measure is new. We know of no earlier measure of
multiplicative independence for values of nonlinear Mahler functions
under a non-monomial substitution.

\begin{remark}[The density hypothesis]\label{densityremark}
The hypothesis that the orbit pair is Zariski dense can be checked
as follows. Suppose $g=f$. By Medvedev and Scanlon
\cite[Theorem~6.24]{MS} the pair fails to be dense if and only if
for some $j\ge0$ and some nonconstant polynomial $u$ commuting with an
iterate of $f$ we have $f^{\circ j}(b)=u(f^{\circ j}(a))$ or
$f^{\circ j}(a)=u(f^{\circ j}(b))$. Vertical and horizontal lines
and isolated points cannot carry a tail of the orbit, because both
orbits escape. The argument is the one in Lemma~\ref{nondense}. For
$g\ne f$ the invariant curves are the images of such graphs under
semiconjugacies \cite[Theorem~6.26]{MS}. The density assumption cannot
be dropped. If $g=f$ and $b=f(a)$ in the exterior domain, the graph
$Y=f(X)$ contains the orbit, and $w^d v^{-1}=1$ for the positive values.
\end{remark}

\subsection{Mahler's method and related work}
Theorem~\ref{measure} belongs to Mahler's method. A Mahler function is
a series $F$ with a functional equation relating $F(z)$ and $F(Tz)$
for a monomial map $T$. For linear equations the theory is now
complete. It goes back to Mahler and is presented in the monograph of
Ku.~Nishioka \cite{NishLNM}. Adamczewski and Faverjon \cite{AF}
removed every restriction on the matrices. Nishioka, Tanaka and
Tanuma \cite{NTT} simplified their proofs. Measures are in
\cite{AF25} and, for the S-number property of values of
$q$-Mahler functions, in Wachs \cite{Wachs}. In each case the
equation is linear.

For nonlinear equations the known results restrict the degree of the
equation in the function. Let the substitution have degree $d$.
Miller \cite[Theorems~1 and~2]{Mi} and Becker--Landeck \cite[p.~60]{BL}
treat equations affine in the function. T\"opfer
\cite[Theorem~1]{Top95} gives measures of algebraic independence when
the degree in the function is small compared with $d$, and
\cite[Theorem~1]{Top98} gives zero estimates under a similar
restriction. Zorin \cite[Theorem~1]{Zor} gives measures for linear
systems over a polynomial substitution. Nishioka \cite[Theorem~1]{Nish94}
treats affine equations over several substitutions. Greuel
\cite[Theorem~1]{Greuel} proves algebraic independence of values of
functions satisfying implicit equations of Mahler type. He requires
$d>\max(\beta L,\deg_y P)$, where $\deg_yP$ is the degree of the
equation in the function at $z$. This excludes the equal-degree case.
Our equation is of this kind. The function $\phi_f(X)^m\phi_g(Y)^n$ is
raised to the $d$th power under $(X,Y)\mapsto(f(X),g(Y))$. The
equation is nonlinear, the two maps can differ, and its degree in the
function equals the degree of the substitution.

For a single function the equal-degree case is not excluded. Becker
\cite[Theorem~2 and Corollary~2]{Becker94} proves a zero estimate for
$F(p(z))=q(F(z))$ in characteristic zero without restriction on the
degree. He deduces a transcendence measure for a Böttcher function at an
algebraic point. We compare it with our Proposition~\ref{singlevalue}
in Section~\ref{single}. We know of no such result for several
functions. Becker's earlier criterion \cite[p.~112]{Becker93} concerns
$P(z,F(z),F(Tz))=0$. Here $T$ is algebraic over $\Q(z)$ and
meromorphic on a forward-invariant neighborhood of a fixed point
$\omega$ of order $k$. Write $h(T),d(T)$ for the degrees in $z,w$ of
the irreducible polynomial equation of $w=Tz$, and $h_w(P),d_w(P)$
for the degrees of $P(z,u,w)$ in $u,w$. The criterion assumes that
$F$ is holomorphic there, is transcendental over $\C(z)$ and has
algebraic expansion coefficients, and that $P$ has algebraic
coefficients. It gives transcendence of $F(\alpha)$ at an algebraic
argument $\alpha$ whose orbit tends to $\omega$, avoids $\omega$ and
$\infty$, and satisfies
$P(T^{\circ m}\alpha,F(T^{\circ m}\alpha),w)\not\equiv0$ for all
$m\ge0$, provided
\[
 h(T)\max\{h(T),h_w(P)\}(d(T)d_w(P))^2<k^3.
\]

For a monic nonexceptional $f$ with algebraic coefficients set
$f^*(u)=u^df(1/u)$. At the fixed point $0$ the reciprocal direct
chart $F(t)=1/\phi_f(1/t)$ has $T(t)=t^d/f^*(t)$ and $P=w-u^d$.
The reciprocal inverse chart $F(t)=1/\psi_f(1/t)$ has $T(t)=t^d$
and $P=wf^*(u)-u^d$. Both charts are holomorphic with algebraic
Taylor coefficients by Section~\ref{local}, and their transcendence
follows from \cite[Theorem~1]{BB}. Orbits from a sufficiently small
punctured disk tend to $0$ without meeting it. The specialized
coefficient of $w$ is $1$ or $f^*(F(t))$, which is nonzero near
$0$. In both cases $k=d$, $h(T)=h_w(P)=d$ and $d(T)=d_w(P)=1$,
so the inequality is $d^2<d^3$.

For the Poincar\'e equation $F(z)=p(F(z/\lambda))$ with
$|\lambda|>1$ and $\deg p=d$, the substitution $T(z)=z/\lambda$
has $k=1$ and $P=u-p(w)$ gives left side $d^2$. Becker's degree
criterion therefore fails for this substitution \cite{LitPoinc}.

The role of a zero estimate is played here by a vanishing theorem.
Masser \cite{Masser82} proved that a nonzero power series cannot vanish
at all large points of the orbit of an algebraic point under a monomial
map unless a monomial relation holds along an arithmetic progression. Ku.~Nishioka
\cite{Nish96} gave a new proof. Nishioka, Tanaka and Tanuma \cite{NTT}
refine it for polynomials and a single transformation.
Proposition~\ref{escapeprop} is an effective vanishing estimate in
this spirit for polynomial maps acting on each coordinate. A
polynomial of degree $r$ and height $H$ cannot vanish at every orbit
point in an explicit window. The invariant subvarieties of split
polynomial maps are described by Medvedev and Scanlon \cite{MS}. For
a fixed target and a fixed curve there are gap principles and
descriptions of returns
\cite{BGKT,GN,GNY1,GNY2,SY}. Goel \cite{Goel} proves that two rational maps
whose forward orbits have infinite intersection have a common
iterate. These results are not effective in a varying curve.

The dynamics enter through Becker and Bergweiler \cite{BB}, Nguyen
\cite{Ng}, Xie \cite{Xi} and Medvedev, Nguyen and Scanlon \cite{MNS}.
The last prove algebraic independence of Mahler functions of
nonexceptional polynomial type for multiplicatively independent
substitutions. Pakovich \cite{Pak} describes the algebraic curves
relating two B\"ottcher functions by semiconjugacy diagrams. This is
the form of the hypothesis \eqref{noconj} below. Saleh \cite{Saleh} interprets the Becker--Bergweiler value theorem as a
Lindemann-type theorem for the inverse chart and proves an
Ax--Lindemann--Weierstrass analogue for disconnected Julia sets
\cite[Corollary~1.16]{Saleh}. His Ax--Schanuel formulation is
\cite[Conjecture~1.12]{Saleh}. For one nonexceptional polynomial the
functional bound is proved for pairs of nonconstant input germs with
nonspecial outputs in \cite[Theorem~1.2]{LitAS}. The stronger
Riemann-surface result \cite[Theorem~1.1]{LitAS} assumes nonspecial
outputs and meromorphic inputs on a connected surface, with a common
point where all inputs are holomorphic and in the chart domain and
each input attaining modulus greater than one somewhere on the
surface. In \cite[Section~1.5]{LitAS} the inverse chart is written \(\Psi(w)=\psi_f(1/w)\), and the conclusions there concern analytic germs. Section~\ref{fixsec} studies relations
among values at a fixed argument.

\subsection{Further results}
\emph{Several values.} Let $f_1,\ldots,f_n$ be nonexceptional monic
polynomials of a common degree over a number field, with a Zariski
dense escaping orbit in $\mathbb A^n$ and compatible values $w_i$ greater
than one. For integer vectors $m\ne0$ and
$T_n=2+\|m\|_1+\Delta+h(\beta)$, Theorem~\ref{nvalues} gives
$\log|\prod_i w_i^{m_i}-\beta|\ge -C\,T_n^{A_n}$
with an explicit exponent $A_n$. Theorem~\ref{ncomplex} allows
arbitrary phases.

\emph{Different degrees.} For maps of different degrees we group the
indices into classes of multiplicatively dependent degrees. Xie's
product decomposition gives a lattice of exponent vectors for which the
product is a root of unity. When one class is active, we prove the
measure with the exponents of the equal-degree case
(Proposition~\ref{oneclass}). Several active classes and
multiplicatively independent degrees at fixed starts are not covered.

\emph{Inverse values at a common argument.} Let
$\psi_f=\phi_f^{-1}$ be the inverse of the B\"ottcher coordinate near
infinity. The value $\psi_f(z)$ at a large argument $z$ is the point
whose coordinate is $z$. Theorem~\ref{inverseorder} concerns $n$
nonexceptional monic maps $f_1,\ldots,f_n$ of a common degree over a
number field, no two of which have iterates semiconjugate to a common
polynomial. Let $P$ be a nonzero polynomial of degree at most $N$ and
put $A_P(t)=t^NP(\psi_1(1/t),\ldots,\psi_n(1/t))$. Then the order of
vanishing of $A_P$ at $0$ is at most $C(N+1)^n$, and the exponent $n$
is optimal. For $P$ with algebraic coefficients this gives a lower bound
for $|P(\psi_1(a),\ldots,\psi_n(a))|$ of the form
$\exp(-C(N+1)^n\log|a|)$ relative to $\|P\|\,|a|^N$, once $\log|a|$
exceeds a threshold that grows with the degree and height of $P$.
Neither the critical orbits nor the filled Julia sets are restricted.
The proof applies a multiplicity estimate of Zorin
\cite{ZorOrd} to a rational map of $\mathbb P^1\times\mathbb P^{n-1}$
and does not use Theorem~\ref{measure}. The result is not one at a
fixed argument (Section~\ref{fixedarg}).

\emph{Inverse values at rational powers.} Theorem~\ref{inversepowers}
concerns one nonexceptional map $f$ with real algebraic coefficients.
Let $x>0$ be an algebraic number in the exterior chart, put
$w=\phi_f(x)$, and let $\gamma>0$ be algebraic. Let $\vartheta=p/q$ be
a positive rational number and put $Y=\psi_f(\gamma w^\vartheta)$. Then
$Y$ is algebraic if and only if $\gamma=1$ and $\vartheta$ or
$1/\vartheta$ is the degree of a nonconstant monic polynomial
commuting with an iterate of $f$. In every other case
\[
 \log|Y-y|\ge-C\bigl(2+p+q+\Delta_y(1+h(y))\bigr)^{45}
\]
for every algebraic number $y$ of degree $\Delta_y$. The constant depends
on $f,x,\gamma$ and on compact ranges for $\vartheta$ and
$\gamma w^\vartheta$. The Gelfond--Schneider theorem concerns algebraic
irrational exponents, and these are not covered. The algebraicity criterion follows
from Nguyen and Medvedev--Scanlon. The measure is the new part. It
applies Theorem~\ref{uniform} to the images of $x$ and $y$ under a
common iterate of $f$. This is why that theorem is stated uniformly in
the starting points.

\subsection{Fixed arguments}\label{fixedarg}
Nguyen \cite{NgLocal} asks two questions at a fixed argument.
Question~6.1 asks whether the values $\psi_1(a),\ldots,\psi_n(a)$ of
the inverse coordinates are algebraically independent over $\Q$ for
every algebraic $a$ of large modulus, when the $f_i$ are as in
Theorem~\ref{inverseorder}. Question~6.2 asks for a criterion for the
algebraic independence of the forward functions $\phi_i$ over $\C(z)$,
and whether this independence implies algebraic independence of their
values at every sufficiently large common algebraic argument. We
settle neither. The one-map germ results in \cite{LitAS} concern several inputs of
a single inverse chart. Remark~\ref{fixarith} gives a relation for
two distinct maps at a complex argument, illustrating why germ
independence alone cannot exclude a relation upon specialization.
Section~\ref{fixsec} shows exactly where the order
bound stops for Question~6.1.

At a fixed argument $a$, Mahler's method works with the points
$a^{d^j}$, where $\psi_i(a^{d^j})=f_i^{\circ j}(\psi_i(a))$. A
polynomial relation at $a$ produces a relation at every $a^{d^j}$.
Theorem~\ref{fixpair} concerns two maps as in
Theorem~\ref{inverseorder} and an algebraic $a$ in the exterior domain
of their inverse coordinates. It
gives $c>0$ such that, for all large $j$, every nonzero polynomial over
$\Qbar$ vanishing at $(\psi_1(a^{d^j}),\psi_2(a^{d^j}))$ has projective
height at least $c\,d^{2j}$, with no restriction on its degree or its
field of coefficients. Theorem~\ref{fixlist} treats $n$ values that are
algebraically dependent while any $n-1$ of them are independent. Then
the minimum degree and the infimum of the projective heights of a relation at $a^{d^j}$ have
the orders $d^{(n-1)j}$ and $d^{nj}$, and one irreducible equation
minimizes the degree and attains the optimal height order. For a minimally dependent list, the right side of \eqref{inversethreshold} at the forward argument is at least a constant times \(D^{n(n-1)}\) for every relation, while its left side is \(D\log|a|\), where \(D=d^j\). The defining equation attains this order on the right (Remark~\ref{fixthreshold}). Thus this value estimate cannot exclude a relation by testing its forward images. Theorem~\ref{fixlist} does not use that $a$ is
algebraic. In Theorem~\ref{fixpair} the arithmetic of $a$ enters only
through the transcendence of the two values, proved by Becker and
Bergweiler.

The proofs use three ingredients. The first is that the generic degree
of the map from the locus of a relation at $a$ to the locus at $a^{d^j}$
stays bounded. For curves this is contained in a theorem of Saleh and
Yap \cite{SY}. We give a direct proof from Nguyen's functional
independence and extend it to hypersurfaces by slicing. The second is
the dynamical Bogomolov theorem of Ghioca, Nguyen and Ye
\cite{GNY1,GNY2}, which supplies many points of large height on the
image hypersurfaces. It is the deep input. The third is elementary.
The lexicographically initial coefficient of a product is the product of the initial coefficients of its factors. This retains the compulsory roots, which Jensen's formula counts without a charge for the remaining roots.

What remains is a separation estimate. In Section~\ref{fixgap} we
construct explicit algebraic points near $(\psi_1(a),\ldots,\psi_n(a))$,
of bounded height and of joint extension degree over $K(a)$ at most $d^{nj}$, at which the defining equation of a hypothetically minimally dependent list has modulus $|a|^{-d^j}d^{-j}$ up to a constant
factor. The product formula only bounds this modulus below by
$\exp(-c\,d^{nj})$. Problem~\ref{pairproblem} asks for a bound
$\exp(-(\log|a|-\delta)d^j)$ for two maps. It is equivalent to
Question~6.1 for pairs, and it puts that question in the form of a
separation problem for explicit algebraic points.

In Theorem~\ref{measure} this difficulty does not arise. We do not use a
zero estimate. We evaluate at an orbit point where a resultant does not
vanish, and Proposition~\ref{escapeprop} provides that point at a
controlled index.

\subsection{Necessity of the hypotheses}
If $f=g=X^2$ and $(a,b)=(2,3)$, then $wv=6$. The pair orbit is
Zariski dense. In the evaluation of any nonzero polynomial the
largest base $2^i3^l$ among its monomials gives the unique
dominant term when raised to $2^j$.
More generally a single exceptional coordinate prevents a bound
for all nonzero pairs of exponents. In this case the normalized
coordinate is algebraic over $\Qbar(X)$. Up to affine changes
and algebraic constants it is the identity or the inverse
of $z\mapsto z+z^{-1}$ at infinity
\cite[pp.~329--330]{BB}. Its value at a sufficiently large
algebraic point is algebraic. Taking roots in \eqref{values}
preserves algebraicity.

It would be insufficient to exclude only real affine conjugacies.
Take $f=g=X^3+3X$. This polynomial has no real critical point,
but $X\mapsto iX$ conjugates it to $-C_3$. For $A(u)=u-u^{-1}$
we have $f(A(u))=A(u^3)$. The inverse germ is normalized.
At $a=A(2)=3/2$ and $b=A(3)=8/3$ we have $w=2$ and $v=3$.
The largest base $2^i3^l$ again gives the unique leading term,
now raised to $3^j$. Thus the orbit is dense and $wv=6$.

Finally, density alone does not suffice for maps of different
degrees. Take $f=X^2-1$ and $f^{\circ2}$ with the same sufficiently
large positive integer start. The second map has a superattracting
fixed point of local degree two at $0$, and the first has a critical
cycle of period two. Neither is exceptional. Both normalized
coordinates at infinity agree by uniqueness, so $w_1/w_2=1$. Yet
the orbit is dense. The logarithms of the coordinates grow as
$c2^j+O(1)$ and $c4^j+O(1)$ for the same $c>0$. In any nonzero
polynomial the term of highest second and then highest first
exponent dominates eventually.

\subsection{Sketch of the proof of Theorem~\ref{measure}}
Write $\xi=w^mv^n$. With the series $\Upsilon_\pi$ of Section~\ref{local}, the function $F(s_1,s_2)=s_1^{-m}s_2^{-n}\Upsilon_f(s_1)^m\Upsilon_g(s_2)^n$
takes the value $\xi^{d^j}$ at the reciprocal orbit point
$(1/x_j,1/y_j)$. It is a function of exponential type in $j$. The
proof has five steps. The escape estimate of step~4 is the main new
ingredient.

\emph{1. An auxiliary polynomial.} By Siegel's lemma we find an integral
polynomial $P(X,Y,Z)$ such that $P(1/s_1,1/s_2,F(s_1,s_2))$ vanishes to
high order at the origin. The order exceeds the weighted degree of $P$
by a factor of the size $V$ of the field containing $x_i,y_i,\beta$.
This is what makes the final comparison work when the evaluation point
has large degree.

\emph{2. A mixed factor.} The polynomial $P$ may be reducible. We
select an irreducible factor $Q$ that keeps the ratio of order to
weighted degree, using that order and weight are additive under
multiplication. Such a factor depends on $Z$ and on $X$ or $Y$.

\emph{3. Elimination.} Put $\Phi=(f,g,Z^d)$. The resultant
$R=\operatorname{Res}_Z(Q,Q\circ\Phi)$ is nonzero. Otherwise $\Phi$
maps the hypersurface $Q=0$ onto itself. Nguyen and Medvedev--Scanlon
then force a product structure that contradicts the degrees. Here the
equal degree enters. The coordinates $X,Y$ and the power coordinate $Z$
are transformed with the same degree $d$ and this is why $Z\mapsto Z^d$
is the right companion of the pair $(f,g)$.

\emph{4. Escape.} If $R(x_j,y_j)\ne0$ then $Q(x_j,y_j,\beta^{d^j})$ and
its successor cannot both vanish. The orbit point is algebraic with
height of order $d^j$, so Liouville's inequality gives a lower bound
for the nonzero value $Q(x_i,y_i,\beta^{D})$. We need an index $j$
with $R(x_j,y_j)\ne0$ and $d^j$ not much larger than the degree and
height of $R$. This is Proposition~\ref{escapeprop}. Suppose that
$R$ vanishes along the window. At each visit the largest monomial of
$R$ and those within a small distance of it lie on one line. The sum
over that line is a polynomial $\mathcal V$ in $w^q/v^p$ with a root
close to $(w^q/v^p)^D$. The roots at successive visits satisfy
$\eta'=\eta^d$ by the product formula. Hence they are roots of unity.
Phases are handled by a Galois action of the $d$th power map. The
curve $R=0$ then meets the parametrized branch
$s\mapsto(A_f(\alpha s^p),A_g(\gamma s^q))$ to an order bounded by a
resultant argument and by density. The first coefficient of contact is
a nonzero algebraic number of controlled height. This contradicts the
analytic smallness of the vanishing.

\emph{5. Analytic upper bound.} Schwarz's lemma applied to $Q$ at
$(1/x_i,1/y_i)$, a point of size $e^{-cD}$ near the origin where $Q$
vanishes to order at least $\omega(Q)$, gives an upper bound
$e^{-cV\varpi(Q)D}$. Together with the lower bound of step~4 this bounds
$|\xi-\beta|$ from below. The bookkeeping of the window gives the
exponents $9$ and $36$.

\subsection{Exponents}
The exponents are far from optimal. The method produces them by
bookkeeping and we have not tried to lower them. The table lists the
exponents proved here, with $A_n$ of Theorem~\ref{nvalues} for $n=2,3$.
The size is the quantity in the last column.

\begin{center}
\small
\begin{tabular}{p{0.42\textwidth}ll}
\hline
Result & Exponent & Size\\
\hline
Theorem~\ref{measure}(i), two positive values & $9$ and $36$ ($45$ in $T+\Delta$) & $T,\Delta$\\
Theorem~\ref{measure}(ii), arbitrary values & $9+\delta$ and $36+4\delta$ & $T,\Delta$\\
Theorem~\ref{nvalues}, $n=2$ & $1732$ & $T_2$\\
Theorem~\ref{nvalues}, $n=3$ & $71\,893$ & $T_3$\\
Proposition~\ref{singlevalue}, one value & $7$ & $T$\\
Proposition~\ref{oneclass}, two values, one class & $45+5\log_2 d_B$ & $T$\\
Theorem~\ref{inversepowers}, rational powers & $45$ & $2+p+q+\Delta_y(1+h(y))$\\
Theorem~\ref{inverseorder}, order of $A_P$ & $n$, optimal & $N+1$\\
Theorem~\ref{fixlist}, relation height, minimally dependent list & $n$, attained & $d^j$\\
\hline
\end{tabular}
\end{center}

\subsection{Organization and notation}
Section~\ref{local} gives the local coordinates and three height
estimates. Section~\ref{escape} proves the escape estimate, and
Section~\ref{finish} proves Theorem~\ref{measure} and its uniform
version. Section~\ref{several} treats several values and a single
value. Section~\ref{unequal} treats maps of different degrees.
Section~\ref{invsec} proves Theorem~\ref{inverseorder} for inverse
values at a common argument. Section~\ref{fixsec} proves
Theorems~\ref{fixpair} and~\ref{fixlist} on relations at a fixed
argument and states Problem~\ref{pairproblem}. Section~\ref{ratsec}
proves Theorem~\ref{inversepowers} for inverse values at rational
powers.

Each symbol keeps one meaning within a section. The product map
$\Phi=(f,g,Z^d)$ of the sketch in Section~1 and of Section~\ref{finish}
becomes $\Phi=(f_1,\ldots,f_n)$ in Sections~\ref{several}, \ref{invsec}
and~\ref{fixsec}. The map $\Psi(X,Z)=(\Phi(X),Z^d)$ occurs only in
Section~\ref{several}, the series $\Xi_i$ only in Section~\ref{invsec},
and the interval $\Xi_+$ only in Section~\ref{ratsec}. The number field of the
coefficients is $K$, with $k=[K:\Q]$. The index at which the orbits
enter the exterior chart is $\kappa$. The letter $s$ denotes a series
variable. The Weil height is $h$, and $H$ denotes the height of a
polynomial. The reversed polynomial of a map $\pi$ is $\Theta_\pi$.
The Euler function is written $\operatorname{tot}$ to avoid a clash
with the B\"ottcher coordinate $\phi$. The number $D$ is always a power
$d^j$ of the degree, and $\Delta$ is a field degree.

\section{Local coordinates and heights}\label{local}
We give effective disks for the local coordinates and their
inverses at all places of a fixed number field. The estimates at all
places will serve twice. We use the inverse series in the escape
estimate and the direct series in the auxiliary polynomial. We then
record three height estimates.

Fix a number field $K\subset\C$ containing the coefficients of $f$
and $g$. Put $k=[K:\mathbb Q]$. Use the extensions of the rational
absolute values with local weights $n_\nu=[K_\nu:\mathbb Q_\nu]/k$.
For a nonzero polynomial $P_0$ write
$h(P_0)=\sum_\nu n_\nu\log\|P_0\|_\nu$, with $\|P_0\|_\nu$ the
largest absolute value of a coefficient. We use a field containing
all coefficients in this formula. Thus $h(P_0)$ is independent of
scaling. We use the product formula in the form
$\log|\alpha|\ge-[K':\Q]h(\alpha)$ for $0\ne\alpha\in K'$ at a
fixed embedding of a number field $K'$ into $\C$. For
$\pi\in\{f,g\}$ put
\[
 \Theta_\pi(z)=z^d\pi(1/z),\qquad \tau_\pi(z)=z^d/\Theta_\pi(z).
\]
Thus $\Theta_\pi(0)=1$ and $\tau_\pi(z)=1/\pi(1/z)$. At every infinite
place let $S_\nu$ be the sum of the absolute values of all
nonconstant coefficients of $\Theta_f,\Theta_g$. Choose a rational
$\rho_\nu\le1/8$ so small that $\rho_\nu$ times $S_\nu$ is at most
$1/10$. Put $C_\nu=4/\rho_\nu$ there. At a finite place set
\[
 C_\nu=|d|_\nu^{-1}\max(1,\|\Theta_f\|_\nu,\|\Theta_g\|_\nu)
\]
using maximum coefficient norm. Let $C_*=\sum_\nu n_\nu\log C_\nu$
and let $\rho_*$ and $C_\infty$ correspond to the chosen embedding.

\subsection{Inverse functions}
We use the local coordinates at zero for the maps in reciprocal
coordinates. On $|z|\le\rho_\nu$, $\tau_\pi$ contracts modulus and
$|\Theta_\pi(z)-1|\le1/10$. At each infinite place define
\[
 B_\pi(z)=z\exp\left(-\sum_{i\ge0}d^{-i-1}\log \Theta_\pi(\tau_\pi^{\circ i}(z))\right).
\]
The branch at 1 is used. The exponent is bounded in modulus by
$\log(10/9)$, so $|B_\pi(z)-z|\le|z|/9$ and
$B_\pi(\tau_\pi(z))=B_\pi(z)^d$. Rouch\'e's theorem against $z$ on
the boundary shows that $B_\pi-s$ has exactly one zero in
$|z|<\rho_\nu$ for $|s|<\rho_\nu/2$. This gives an inverse $A_\pi$ on
$|s|<\rho_\nu/2$, simple and holomorphic there, with
$|A_\pi(s)|\le 2|s|$. In particular $\phi_\pi(x)=1/B_\pi(1/x)$ gives
the germ of the introduction. Uniqueness follows by iteration of the
functional equation for the ratio of two normalized germs and
taking the logarithm near $1$. We have
\begin{equation}\label{inversefe}
 \tau_\pi(A_\pi(t))=A_\pi(t^d).
\end{equation}
Write $A_\pi(s)=s u_\pi(s)$, $u_\pi(0)=1$. The identity
\begin{equation}\label{inverse}
 u_\pi(s)^d=u_\pi(s^d) \Theta_\pi(su_\pi(s))
\end{equation}
determines each positive-index coefficient over $K$ by division by
$d$. Thus the analytic constructions at all infinite places
represent the same formal coefficients under the respective
embeddings.

For $r\ge1$ one has $|[s^r]u_\pi|_\nu\le C_\nu^r$ at infinity by
Cauchy, and $\le C_\nu^{2r-1}$ at finite places. Indeed remove the
linear unknown from the left of \eqref{inverse}. Each remaining
degree-$r$ term there has at least two positive indices, of sum $r$.
On the right the positive indices have sum at most $r-1$, either
because of the explicit power of $s$ or because of the substitution
$s^d$. Hence the exponent in the inductive bound before
multiplication by the coefficient of $\Theta_\pi$ and division by $d$ is
at most $2r-2$, proving the finite estimate inductively. In
particular every coefficient of $A_\pi$ of index $r\ge1$ is bounded
by $C_\nu^{2r}$ at every place. On $|s|\le 1/(2C_\infty)$, Cauchy's
coefficient bound for $u_\pi$ gives $|u_\pi(s)-1|\le 2C_\infty|s|$
and $|A_\pi'(s)|\le4$.

\subsection{Compatible values}\label{compatible}
Let $a,b\in\C$ have escaping orbits. Fix an index $\kappa$ with
$|x_\kappa|,|y_\kappa|>10/\rho_*$. The orbits remain in this exterior chart
from $\kappa$ on, since $\tau_\pi$ contracts modulus. Take $w,v$ as in
\eqref{values}, so that $\phi_f(x_j)=w^{d^j}$ and
$\phi_g(y_j)=v^{d^j}$ for $j\ge\kappa$. Put
\[
 \lambda=\log|w|,\qquad \mu=\log|v| .
\]
Both are positive, since $|B_\pi(z)/z-1|\le1/9$. Fix
$0<\lambda_0\le\lambda_1$ with
\begin{equation}\label{ratebounds}
 \lambda_0\le\lambda,\mu\le\lambda_1 .
\end{equation}
For fixed algebraic starts an index $\kappa$ and effective bounds
\eqref{ratebounds} can be found by exact comparisons, using the
same inequality for $B_\pi(z)/z$. We call $K,f,g,\kappa,\lambda_0,\lambda_1$
together with the radii above the \emph{fixed data}.

There is an index $j_*\ge\kappa$, depending only on the fixed data, such
that $e^{-\lambda_0d^{j_*}}\le\min(\rho_*/4,1/(2C_\infty))$. For
$j\ge j_*$ and $D=d^j$ the reciprocal orbit points are values of the
inverse functions:
\begin{equation}\label{rates}
 x_j^{-1}=A_f(w^{-D}),\qquad y_j^{-1}=A_g(v^{-D}).
\end{equation}
Indeed $B_f(x_j^{-1})=w^{-D}$, and $x_j^{-1}$ is the unique zero of
$B_f-w^{-D}$ in the disk. In particular
\[
 x_j=w^D\bigl(1+O(e^{-\lambda_0D})\bigr),\qquad
 y_j=v^D\bigl(1+O(e^{-\lambda_0D})\bigr)
\]
with implied constants depending only on the fixed data.

\subsection{Forward series}
For $\pi=f,g$ set
\[
 \Upsilon_\pi(s)=s\phi_\pi(1/s).
\]
Then $\Upsilon_\pi(0)=1$. The functional equation gives
\begin{equation}\label{direct}
 \Upsilon_\pi(s)^d=\Theta_\pi(s)\, \Upsilon_\pi(s^d/\Theta_\pi(s)).
\end{equation}
Thus $\Upsilon_\pi$ has coefficients in $K$. At each infinite place
$\nu$ we have $\Upsilon_\pi(s)=s/B_\pi(s)$ on a fixed disk, where
$B_\pi(s)/s$ differs from 1 by at most $1/9$. In particular
$\Upsilon_\pi$ and $1/\Upsilon_\pi$ have modulus at most 2 there.
Choose an effective common radius $0<\rho_0<1$ over the finitely
many embeddings, shrinking the disks if necessary.

At a finite place use $C_\nu$ from above. For $i\ge1$,
\begin{equation}\label{finite}
 |[s^i]\Upsilon_\pi|_\nu\le C_\nu^{2i-1}.
\end{equation}
Indeed the unknown on the left of \eqref{direct} has multiplier
$d$. All other products there have at least two positive indices of
sum $i$, hence norm at most $C_\nu^{2i-2}$ by induction. The term
with index zero on the right contributes a coefficient of $\Theta_\pi$
itself. The term with index $j\ge1$ contributes
$[s^j]\Upsilon_\pi$ times the coefficient of degree $i-dj$ in
$\Theta_\pi^{1-j}$, with $dj\le i$. The latter coefficient has norm at
most $\|\Theta_\pi\|_\nu^{i-dj}$ by the integral binomial expansion.
Since $2j-1+i-dj\le2i-2$, division by $d$ gives \eqref{finite}. The
zero-index term satisfies the same final bound, also when $i=1$.
For every integer $b'$, the bound for $[s^i]\Upsilon_\pi^{b'}$ is
$C_\nu^{2i}$, by expanding at the constant term 1. Only a fixed
finite set of places has $C_\nu>1$.

\subsection{Three height estimates}
The first estimate bounds the heights of all roots of a polynomial
together. Keeping the conjugates together saves a power of the
degree in the escape estimate.

\begin{lemma}\label{rootheight}
Let $F\in K[Z]$ be nonzero of degree at most $r$ and let $\eta$ be a
root. Write $e_\eta=[K(\eta):K]$. Then
\[
 e_\eta h(\eta)\le h(F)+\log(r+1).
\]
\end{lemma}

\begin{proof}
Expand $F=a_F\prod(Z-\eta_i)$ in a splitting field, including all
roots with multiplicities. At finite places the Gauss norm is
$|a_F|_\nu\prod\max(1,|\eta_i|_\nu)$. At infinite places this last
expression is the Mahler measure and is at most $(r+1)\|F\|_\nu$,
using the coefficient maximum. Summation with the usual weights and
the product formula for $a_F$ give
$\sum_i h(\eta_i)\le h(F)+\log(r+1)$. All $e_\eta$ distinct
conjugates of $\eta$ over $K$ occur with the same height.
\end{proof}

\begin{lemma}\label{factorheight}
Let $P\in K[X_1,\ldots,X_l]$ be nonzero with partial degrees at most
$r_1,\ldots,r_l$, and let $P=QS$ over $K$. Then
\[
 h(Q)\le h(P)+(r_1+\cdots+r_l)\log2+\sum_i\log(r_i+1).
\]
\end{lemma}

\begin{proof}
For an archimedean place let $\|\,\cdot\,\|_{\rm coef}$ be the
maximum coefficient norm and $\|\,\cdot\,\|_{\mathbb T}$ the
supremum on the unit torus. Then
\[
 \|Q\|_{\rm coef}\|S\|_{\rm coef}
 \le 2^{\sum_i\deg_i P}\|P\|_{\mathbb T}.
\]
For one variable this follows by expanding in roots and using
multiplicativity of Mahler measure and its upper bound by the
supremum. For several variables fix all but the first variable on
the unit torus. The one-variable estimate bounds every product of a
coefficient of $Q$ and a coefficient of $S$ in that variable. Apply
the estimate inductively to these two coefficient polynomials in the
remaining variables. Their product has each remaining partial degree
at most the corresponding degree of $P$. Taking maxima proves the
formula. At finite places use multiplicativity of the Gauss norm.
Since $\|P\|_{\mathbb T}\le\prod_i(r_i+1)\|P\|_{\rm coef}$, summing
over places and using $h(S)\ge0$ gives the assertion.
\end{proof}

The third estimate is a short determinant argument. Compare Cantor
and Straus \cite[\S2]{CS} and the stronger bound of Voutier
\cite[Corollary~2]{Vou}.

\begin{lemma}\label{nontorsion}
Let $\eta$ be a nonzero algebraic number of degree $e$ over $\Q$
which is not a root of unity. Then $h(\eta)>\log 2/(16e^2)$.
\end{lemma}

\begin{proof}
For a nonintegral number the leading coefficient of its primitive
minimal polynomial gives $e h(\eta)\ge\log 2$. Otherwise use
Bertrand's postulate to choose a prime $4e<p_0<8e$. The $e$
conjugates $\alpha_i$ and their $p_0$-th powers are $2e$ distinct
numbers. For the powers, put $E_0=\mathbb Q(\eta^{p_0})$,
$m_1=[\mathbb Q(\eta):E_0]$, $u=N_{\mathbb Q(\eta)/E_0}(\eta)$. Since
$u^{p_0}=(\eta^{p_0})^{m_1}$ and $m_1<p_0$, B\'ezout gives a $p_0$-th
root of $\eta^{p_0}$ in $E_0$. Its quotient with $\eta$ is in
$\mathbb Q(\eta)$, hence is 1 by $p_0-1>e$. Thus $m_1=1$. An equality
between the two lists would give a Galois automorphism taking a
conjugate to its $p_0$-th power, implying torsion by finite order.

Let $M_0$ be the monic minimal polynomial of $\eta$. The absolute
Vandermonde determinant on the two lists is at least $p_0^e$. Indeed
the two internal squared determinants are nonzero integer
discriminants in absolute value. The cross product has magnitude
$|\prod_i M_0(\alpha_i^{p_0})|$. Every factor is divisible by $p_0$
in the ring of integers of a splitting field by Frobenius modulo
$p_0$, and the product is a nonzero rational integer with quotient
by $p_0^e$ still a rational algebraic integer. For each node $z$ the
corresponding row has Euclidean norm at most
$\sqrt{2e}\max(1,|z|)^{2e-1}$. Hadamard's inequality gives
\[
 p_0^e\le (2e)^e\exp\big((2e-1)(p_0+1)e h(\eta)\big).
\]
Since $p_0/(2e)>2$ and $(2e-1)(p_0+1)<16e^2$, this gives
$h(\eta)>\log 2/(16e^2)$.
\end{proof}

\section{Escape from a plane curve}\label{escape}
The curve in the proof of Theorem~\ref{measure} will depend on
$m,n,\beta$. Here we need no information about it beyond its
field, degree and height. We allow exceptional polynomials and
complex starting points in this section.

\begin{proposition}\label{escapeprop}
Let $f,g\in K[X]$ be monic of degree $d\ge2$ and let $a,b\in\C$
have escaping orbits whose pairs are Zariski dense in the affine
plane. Let $\kappa,w,v,\lambda_0,\lambda_1$ be as in
Section~\ref{compatible}. Let $P\in K[X,Y]$ be nonzero with total
degree at most $r$ and height at most $H$, where $r\ge2$ is an
integer and $H\ge r$. If $w^{d^\kappa}$ and $v^{d^\kappa}$ are positive, then
for some $j$,
\begin{equation}\label{miss}
 P(x_j,y_j)\ne0,\qquad
 r^3H\le d^j\le C r^3 H(r^4+r^2H).
\end{equation}
For arbitrary $w,v$ the same holds with the upper bound multiplied
by $r^{\log_2 d}$. The constant $C$ depends only on the fixed data.
\end{proposition}

The estimate gives a point off the curve within a prescribed window.
It gives no bound on the last visit to the curve. Throughout the
proof all constants are effective and depend only on the fixed data.
A lower case $c>0$ and an upper case $C>0$ can change between
bounds. Fixed positive constants $c_0,c_1,\ldots$ are chosen first.
Two large constants $A_0,B_0$ are chosen last, first $B_0$ and then
$A_0$.

\subsection{A dominant line}
Let $j_0$ be the least index with $D_0=d^{j_0}\ge A_0r^3H$. We take
$A_0$ so large that $j_0\ge j_*$. Suppose that $P$ vanishes at
$(x_j,y_j)$ for all $j$ in an interval starting at $j_0$. Fix such a
$j$ and write $D=d^j$.

Choose a support point $I$ of $P$ maximizing the weight
$\lambda i+\mu l$, taking an endpoint of the set of maximizers in
case of a tie. Normalize its coefficient to 1. Every coefficient
ratio has height at most $H$, and the chosen place has weight at
least $1/k$. Hence every other nonzero coefficient has modulus
between $e^{-kH}$ and $e^{kH}$. Fix $0<c_0<\lambda_0/4$. Points of
the support within $c_0/r$ of the maximal weight lie on a line if
there are at least two. Indeed for two differences $(a',b')$,
$(a'',b'')$ from $I$ of weight at most $c_0/r$,
\[
 \lambda|a'b''-a''b'|\le|\lambda a'+\mu b'|\,|b''|
                       +|\lambda a''+\mu b''|\,|b'|\le 2c_0<\lambda .
\]
The integer determinant vanishes. A nonzero difference with entries
of one weak sign has weight at least $\lambda_0$. Thus each nonzero
close difference has entries of opposite signs.

By \eqref{rates} each monomial differs from its leading complex
exponential by relative error at most $Cre^{-\lambda_0D}$. Divide
the relation $P(x_j,y_j)=0$ by the leading monomial at $I$
evaluated at $w^D,v^D$. Discard all terms outside a set containing
the close points, and replace the retained monomials by their
leading expressions. The total error is at most
\begin{equation}\label{line}
 (r+1)^2 e^{kH}\bigl(e^{-c_0D/r}+C r e^{-\lambda_0D}\bigr)
                              \le e^{-c_1 D/r},
\end{equation}
since $D/r\ge A_0r^2H$. In particular $I$ cannot be the only close
point. Keep the entire support on the line. Its primitive step,
oriented away from $I$, is $\sigma(q,-p)$ with $\sigma=\pm1$ and
coprime $1\le p,q\le r$. All support points on the line lie in this
direction by maximality or the endpoint convention. A close
difference is an integer multiple of the step. Hence
\[
 |q\lambda-p\mu|\le c_0/r,\qquad c\le p/q\le C .
\]
Put $P_*=\max(p,q)$, write $P_I$ for the coefficient of the
exponent $I$, and set
\[
 t=(w^q/v^p)^\sigma,\qquad
 \mathcal V(Z)=\sum_{l\ge0} P_{I+l\sigma(q,-p)} Z^l .
\]
Then $|t|\le1$, $\mathcal V(0)=1$, $1\le\deg\mathcal V\le r/P_*$ and
$h(\mathcal V)\le H$. The polynomial $\mathcal V$ is the same at
every visit, since the weights do not depend on $j$. By
\eqref{line}, $|\mathcal V(t^D)|\le e^{-c_1 D/r}$. The leading
coefficient of $\mathcal V$ has modulus at least $e^{-kH}$.
Factoring therefore gives a nonzero root $\eta_D$ with
\begin{equation}\label{near}
 |\eta_D-t^D|\le e^{-c_2D/r^2}.
\end{equation}

\subsection{Exact successive powers}
For successive visits put $\eta=\eta_D$ and $\eta'=\eta_{dD}$.
Write $e_\eta=[K(\eta):K]$ and likewise $e_{\eta'}$. Both are at most
$r$. If $\eta'-\eta^d\ne0$, the product formula in a field of degree
at most $ke_\eta e_{\eta'}$ and Lemma~\ref{rootheight} give
\[
 \begin{split}
   -\log|\eta'-\eta^d|
    &\le k e_\eta e_{\eta'}\big(h(\eta')+d h(\eta)+\log2\big)\\
    &\le C\big((e_\eta+d e_{\eta'})(H+\log(r+1))+e_\eta e_{\eta'}\big)
      \le C' rH .
 \end{split}
\]
But \eqref{near} and $|t|\le1$ bound the modulus by
$(1+d2^{d-1})e^{-c_2D/r^2}$. Since $D/r^2\ge A_0rH$, the two bounds
are incompatible for $A_0$ large. Thus
\[
 \eta_{dD}=\eta_D^d
\]
at every pair of successive visits.

\subsection{Torsion}
Put $l_*=0$ if $w^{d^\kappa}$ and $v^{d^\kappa}$ are positive. Otherwise put
\[
 \Pi_d = k\prod_{\ell\mid d,\ \ell\ {\rm prime}}(1-1/\ell)^{-1},
 \qquad l_*=\lceil\log_2(\Pi_d r)\rceil .
\]
Set $i=j_0+l_*$, $D=d^i$, and let $j_1$ be the first index with
\begin{equation}\label{window}
 D'=d^{j_1}\ge B_0(r^4+r^2H)D.
\end{equation}
Suppose that $P$ vanishes at all visits with $j_0\le j\le j_1$.

The first root has absolute degree at most $kr$. If it were not a
root of unity, Lemma~\ref{nontorsion} would give it height at least
$c/r^2$. The exact power chain and \eqref{window} would then give
the last root height at least $cB_0H$. Lemma~\ref{rootheight} gives
at most $H+\log(r+1)$. For large $B_0$ this is impossible. Thus all
the roots are roots of unity.

\subsection{The phases}
Write $u_0=w^{-D}$ and $v_0=v^{-D}$. We construct roots of unity
$\alpha,\gamma$ and a number $s_0$ such that
\begin{equation}\label{phases}
 \gamma s_0^q=v_0,\qquad
 |\alpha s_0^p-u_0|\le C e^{-c_2D'/r^2},\qquad
 |s_0|=e^{-\mu D/q},\qquad [K(\alpha,\gamma):\mathbb Q]\le kr/P_* .
\end{equation}
The orders of $\alpha$ and $\gamma$ will be prime to $d$.

\emph{Positive values.} For $j\ge\kappa$ the numbers $w^{d^j},v^{d^j}$
are positive, so $0<t^{D'}\le t^D\le1$. The root at the last visit
has modulus one. By \eqref{near} and the reverse triangle
inequality, $1-t^D\le 1-t^{D'}\le e^{-c_2D'/r^2}$. Take
$\alpha=\gamma=1$ and let $s_0$ be the positive $q$-th root of $v_0$.
The smaller of $s_0^p,u_0$ divided by the larger is the positive
real root $(t^D)^{1/q}$. Their difference is therefore at most
$1-t^D$.

\emph{Arbitrary phases.} Let $M$ be the order of the first root.
Write $\operatorname{tot}$ for Euler's totient function. Then $\operatorname{tot}(M)\le kr/P_*$, since the degree of a root of
$\mathcal V$ over $K$ is at most $\deg\mathcal V$. Let $M_0$ be the
part of $M$ supported on the primes dividing $d$. Then
$\operatorname{tot}(M_0)\le\operatorname{tot}(M)$, whence $M_0\le\Pi_d r$. Each prime
exponent of $M_0$ is at most $l_*$, so $M_0\mid d^{l_*}$. The root
$\eta_D$ at the index $i$ therefore has order prime to $d$.

Put $z=t^D/\eta_D$ and $R=D'/D$. By \eqref{near} at the two indices
and the exact chain,
\[
 |z-1|\le e^{-c_2D/r^2},\qquad |z^R-1|\le e^{-c_2D'/r^2}.
\]
Since $R<dB_0(r^4+r^2H)$ and $D/r^2\ge A_0rH$, we may assume
$R|z-1|\le1/10$. Then $|z^l-1|\le l|z-1|e^{l|z-1|}\le1/2$ for
$0\le l<R$. Every term of the geometric sum
$1+z+\cdots+z^{R-1}$ has real part at least $1/2$. Dividing $z^R-1$
by this sum gives
\[
 |z-1|\le(2/R)e^{-c_2D'/r^2}.
\]
Choose $\alpha,\gamma$ in the group generated by $\eta_D$ with
$\alpha^q/\gamma^p=\eta_D^{-\sigma}$, using $\gcd(p,q)=1$. For any
$s_0$ with $\gamma s_0^q=v_0$,
\[
 \left(\frac{\alpha s_0^p}{u_0}\right)^q
 =\frac{\alpha^q}{\gamma^p}\,\frac{v_0^p}{u_0^q}
 =\eta_D^{-\sigma}(t^D)^\sigma=z^\sigma .
\]
Multiplying $s_0$ by a $q$-th root of unity multiplies the ratio by
its $p$-th power. By coprimality the ratios run through all $q$-th
roots of $z^\sigma$. The root $\exp(\sigma\log z/q)$, with the
logarithm near $0$, differs from 1 by at most $4|z-1|$. This proves
\eqref{phases}, since $|u_0|\le1$. The degree bound follows from
$[K(\eta_D):K]\le\deg\mathcal V\le r/P_*$.

\subsection{Contact with a branch}
Reverse $P$ in the two variables by its partial degrees and factor
the result over $K$. At least one irreducible factor $\mathcal C$
vanishes at $(x_i^{-1},y_i^{-1})$. This needs no condition on the
field of the point. Reversal preserves height, so
$h(\mathcal C)\le CH$ by Lemma~\ref{factorheight}. Scale a
coefficient of $\mathcal C$ to 1. Write
\[
 \Gamma(s)=(A_f(\alpha s^p), A_g(\gamma s^q)),\qquad
 L_0(s)=\mathcal C(\Gamma(s)).
\]
The second coordinate of $\Gamma(s_0)$ is exactly $y_i^{-1}$, and the
first differs from $x_i^{-1}$ by at most $4|\alpha s_0^p-u_0|$.
On the unit bidisk the derivative of $\mathcal C$ is at most
$r(r+1)^2e^{kh(\mathcal C)}$, whose logarithm is $O(H)$. By
\eqref{phases},
\begin{equation}\label{close}
 |L_0(s_0)|\le e^{-c_3D'/r^2}.
\end{equation}

\subsection{The order of contact}
We next bound the order of $L_0$ at zero, keeping track of $p$.
There is an integer $1\le k_\theta\le k$ such that raising $\alpha$
and $\gamma$ to the power $d^{k_\theta}$ extends to an automorphism
$\theta$ of $K(\alpha,\gamma)$ over $K$. Indeed put
$E_1=\Q(\alpha,\gamma)$. The $d$th power map on these roots of unity
is an automorphism of $E_1$. Since $E_1/\Q$ is abelian, it preserves
$E_1\cap K$. Its restriction there has order at most
$[E_1\cap K:\Q]\le k$. The corresponding power fixes $E_1\cap K$ and
extends over $K$ by the restriction isomorphism
${\rm Gal}(KE_1/K)\simeq{\rm Gal}(E_1/E_1\cap K)$. For trivial
phases take $k_\theta=1$.

Substitute the $k_\theta$-fold iterates of $\tau_f,\tau_g$ in
$\mathcal C$ and clear denominators by the corresponding partial
degrees. The resulting polynomial $G$ has partial degrees at most
$d^{k_\theta}r$. The denominators are units at zero. By
\eqref{inversefe}, along $\Gamma$ the polynomial $G$ equals a unit
times $L_0^\theta(s^{d^{k_\theta}})$, where $\theta$ acts on the
coefficients. If $\mathcal C\mid G$, every $k_\theta$-th reciprocal
point from index $i$ on would stay on $\mathcal C=0$. After inversion
and closure, the union of the first $k_\theta$ forward images of
this proper curve would contain a tail of the orbit. Each image is
proper since the split map is finite. This contradicts density.

For $\mathcal C$ depending on both variables, the resultant in the
second variable of $\mathcal C$ and $G$ is nonzero by Gauss's lemma.
It has degree at most $2d^{k_\theta}r^2$. Its substitution at
$A_f(\alpha s^p)$ has order at most $2d^{k_\theta}r^2p$. This series
is an analytic combination of $L_0(s)$ and
$L_0^\theta(s^{d^{k_\theta}})$, whose orders are $m_*$ and
$d^{k_\theta}m_*$ for $m_*=\operatorname{ord}_0 L_0$. Hence
\begin{equation}\label{contact}
 m_*\le C r^2P_* .
\end{equation}
This excludes infinite order. For $\mathcal C$ in one variable the
orders $p,q$ of the coordinates give $m_*\le rP_*$ directly.

\subsection{Comparison of coefficients}
Write $L_0(s)=\sum b_j s^j$. At finite places the power substitutions
and roots of unity give the bound $\|\mathcal C\|_\nu C_\nu^{2j}$ by
Section~\ref{local}. At the infinite places take a fixed small
circle on which both inverse series have modulus at most 1 and use
Cauchy's estimate. The $(r+1)^2$ terms cost $O(H)$ in the
logarithm. The weights over extensions of any place sum to its
weight. Since $\|\mathcal C\|_\nu\ge1$ everywhere, we obtain
\[
 h(b_j)\le C(H+j),\qquad |b_j|\le e^{C(H+j)} .
\]
The coefficient $b_{m_*}\ne0$ lies in $K(\alpha,\gamma)$. By
\eqref{phases} and \eqref{contact}, the product formula gives
\begin{equation}\label{firstcoef}
 |b_{m_*}|\ge \exp\{-C_4(rH/P_*+r^3)\}.
\end{equation}
The smaller field degree for large $P_*$ is useful here. For the
later terms, \eqref{phases} gives
\[
 \sum_{j>m_*}|b_j|\,|s_0|^{j-m_*}
        \le 2\exp\{C(H+m_*+1)-\lambda_0D/q\}.
\]
Since $q\le P_*\le r$ and $H\ge r$,
\[
 q(rH/P_*+r^3)\le rH+r^4\le 2r^3H,\qquad
                       H+m_*+1\ll rH/P_*+r^3 .
\]
For large $A_0$ the sum is therefore at most half the right side of
\eqref{firstcoef}, and the geometric ratio is at most $1/2$. Since
$P_*/q\ll1$, we have $m_*\mu D/q\ll r^2 D$. Hence
\[
 |L_0(s_0)|\ge\tfrac12 e^{-C_4(rH/P_*+r^3)-C_5r^2D}
                              \ge e^{-C_6 r^2D}.
\]
This contradicts \eqref{close} by \eqref{window} when
$c_3B_0>C_6$. The constants $c_3,C_6$ are independent of $A_0,B_0$.

\begin{proof}[Proof of Proposition~\ref{escapeprop}]
Fix $B_0$ for the two contradictions, in the torsion step and in
the comparison of coefficients. Then fix $A_0$ for all remaining
estimates, including $R|z-1|\le1/10$. Some visit with
$j_0\le j\le j_1$ is therefore nonzero. We have
$A_0r^3H\le D_0<dA_0r^3H$ and
$D'<dB_0(r^4+r^2H)d^{l_*}D_0$. The factor $d^{l_*}$ is $1$ for
positive values and at most $d(\Pi_dr)^{\log_2 d}$ otherwise. This
proves \eqref{miss} and its variant.
\end{proof}

\section{Proof of the measure for two values}\label{finish}
We return to the hypotheses of Theorem~\ref{measure}. We prove a
version uniform in the starting points. Fix the fixed data
$K,f,g,\kappa,\lambda_0,\lambda_1$ of Section~\ref{compatible}, with
$f,g$ nonexceptional.

\begin{theorem}\label{uniform}
Let $a,b$ be algebraic numbers whose orbits escape, whose orbit pair
is Zariski dense, and with $|x_\kappa|,|y_\kappa|>10/\rho_*$. Let $w,v$ satisfy
\eqref{values} and \eqref{ratebounds}. Put
\[
 \Lambda=[K(a,b,\beta):\mathbb Q]\,(1+h(a)+h(b)).
\]
If $w^{d^\kappa},v^{d^\kappa}$ are positive, then
\[
 \log|w^mv^n-\beta|\ge -C\,T^9\Lambda^{36}.
\]
In general $\log|w^mv^n-\beta|\ge -C\,T^{9+\delta}\Lambda^{36+4\delta}$.
The constant $C$ depends only on the fixed data.
\end{theorem}

For fixed starts, $\Lambda\le[K(a,b):\Q](1+h(a)+h(b))\Delta$. An
index $\kappa$ and bounds \eqref{ratebounds} are effective. Thus
Theorem~\ref{uniform} implies Theorem~\ref{measure}.

Put
\[
 E=[K(a,b,\beta):\mathbb Q],\qquad h_{ab}=1+h(a)+h(b),\qquad
 W=\lceil T\rceil,\qquad V=\lceil C_7\Lambda\rceil .
\]
We first work with any integer $V\ge\Lambda$ above a fixed
threshold. We choose $C_7$ last. The constants in the estimates
before this choice do not depend on it.

\subsection{The auxiliary polynomial}\label{aux}
Use the degrees
\[
 N_Z=V^2,\qquad N=WV^2,\qquad M=\lfloor WV^3/(4k)\rfloor,
 \qquad J=(N+1)^2(N_Z+1),
\]
and the series
\[
 F(s_1,s_2)=s_1^{-m}s_2^{-n} \Upsilon_f(s_1)^m \Upsilon_g(s_2)^n .
\]
Write $u^+=\max(u,0)$. Take a polynomial $P\in\mathbb Z[X,Y,Z]$ of
partial degrees at most $N,N,N_Z$. We require the terms of total
degree below $M$ to vanish in
\begin{equation}\label{prescribed}
 s_1^{N+m^+N_Z}s_2^{N+n^+N_Z}P(1/s_1,1/s_2,F(s_1,s_2)).
\end{equation}
Each individual monomial yields a power series, even for negative
$m,n$. There are at most $kM(M+1)/2\le J/2$ rational equations,
since $J\ge W^2V^6$. Only the field $K$ enters this count.

At finite places all entries before rational expansion are bounded
by $C_\nu^{2M}$, by \eqref{finite}. For each rational prime below an
exceptional place take the ceiling of the largest
$2M\log C_\nu/\log p$ above it as its exponent in a common
denominator. Its logarithm is $O(M)$. At the infinite places
Cauchy's estimate bounds every entry by
$2^{(|m|+|n|)N_Z}\rho_0^{-M}$. After clearing the denominator,
express the entries in a fixed integral basis of $K$. Its inverse
embedding matrix has fixed norm. This gives an integer matrix whose
entries have absolute value at most $\mathcal N_1=\exp(O(WV^3))$. Map the
integer box $[0,\mathcal N_2]^J$ by this matrix, with $\mathcal N_2=\lceil 4J\mathcal N_1\rceil$.
The image contains at most $(2J\mathcal N_1\mathcal N_2+1)^{J/2}<(\mathcal N_2+1)^J$ points. The
difference of two preimages therefore yields a nonzero $P$
satisfying \eqref{prescribed} and
\begin{equation}\label{small}
 h(P)\ll WV^3.
\end{equation}
Here and below an order assertion about the zero series means
infinite order.

\subsection{Selection of a mixed factor}
We need both a large order of vanishing and a nonzero resultant. A
reducible auxiliary polynomial need not have the second property.
We select one factor using a quantity additive under
multiplication. For a nonzero polynomial $Q$ of actual partial
degrees $r_1,r_2,r_3$ in $X,Y,Z$ put
\begin{equation}\label{order}
 \begin{split}
 \varpi(Q)&=r_1+r_2+Wr_3,\\
 \mathcal A_Q(s_1,s_2)&=s_1^{r_1+m^+r_3}s_2^{r_2+n^+r_3}
       Q(1/s_1,1/s_2,F(s_1,s_2)),\\
 \omega(Q)&=\operatorname{ord}_{(0,0)}\mathcal A_Q .
 \end{split}
\end{equation}
We take the order with respect to total degree. Partial degrees add
under multiplication. Thus the middle expression is multiplicative
and both $\varpi$ and $\omega$ are additive. For $\omega$ this
follows by multiplying the first nonzero homogeneous forms.

Passing from \eqref{prescribed} to the actual degrees of $P$ reduces
the guaranteed order by at most $2N+(|m|+|n|)N_Z\le3WV^2$. Hence
$\omega(P)\ge WV^3/(8k)$ for $V$ sufficiently large, while
$\varpi(P)\le3WV^2$. In the factorization over $K$ there is a
nonconstant irreducible factor $Q$ with
\begin{equation}\label{weight}
 \omega(Q)\ \ge\ \frac{V}{24k}\,\varpi(Q).
\end{equation}
This remains true if the order is infinite. A factor independent of
$Z$ has order at most $r_1+r_2$. For a polynomial in $Z$ alone, a
term of degree $j$ starts with exponent vector
$(m^+r_3-mj,n^+r_3-nj)$. These vectors are distinct because
$(m,n)\ne(0,0)$. The terms of least total degree cannot cancel. The
order is at most $(|m|+|n|)r_3\le Wr_3$. For $V>24k$,
\eqref{weight} excludes both cases. Thus $r_3\ge1$, $r_1+r_2\ge1$,
and by \eqref{small} and Lemma~\ref{factorheight}
\begin{equation}\label{factor}
 W\le \varpi(Q)\le 3 WV^2,\qquad h(Q)\ll WV^3 .
\end{equation}
We scale $Q$ to have one coefficient equal to 1.

\subsection{Elimination}
Write $\Phi(X,Y,Z)=(f(X),g(Y),Z^d)$ and put
\[
                R(X,Y)=\operatorname{Res}_Z(Q,Q\circ\Phi).
\]
If $R=0$, Gauss's lemma and irreducibility imply $Q\mid Q\circ\Phi$
in $K[X,Y,Z]$. Thus $\Phi$ maps the hypersurface into itself. Its
geometric components have the same partial degrees as one another
since the Galois group acts transitively on them. Every component
therefore depends on $Z$ and at least one of $X,Y$. The map $\Phi$
is finite. It takes each component onto a component since it
preserves dimension. At least one is periodic, as is its closure in
$(\mathbb P^1)^3$.

Nguyen \cite[Proposition~2.5(a)]{Ng}, applying Medvedev and Scanlon
\cite[Theorem~2.30]{MS}, gives a product decomposition of this
closure. The two nonexceptional coordinates form one block and the
power coordinate forms the other. An irreducible hypersurface of
product form in these two blocks either has constant third
coordinate or contains the entire third factor. Both alternatives
contradict the partial degrees. This proves $R\ne0$, without needing
to find a period or bound its size.

The Sylvester determinant has size $a_*=(d+1)r_3\ll V^2$. The
entries have degree in $X,Y$ at most $2dN$. At a place $\nu$ put
$L_\nu$ equal to the maximum of $1$ and the two coefficient 1-norms
of $f,g$ at infinity, using the maximum coefficient norms at finite
places. At infinity the coefficient 1-norm of each entry is at most
$J\|Q\|_\nu L_\nu^{2N}$, where $\|Q\|_\nu$ is the maximum coefficient
norm. At finite places the maximum coefficient norm satisfies this
bound without $J$. Expanding the determinant gives an extra
factorial only at infinity. By \eqref{factor},
\begin{equation}\label{det}
 \begin{split}
 \deg R&\ll WV^4,\\
 h(R)&\le a_*\left(h(Q)+\log J+2N\sum_\nu n_\nu\log L_\nu\right)
                         +\log(a_*!)\ll WV^5 .
 \end{split}
\end{equation}
Choose fixed $C_8,C_9$ so that $r=\lceil C_8WV^4\rceil$ and
$H=C_9WV^5$ dominate these bounds and $H\ge r$. Then
$r^3H\asymp W^4V^{17}$ and $r^4+r^2H\asymp W^4V^{16}$.

\subsection{A nonzero algebraic evaluation}
Proposition~\ref{escapeprop} applies to $R\in K[X,Y]$. It gives an
index $j$ with $R(x_j,y_j)\ne0$ in the window \eqref{miss}. If
$Q(x_j,y_j,\beta^{d^j})$ and $Q(x_{j+1},y_{j+1},\beta^{d^{j+1}})$ both
vanished, the two polynomials in the resultant would share the root
$\beta^{d^j}$ after specialization. This implication holds also when
their degrees drop. The extra iterate costs at most a factor $d$.
Consequently for some index $i$ in the exterior tail,
\begin{equation}\label{spec}
 D=d^i,\qquad \zeta=Q(x_i,y_i,\beta^D)\ne0,\qquad
 cW^4V^{17}\le D\le CW^8V^{33}(WV^4)^\epsilon,
\end{equation}
where $\epsilon=0$ for positive values and $\epsilon=\delta$ in
general.

\subsection{A lower bound by the product formula}
The elementary height inequality for polynomial evaluation gives
$h(x_i)+h(y_i)\ll h_{ab}D$, by iterating $h(f(x))\le d h(x)+O_f(1)$ and
its counterpart for $g$. Since one coefficient of $Q$ is 1,
\[
 h(\zeta)\le h(Q)+\log J+r_1 h(x_i)+r_2 h(y_i)+r_3D h(\beta)
            \ll h_{ab}\varpi(Q) D .
\]
We used $h(\beta)\le W$ and $WV^3\ll\varpi(Q)D$, which follows from
\eqref{factor} and \eqref{spec}. Now $\zeta\in K(a,b,\beta)$, of
absolute degree $E$. The product formula gives a constant $C_{10}$
with
\begin{equation}\label{lower}
 |\zeta|\ge e^{-C_{10}\Lambda\varpi(Q)D}.
\end{equation}
No field degree involving the starting points was used before this
comparison.

\subsection{Analytic upper bound}
On the bidisk of radius $\rho_0$, \eqref{order} and the coefficient
normalization give
\[
 \sup|\mathcal A_Q|\le Je^{kh(Q)}2^{(|m|+|n|)r_3}\le e^{C_{11}WV^3}.
\]
Put $s_1=1/x_i$, $s_2=1/y_i$ and
$\vartheta=\max(|s_1|,|s_2|)/\rho_0$. Section~\ref{local} gives
$\vartheta\le e^{-cD}$ and $\log|x_i|,\log|y_i|\le CD$. Apply
Schwarz's lemma on the unit disk to
\[
 z\longmapsto\mathcal A_Q(zs_1/\vartheta,zs_2/\vartheta).
\]
The order at zero is at least $\omega(Q)$. If the restriction is
identically zero the bound below holds directly. Write
$\xi=w^mv^n$. By \eqref{values}, $F(s_1,s_2)=\xi^D$ with the actual
complex phases. Removing the shift costs at most $C\varpi(Q)D$ in
the logarithm. By \eqref{weight},
\begin{equation}\label{upper}
 |Q(x_i,y_i,\xi^D)|
   \le e^{C_{11}WV^3+C\varpi(Q)D-cV\varpi(Q)D/(24k)}
   \le e^{-c_{12}V\varpi(Q)D}.
\end{equation}
The last inequality uses only a fixed lower threshold for $V$.

\subsection{Transfer to the original values}
\begin{proof}[Proof of Theorem~\ref{uniform}]
Choose $C_7$ large enough to meet all thresholds and with
$c_{12}V\ge C_{10}\Lambda+1$. This works even for $\Lambda=1$. Then
\eqref{upper} is at most half the lower bound \eqref{lower}. We may
assume $|\xi-\beta|\le1$. Then $|\xi|,|\beta|\le e^{CW}$ by
\eqref{ratebounds}. Factor the differences of powers with exponents
$Dl$ for $1\le l\le r_3$ term by term. It follows that
\[
 \begin{split}
   |\zeta-Q(x_i,y_i,\xi^D)|
     &\le |\xi-\beta|\,Jr_3D\exp\big(kh(Q)+CD(r_1+r_2)+CWr_3D\big)\\
     &\le |\xi-\beta|\,e^{C_{13}\varpi(Q)D}.
 \end{split}
\]
No estimate on the other conjugates of $\beta$ enters here.
Combining with \eqref{factor}, \eqref{spec}, \eqref{lower} and
\eqref{upper} yields
\[
 -\log|\xi-\beta|\ll \Lambda\varpi(Q)D
         \ll W^{9+\epsilon}V^{36+4\epsilon}
         \ll T^{9+\epsilon}\Lambda^{36+4\epsilon}.
\]
Here the power of $V$ is $1+2+33+4\epsilon$, and $V\le(C_7+1)\Lambda$.
\end{proof}

Every bound used to specify the thresholds comes from a fixed number
field, coefficient norms, the explicit radii, or inequalities
between powers of $W$ and $V$. The classification of invariant
subvarieties is used only to exclude a common factor. No effective
version of that classification is required. Density and escape are
hypotheses on the data.

\section{Several values}\label{several}
We now treat products of $n$ values for maps of a common degree. In
two coordinates the terms that may cancel lie on a line. In three
or more they may lie on a face of higher dimension. We therefore
first reduce a hypersurface to plane equations by intersecting it
with its pullbacks, and then avoid the plane equations at separated
sample indices.

Let $n\ge2$ and let $f_1,\ldots,f_n\in K[X]$ be monic of degree
$d\ge2$, none exceptional. Write $\Phi=(f_1,\ldots,f_n)$ for their
coordinatewise action. Fix $a\in K^n$ whose orbit
$x_j=\Phi^{\circ j}(a)$ is Zariski dense in $\mathbb A^n$ and escapes
in each coordinate. Write $x_{i,j}$ for coordinate $i$ at time $j$
and $\phi_i\sim X$ for the normalized B\"ottcher coordinate of
$f_i$. Since $K$ is any number field containing the coefficients, we may
enlarge it to contain an algebraic starting point. The starts may
therefore be arbitrary algebraic numbers, as in Theorem~\ref{measure}. The
constants then depend on $K$ and $a$, and not on $m$ or $\beta$.
Fix an index $\kappa$ with all $|x_{i,\kappa}|>10/\rho_*$, where the
data of Section~\ref{local} are taken for all the $f_i$ together.
Take $w_i$ with
\[
 w_i^{d^\kappa}=\phi_i(x_{i,\kappa}).
\]
Increasing $\kappa$ preserves this relation. For explicit exponents put
\[
 \begin{split}
 \chi_n&=\binom n2,\qquad \varsigma_0=0,\qquad
 \varsigma_{l+1}=\varsigma_l+10\cdot 2^l(1+\varsigma_l),\qquad
 \varsigma_*=\varsigma_{n-2},\\
 v_n&=(n+1+2^{n-2})(1+\varsigma_*),\qquad
 B_n=\varsigma_*+v_n\bigl(20(\chi_n+2)+12\chi_n\bigr).
 \end{split}
\]

\begin{theorem}\label{nescape}
Suppose that $w_i>1$ for all $i$. Let $U\ge2$. If
$R\in K[X_1,\ldots,X_n]$ is nonzero of total degree and height at
most $U$, then
\[
 R(x_j)\ne0\quad\text{for some } j\text{ with } U\le d^j\le C U^{B_n}.
\]
\end{theorem}

No density test enters the constant. For $m\in\Z^n\setminus\{0\}$
and $\beta\in\Qbar^\times$ put
\[
 \xi=\prod_i w_i^{m_i},\qquad
 T_n=2+\|m\|_1+[\Q(\beta):\Q]+h(\beta).
\]

\begin{theorem}\label{nvalues}
Suppose that $w_i>1$ for all $i$. Then
\[
 \log|\xi-\beta|\ge -C\,T_n^{A_n},\qquad A_n=(2n+2)B_n+n+2,
\]
with $C$ effective in the fixed data.
\end{theorem}

For arbitrary phases put
\[
 a_d=\max(12,1+\lceil\log_2 d\rceil),\qquad
 M_d=20+(2\chi_n+1)a_d,\qquad
 B(n,d)=\varsigma_*+v_n(M_d+2\chi_na_d).
\]

\begin{theorem}\label{ncomplex}
For arbitrary $w_i$ with $w_i^{d^\kappa}=\phi_i(x_{i,\kappa})$,
\[
 \log|\xi-\beta|\ge -C\,T_n^{A(n,d)},\qquad A(n,d)=(2n+2)B(n,d)+n+2.
\]
\end{theorem}

For $n=2$ Theorem~\ref{measure} is sharper. The rest of this
section proves the three theorems.

\subsection{Degree growth when all pairs are independent}
We use the inverse function $A_f$ of Section~\ref{local}, with
$\tau_f(A_f(t))=A_f(t^d)$.

\begin{lemma}\label{branches}
Let $f$ be one of the maps, $q\ge1$ and $B\ge1$ an integer. On the
curve
\[
                  f^{\circ q}(x)=f^{\circ q}(y)
\]
the sum of the degrees in $y$ of all irreducible factors over $\C$
with both partial degrees at most $B$ is at most
\begin{equation}\label{branchbound}
                     \mathcal J_d(B)=(B+1)^2(2dB^2+2B).
\end{equation}
\end{lemma}

\begin{proof}
We first prove that for a nonzero polynomial $P$ of partial degrees
at most $B$,
\begin{equation}\label{branchorder}
                  \operatorname{ord}_0 P(A_f(t),t)\le 2dB^2+2B.
\end{equation}
Factor over $\C$. Factors in a single variable contribute at most
their degrees. For an irreducible factor $h_1$ of partial degrees
$r',l'>0$ form
\[
                G=\Theta_f(X)^{r'} h_1(\tau_f(X),Y^d).
\]
It has partial degrees at most $dr',dl'$. If $h_1\mid G$, invert the
first coordinate on the curve and take the affine closure. The
generic point avoids all denominators. The resulting curve maps into
itself under $(f,Y^d)$. This map is finite, so the curve is
invariant. This contradicts Medvedev and Scanlon
\cite[Theorem~2.30]{MS} in the form of Nguyen
\cite[Proposition~2.5(a)]{Ng}: an irreducible periodic variety is a
product across the nonexceptional and the power blocks, whereas both
projections of the curve are dominant. Thus
$\operatorname{Res}_X(h_1,G)\ne0$. Its degree in $Y$ is at most
$2dr'l'$. The resultant belongs to the ideal of the two polynomials.
At $(A_f(t),t)$ the second polynomial is a unit times
$h_1(A_f(t^d),t^d)$. Hence the order of $h_1(A_f(t),t)$ is at most
$2dr'l'$. Summing over the factors with multiplicities and using
$\sum r'l'\le B^2$ gives \eqref{branchorder}.

Take the coefficients in $t$ through degree $2dB^2+2B$ of the columns
\[
             A_f(t)^i\big(A_f(Zt)/Z\big)^j,\qquad 0\le i,j\le B .
\]
Row $k_0$ has entries polynomial in $Z$ of degree at most $k_0$. At
$Z=0$ the columns are those of $A_f(t)^i t^j$, so
\eqref{branchorder} gives full rank. A maximal minor nonzero at zero
has degree at most $\mathcal J_d(B)$.

Put $D=d^q$ and substitute $x=1/A_f(t)$. Over $\C((t))$ the $D$ roots
in $y$ are exactly $1/A_f(\zeta t)$ with $\zeta^D=1$. The functional
equation gives the equality, and distinct leading terms give
simplicity. Each factor contributes as many of these roots as its
degree in $y$. A factor counted in \eqref{branchbound} yields, by
reversing both variables, a nontrivial relation between the columns
at $Z=\zeta$. Thus all these distinct $\zeta$ are zeros of the same
minor.
\end{proof}

\begin{lemma}\label{imagedegree}
Let $V_0\subsetneq\mathbb A^n_{\C}$ be irreducible with all
projections onto pairs of coordinates dominant. If $V_0$ and
$\Phi^{\circ q}(V_0)$ have degree at most an integer $E\ge1$, then
\[
                 d^q\le E^2\mathcal J_d(2E^2)\le c_d(E+1)^{10},
                 \qquad c_d=108(d+1).
\]
\end{lemma}

\begin{proof}
Choose a minimal algebraically dependent list of coordinates on
$V_0$. Its size is at least three. The same sublists are independent
after the iterate, since each original coordinate is integral over
its image. The closures of the two projections are irreducible
hypersurfaces of degree at most $E$. Here we use the degree
inequality for a linear projection. One can cut the image by generic
affine linear equations to its degree many points in the actual image
with fibers of the generic dimension. Cut those fibers by further
generic affine hyperplanes in the source to get at least one point
per fiber. Affine B\'ezout gives the inequality.

Write the equations as $H(x,y,z)=0$ and $H'(X,Y,Z)=0$, where
$y=(y_1,\ldots,y_u)$ and $u\ge1$. Write $F_x,F_y,F_z$ for the
corresponding iterates. Let $X,y_1,\ldots,y_u$ be independent over
$\C$. Take all $D=d^q$ distinct roots $x_i$ of $F_x(x_i)=X$, and for
each choose a root $z_i$ of $H(x_i,y,z_i)=0$ in a common algebraic
closure. The tuples are generic on the first hypersurface since
$x_i,y$ are independent. Their images satisfy $H'$. There are at
most $E$ values of $F_z(z_i)$ since $X,F_y(y)$ are independent. A
single $z_i$ occurs at most $E$ times since $y,z_i$ are independent
and $H$ involves $x$.

Fix one class with the same image in the last coordinate and label a
member with index $0$. Put $L=\overline{\C(X,y_2,\ldots,y_u)}$. Each
$z_i$ is transcendental over $L$ by independence after omission of
$y_1$. In particular the pair $(z_0,z_i)$ is generic over $L$ on a
curve in $F_z(Z)=F_z(Z')$. Its equation is a factor over $\C$, since
these irreducible factors remain irreducible over $L$.

Eliminate $y_1$ between $H(x_0,y,Z)$ and $H(x_i,y,Z')$ over $L$.
Their resultant is nonzero. Indeed a common root would be algebraic
over each of $L(Z)$ and $L(Z')$ for independent indeterminates. Such
a root lies in $L$, since otherwise both indeterminates would be
algebraic over the field generated by the root. But the coefficients
in $Z$ of the first polynomial are coprime in
$\C(x_0,y_2,\ldots,y_u)[y_1]$ by primitivity and irreducibility.
They remain coprime over $L$. The resultant has total degree at most
$2E^2$ and vanishes on the pair. Hence the indicated factor has
degree at most $2E^2$. Above the transcendental $z_0$,
Lemma~\ref{branches} bounds the number of distinct $z_i$ in the class
by $\mathcal J_d(2E^2)$. The two bounds by $E$ give the assertion.
\end{proof}

\subsection{Reduction to plane equations}
We first give an elimination estimate. It lets us retain components
of different dimensions without a height estimate for a cycle.

\begin{lemma}\label{elimination}
Let $W_0$ be a geometric irreducible component of the common zero
set of at most $m_0$ equations over $K$ in $n$ variables, of degrees
and heights at most $L_0\ge2$. Suppose the coordinates $X_i,X_j$ on
$W_0$ are algebraically dependent. There is a nonzero polynomial over
$K$ in this pair vanishing on $W_0$ of degree and height at most
$C(n,m_0)L_0^{n+1}$, with an effective constant.
\end{lemma}

\begin{proof}
Take $L_0$ integral by rounding up. Discard zero equations and
normalize each remaining polynomial $P_b$ at a coefficient equal to
1. Let $\mathcal T$ be a transcendence basis of coordinate functions
on $W_0$. If $X_i$ is nonconstant, include $X_i$ and omit $X_j$, and
take $X_j$ as the target. If $X_i$ is constant, take it as target and
omit it. Denote the other $k_1=n-|\mathcal T|$ variables outside
$\mathcal T$, including the target, by $Z_1,\ldots,Z_{k_1}$, with
target $Z_{a_0}$.

Over $\overline{\C(\mathcal T)}$ the generic point of this component
gives an isolated common zero $z$ in the $Z$'s. Indeed the minimal
prime survives localization at nonzero polynomials in $\mathcal T$
and becomes maximal since all the remaining coordinates are
algebraic. Under algebraic closure the finite component splits into
points, disjoint from the other components. No other minimal prime
was contained in this maximal prime.

Take $k_1$ linear combinations $Q_c=\sum_b u_{cb}P_b$ with
independent indeterminates $u_{cb}$ as coefficients,
$1\le c\le k_1$. The point stays isolated over the algebraic closure
with these parameters. At each step every positive dimensional
component through it left by the preceding equations has some $P_b$
nonzero on it. The next row of independent coefficients therefore
cuts its dimension by at least one. Components missing the point
cannot contribute.

Homogenize in $Z$ to degree $L_0$ with $Z_0$. Use the forms
\[
             Q_c^h+\epsilon Z_c^{L_0},\quad 1\le c\le k_1,
             \qquad YZ_0-Z_{a_0}.
\]
Take as columns all monomial multiples of these forms of degree
$h_0=k_1(L_0-1)+1$ in $Z_0,\ldots,Z_{k_1}$, with rows indexed by
monomials of that degree. Some full row minor
$P(u,\epsilon,\mathcal T,Y)$ is nonzero. Indeed for the pure powers
$Z_c^{L_0}$ and $Z_0-Z_{a_0}$ the columns span the whole space.
Modulo the linear form there are only $k_1$ variables left, and
every monomial of degree $h_0$ contains a pure power. Select a basis
of these columns. For the corresponding minor at $Y=1$ the
coefficient at the highest possible power of $\epsilon$ is the
determinant of that basis.

At an affine common zero of the perturbed equations with target $Y$,
evaluation is a nonzero linear functional killing all columns. Hence
the minor vanishes. Write $P=\epsilon^{\nu_0}P_1$, where
$P_1(u,0,\mathcal T,Y)$ is a nonzero polynomial. We claim
$P_1(u,0,\mathcal T,z_{a_0})=0$. In affine $(Z,\epsilon)$-space over
the enlarged parameter field, the $k_1$ perturbed equations have a
component of dimension at least one through $(z,0)$ by the height
theorem for ideals. No such component lies in $\epsilon=0$, by
isolation. Thus $P_1(u,\epsilon,\mathcal T,Z_{a_0})$ vanishes on a
dense open set of this component and hence at the point.

Take a nonzero coefficient in $u$ in the polynomial
$P_1(u,0,\mathcal T,Y)$. It still vanishes at the target. When $X_i$
is nonconstant, the other members of $\mathcal T$ are independent
over $\C(X_i,X_j)$, since $X_j$ is algebraic over $\C(X_i)$. Extract
any nonzero coefficient in those other members. When $X_i$ is
constant, extract in all of $\mathcal T$. The resulting polynomial
lies in $K[X_i,X_j]$, is nonzero and vanishes on $W_0$. This works
even if $W_0$ has a larger field of definition.

There are $\binom{h_0+k_1}{k_1}=O_n(L_0^{k_1})$ rows. Each entry has
degree at most $L_0+2$ in the parameters and coefficients among
$0,\pm1$ and those of the normalized equations. Its number of terms
is at most $2+m_0(L_0+1)^n$. The local coefficient norm of each
equation is at least 1. A determinant expansion, with the maximum at
finite places and the sum at infinite places, bounds the height by
the sum over rows of these contributions plus the logarithm of the
factorial of the matrix size. Coefficient extraction does not
increase projective height. The degree is at most the number of rows
times $L_0+2$. This proves the lemma.
\end{proof}

\emph{The intersections.} Begin with $V_0=\{R=0\}$ and $S_0=0$. A
nonzero constant needs no argument. At step $l$ the equations are
$R\circ\Phi^{\circ t}$ at no more than $2^l$ indices
$0\le t\le S_l$. The sum of the degrees of the geometric components
is at most
\[
                  E_l=\lceil U d^{S_l}\rceil^{\,2^l}.
\]
This is affine B\'ezout applied one equation at a time. Components
contained in the next equation can be retained at their old degrees.
Choose the least positive integer $q_l$ with
$d^{q_l}>c_d(E_l+1)^{10}$, and put
\[
        V_{l+1}=V_l\cap(\Phi^{\circ q_l})^{-1}(V_l),\qquad
        S_{l+1}=S_l+q_l.
\]
These are equations of the stated form by induction. In particular
\begin{equation}\label{shifts}
                     d^{S_l}\ll U^{\varsigma_l}.
\end{equation}

Consider the components of $V_l$ with all pair projections dominant.
If there are any, let $r_l$ be their largest dimension. A component
of $V_{l+1}$ with this property is contained in one such component of
$V_l$. Its image is also contained in one, since the maps on pairs
are dominant. Its image is closed and of the same dimension by
finiteness. If the dimension were $r_l$, both containments would be
equalities, contrary to Lemma~\ref{imagedegree}. If there were no
such components, none can appear. Every such dimension is at least
two and at most $n-1$. Consequently after $n-2$ steps each component
has a deficient projection to some pair. This includes $n=2$, when
no cut is made.

Put $S=S_{n-2}$. The final equations have degrees and heights
$\ll Ud^S$. To check the latter, normalize $R$ at one coefficient.
At finite places use the Gauss norm and at infinite places the sum of
absolute coefficients. With these norms the positive logarithms for
iterates of $f_i$ obey $a_{t+1}\le da_t+\log^+\|f_i\|$ at each place.
Their local bounds sum with the usual weights to $O(d^t)$.
Substitution into $R$ adds at most $U$ times the maximum of these
logarithms at each place, besides $h(R)+n\log(U+1)$ globally.

Choose one deficient pair per component and use
Lemma~\ref{elimination}. Multiply the polynomials assigned to each
pair, taking 1 for an empty product. There are at most $E_{n-2}$
factors in all. The coefficient sum norm at infinity costs at most
twice the logarithm of one plus the degree per plane factor in
addition to its height. By \eqref{shifts} the resulting $\chi_n$
nonzero polynomials $P_{ik}$ over $K$ have degrees and heights at
most
\begin{equation}\label{planecomplexity}
                           \widetilde U=C_0 U^{v_n}.
\end{equation}
Here $C_0$ may be increased effectively. Every point of $V_{n-2}$
lies on at least one of these plane equations in its indicated pair.
In particular, if $R$ vanishes throughout an orbit interval
$[j,j+S]$, then at time $j$ some $P_{ik}$ vanishes. The pairs and
polynomials are fixed independently of $j$.

\subsection{Separated visits}
The density of the full orbit implies density of every pair and of
every tail. Write $\lambda_i=\log w_i>0$. For $j$ sufficiently large
and $D=d^j$ we have $1/x_{i,j}=A_i(w_i^{-D})$, where $A_i$ is the
inverse function of $f_i$. By increasing $C_0$ we may assume
$1/\widetilde U\le\lambda_i\le\widetilde U$ and all the local
thresholds of Section~\ref{local}. Consider the $\chi_n+1$ indices
\[
  j_t=\lceil 20(\chi_n+2)\log_d \widetilde U\rceil
     +t\lceil12\log_d \widetilde U\rceil,\qquad 0\le t\le \chi_n.
\]
Suppose a single polynomial $P$ from \eqref{planecomplexity} vanishes
on its pair at two of them. Denote the powers of $d$ there by
$D_0<D_1$ and put $R_*=D_1/D_0$. Thus
\begin{equation}\label{samples}
          D_0\ge \widetilde U^{20(\chi_n+2)},\qquad
          \widetilde U^{12}\le R_*\le d^{\chi_n}\widetilde U^{12\chi_n}.
\end{equation}
Write $\lambda,\mu$ for the two rates. The argument of
Section~\ref{escape} applies at each of the two indices with
$r=H=\widetilde U$. We record the explicit forms. At an endpoint of
maximum weight $\lambda i+\mu l$ normalize the coefficient to 1. All
support points within $1/(4\widetilde U^2)$ of the maximum lie on a
single line, since the integer determinant of two difference vectors
times $\lambda$ has modulus at most
$2\widetilde U/(4\widetilde U^2)<\lambda$. If the endpoint were alone
in this range, the other terms and the relative errors
$O(\widetilde U\exp(-D/\widetilde U))$ could not cancel it. Take the
full line in primitive direction $\sigma(q,-p)$ away from the
endpoint, with $1\le p,q\le\widetilde U$ and $\sigma=\pm1$. After
division by the leading exponential, the sum on that line with the
orbit entries replaced by their leading terms is $\mathcal V(t^D)$,
where
\[
     t=\exp(\sigma(q\lambda-p\mu))\le1,\quad \mathcal V(0)=1,\quad
             1\le\deg\mathcal V\le\widetilde U,\quad
             h(\mathcal V)\le \widetilde U.
\]
The omitted terms and errors have modulus at most
$\exp(-D/(8\widetilde U^2))$ by the coefficient bounds. Factoring
$\mathcal V$ gives nonzero roots $\eta_0,\eta_1$ with
\[
 |\eta_i-t^{D_i}|\le e^{-D_i/(10\widetilde U^3)},\qquad
 h(\eta_i)\le 2\widetilde U^4.
\]
Both roots lie in a field of degree at most
$k\widetilde U^2\le\widetilde U^3$. With
$\delta_0=e^{-D_0/(10\widetilde U^3)}$, \eqref{samples} gives
$(1+\delta_0)^{R_*}\le 3$. Consequently
\[
 |\eta_1-\eta_0^{R_*}|\le (1+3R_*)\delta_0
                        <\exp(-5R_*\widetilde U^7).
\]
The product formula forces equality of the two algebraic numbers,
since the difference has height at most $5R_*\widetilde U^4$. A root
which is not a root of unity has height greater than
$\widetilde U^{-4}$ by Lemma~\ref{nontorsion}. By \eqref{samples} its
power would have height greater than $2\widetilde U^4$. Thus the
roots are roots of unity and
\begin{equation}\label{transfer}
 0\le1-t^{D_0}\le1-t^{D_1}\le e^{-D_1/(10\widetilde U^3)}.
\end{equation}

Take an irreducible $K$-factor $\mathcal C$ of the reversed plane
polynomial through the earlier reciprocal point. Write $f,g$ for the
pair of maps and set
\[
 L(z)=\mathcal C(A_f(z^p),A_g(z^q)),\qquad z_0=e^{-\mu D_0/q}.
\]
A coefficient of $\mathcal C$ is set to 1. Its height is at most
$2\widetilde U^4$ by Lemma~\ref{factorheight}. The second argument
is exact at $z_0$. The ratio between the smaller and the larger
positive input to the first inverse is $t^{D_0/q}$. By
\eqref{transfer} their difference is at most
$e^{-D_1/(10\widetilde U^3)}$. The derivative estimates give
$|L(z_0)|\le e^{-D_1/(20\widetilde U^3)}$.

On the other hand $\mathcal C$ cannot divide its cleared pullback,
since this would put the dense reciprocal tail in the curve. The
resultant with that pullback gives
$m_0=\operatorname{ord}_0 L\le 2d\widetilde U^3\le\widetilde U^4$,
and the one-variable case is immediate. The coefficient bounds of
Section~\ref{local} give $h([z^i]L)\ll\widetilde U^4$ for
$i\le\widetilde U^4$, so the first nonzero coefficient has modulus at
least $e^{-6\widetilde U^6}$. At the chosen embedding the coefficients
satisfy $|[z^i]L|\le\exp(3\widetilde U^5+3\widetilde U^2 i)$. The sum
of the higher terms divided by $z_0^{m_0}$ is less than half the
lower bound since $z_0\le e^{-D_0/\widetilde U^2}$. As
$z_0\ge e^{-\widetilde U D_0}$,
\[
 |L(z_0)|\ge\tfrac12 e^{-6\widetilde U^6-\widetilde U^5D_0}
           >e^{-D_1/(20\widetilde U^3)}.
\]
This contradiction proves that a given pair cannot cover two sample
indices.

\begin{proof}[Proof of Theorem~\ref{nescape}]
If $R$ vanished from $j_0$ through $j_{\chi_n}+S$, each sample would be
covered by one of the $\chi_n$ plane equations. Two samples would share
an equation. Thus some index in this interval avoids $R$. By
\eqref{shifts}, \eqref{planecomplexity} and \eqref{samples} we have
$d^{j_0}\ge U$ and $d^{j_{\chi_n}+S}\ll U^{B_n}$.
\end{proof}

\subsection{Proof of Theorem~\ref{nvalues}}
The argument of Section~\ref{finish} works with $n$ orbit variables.
We give the parameters. All implicit constants are effective in the
fixed data. Choose an integer $W\ge T_n$ sufficiently large. Its final
choice will be a fixed multiple of $T_n$, rounded up. Put
\[
 F(t_1,\ldots,t_n)=\prod_i t_i^{-m_i}\Upsilon_{f_i}(t_i)^{m_i},\qquad
 N=W^{n+1},\quad N_Z=W^n,\quad M=\lfloor W^{n+2}/(4k)\rfloor,
\]
and $J=(N+1)^n(N_Z+1)$. The coefficient bounds of
Section~\ref{local} hold for each $\Upsilon_{f_i}$ with
$C_\nu=|d|_\nu^{-1}\max_i(1,\|\Theta_{f_i}\|_\nu)$. Impose total order at
least $M$ on
\[
         \Bigl(\prod_i t_i^{N+m_i^+N_Z}\Bigr)
         P(t_1^{-1},\ldots,t_n^{-1},F(t)) ,
\]
where $P$ has partial degrees at most $N$ in every $X_i$ and $N_Z$ in
$Z$. All monomials are regular after the shift. The number of
rational equations is at most $k\binom{M+n-1}{n}\le J/2$ for large
$W$, since $J\ge W^{n(n+2)}$. The common denominator and the box
argument give a nonzero integral $P$ with $h(P)\ll W^{n+2}$.

For actual partial degrees $r_i$ and $r_Z$ of a polynomial $Q$ put
$\varpi(Q)=\sum_i r_i+Wr_Z$ and define the shifted series and its
total order $\omega(Q)$ as in \eqref{order}. Both are additive. The
loss on passing to actual degrees is at most
$nN+\|m\|_1N_Z\le(n+1)W^{n+1}$. Hence there is an irreducible
nonconstant factor over $K$ with
\[
 \omega(Q)\ge\theta W\varpi(Q),\qquad \theta=1/(8k(n+1)).
\]
Without $Z$ the order is at most $\sum r_i$. For a polynomial in $Z$
alone each nonzero term of degree $j$ starts with exponent vector
$(m_i^+r_Z-m_i j)_i$. These vectors are distinct since $m\ne0$, so
even terms tied for minimum total degree cannot cancel. The order is
at most $\|m\|_1r_Z\le Wr_Z$. Thus the chosen factor involves both
blocks and, by Lemma~\ref{factorheight},
\[
 W\le\varpi(Q)\le(n+1)W^{n+1},\qquad h(Q)\ll W^{n+2}.
\]
Normalize a coefficient to 1.

Let $\Psi(X,Z)=(\Phi(X),Z^d)$ and $R=\operatorname{Res}_Z(Q,Q\circ\Psi)$.
If $R=0$, the argument of Section~\ref{finish} with Nguyen
\cite[Proposition~2.5(a)]{Ng} gives a periodic product hypersurface
across the nonexceptional coordinates and the power coordinate, with
one block unrestricted. This contradicts the partial degrees. The
Sylvester determinant has size $(d+1)r_Z$, and each entry has total
degree at most $dnN$ in $X$. Expanding the determinant gives
\[
 \deg R\ll W^{2n+1},\qquad h(R)\ll W^{2n+2}.
\]
Apply Theorem~\ref{nescape} with $U=C_*W^{2n+2}$ for a fixed
sufficiently large $C_*\ge1$. At the index obtained, the two
polynomials in $Z$ cannot have a common finite root, even after a
degree drop. Thus at that index or the next we obtain
\[
       D=d^j,\qquad W^{2n+2}\le D\ll W^{(2n+2)B_n},
                       \qquad \zeta=Q(x_j,\beta^D)\ne0 .
\]
Iteration gives $h(x_{i,j})\ll D$, so $h(\zeta)\ll\varpi(Q)D$. As
$\zeta\in K(\beta)$, the product formula gives
$|\zeta|\ge e^{-C_1\Delta\varpi(Q)D}$ with $\Delta=[\Q(\beta):\Q]$.

On the fixed polydisk the shifted series has modulus at most
$\exp(C_2W^{n+2})$. Put $t_i=1/x_{i,j}$ and
$\vartheta=\max_i|t_i|/\rho_0$. There are fixed $c_1,c_2>0$ with
$\vartheta\le e^{-c_1D}$ and $\log|x_{i,j}|\le c_2D$. Schwarz's lemma
on the disk $u\mapsto\mathcal A_Q(ut/\vartheta)$, followed by removing
the shift, yields
\[
       |Q(x_j,\xi^D)|\le
       \exp\bigl(C_2W^{n+2}+c_2\varpi(Q)D-c_1\theta W\varpi(Q)D\bigr)
                         \le e^{-c_3W\varpi(Q)D}.
\]
Choose $W=\lceil C_4T_n\rceil$ so that all thresholds hold and this is
at most half the lower bound. If $|\xi-\beta|\le1$, both moduli are at
most $\exp(C_5W)$. Factoring the differences of powers gives
$|Q(x_j,\beta^D)-Q(x_j,\xi^D)|\le|\xi-\beta|e^{C_6\varpi(Q)D}$.
Hence $-\log|\xi-\beta|\ll\Delta\varpi(Q)D\ll T_n^{A_n}$. \hfill$\square$

\subsection{Arbitrary phases}
\begin{proof}[Proof of Theorem~\ref{ncomplex}]
The geometric and elimination arguments above do not use positivity.
From an equation of degree and height at most $U$ we obtain $\chi_n$
plane polynomials with degree and height at most
$\widetilde U=C_0U^{v_n}$. If the equation vanishes on $[j,j+S]$,
with $d^S\ll U^{\varsigma_*}$, some plane equation vanishes at $j$.
Use $2\chi_n+1$ samples spaced by $\lceil a_d\log_d\widetilde U\rceil$,
starting at $\lceil M_d\log_d\widetilde U\rceil$. If all are covered,
one plane polynomial has three visits, with powers $D_0<D<D'$. Each
of $D/D_0$ and $D'/D$ is at least $\widetilde U^{a_d}$ and at most
$d^{2\chi_n}\widetilde U^{2\chi_na_d}$.

At each visit the line of dominant terms gives, as above,
$t=(w_1^q/w_2^p)^\sigma$ with $|t|\le1$ and a root $\eta$ with
$|\eta-t^{D}|\le e^{-D/(10\widetilde U^3)}$,
$[K(\eta):K]\le\widetilde U$ and $h(\eta)\le2\widetilde U^4$. For
either successive ratio $R'$ of the three powers, the difference of
the corresponding root and the preceding root raised to $R'$ has
height at most $5R'\widetilde U^4$ and absolute degree at most
$k\widetilde U^2$. Its modulus is at most
$(1+3R')e^{-D_0/(10\widetilde U^3)}$ by telescoping. The definition
of $M_d$ makes this less than $e^{-5kR'\widetilde U^6}$. The two power
identities follow. As before all three roots are roots of unity. The
number of iterations from the first to the second visit is at least
$a_d\log_d\widetilde U$, hence at least
$\lceil\log_2(\Pi_d\widetilde U)\rceil$ for large $\widetilde U$, with
$\Pi_d$ as in Section~\ref{escape}. Thus the middle root has order
prime to $d$.

Apply the phase and contact steps of Section~\ref{escape} at the
middle and the last visit, with explicit forms. For
$z=t^D/\eta$ and $R'=D'/D$ we get
$|z-1|\le(2/R')e^{-D'/(10\widetilde U^3)}$. Choose $\alpha,\gamma$ in
the group generated by $\eta$ with $\alpha^q/\gamma^p=\eta^{-\sigma}$.
For $u_0=w_1^{-D}$, $v_0=w_2^{-D}$ some root $s_0$ of
$\gamma s_0^q=v_0$ has $|\alpha s_0^p/u_0-1|\le4|z-1|$ and
$e^{-CD}\le|s_0|=e^{-\mu D/q}\le e^{-cD/\widetilde U}$. The factor
$\mathcal C$ through the reciprocal point has height at most
$2\widetilde U^4$, and $L(s)=\mathcal C(A_f(\alpha s^p),A_g(\gamma s^q))$
satisfies $|L(s_0)|\le e^{-D'/(20\widetilde U^3)}$. With the
automorphism of Section~\ref{escape}, the order satisfies
$m_*\le2d^k\widetilde U^3$. The coefficients of $L$ lie in $K(\eta)$,
of absolute degree at most $k\widetilde U$, and have heights
$O(\widetilde U^4+l)$. Hence
$|[s^{m_*}]L|\ge e^{-C'\widetilde U^5}$ and the normalized tail is
smaller than half of this. It follows that
\[
 |L(s_0)|\ge\tfrac12 e^{-C'\widetilde U^5-C''\widetilde U^3D}
        >e^{-D'/(20\widetilde U^3)},
\]
since $D\ge\widetilde U^{12}$ and $D'/D\ge\widetilde U^{12}$. No
intervening visits were used. This contradiction shows that
Theorem~\ref{nescape} holds for arbitrary phases with exponent
$B(n,d)$. In the proof of Theorem~\ref{nvalues} the analytic
evaluation uses the actual complex number $\xi^{d^j}$, and the disk
estimate and the difference of powers use only moduli. This gives the
exponent $A(n,d)$.
\end{proof}

\subsection{A single value}\label{single}
For one map the measure holds with a much smaller exponent. Let
$f\in K[X]$ be monic of degree $d\ge2$ and not exceptional. Let
$a\in K$ have an escaping orbit with $|x_\kappa|>10/\rho_*$, where
$x_j=f^{\circ j}(a)$, and take $w$ with
$w^{d^\kappa}=\phi_f(x_\kappa)$. For $h_0\in\Z\setminus\{0\}$ and
$\beta\in\Qbar^\times$ put
\[
 T=2+|h_0|+[\Q(\beta):\Q]+h(\beta).
\]

\begin{proposition}\label{singlevalue}
There is an effective constant $C$, depending only on the fixed data,
such that
\[
 \log|w^{h_0}-\beta|\ge -C\,T^{7}.
\]
\end{proposition}

Becker \cite[Corollary~2]{Becker94} proves for a nonlinear B\"ottcher
function $F$ with respect to polynomials $p,q$ of the same degree with
algebraic coefficients, one of them nonexceptional, and an algebraic
point $\alpha$ in the domain of $F$, an inequality
$\log|P(F(\alpha))|\ge-C\,t(P)^4$ for all nonzero $P\in\Z[y]$, where
$t(P)=\deg P+\log H(P)$ and $H(P)$ is the largest coefficient. The
inequality is printed with the opposite sign, which is a misprint. The
constant depends on $F$ and $\alpha$. He deduces
$|F(\alpha)-\xi|>\exp(-C\,t(\xi)^4)$ for algebraic $\xi$, with
$t(\xi)=[\Q(\xi):\Q]+\log H(\xi)$. Take $p=f$ and $q=z^d$. Then
$F=\phi_f$ is such a function, and the bound is comparable with the case
$h_0=1$ of Proposition~\ref{singlevalue}. The function $\phi_f^{h_0}$ is
not asymptotic to a linear function for $|h_0|\ne1$, so Corollary~2 does
not apply to it in the form stated. Proposition~\ref{singlevalue} is
uniform in $h_0$ and in $\beta$. The two bounds are not comparable as
functions of the sizes, since $t(\xi)$ can be as large as
$[\Q(\xi):\Q](1+h(\xi))$, whereas $T$ is a sum. For $h_0=1$ and a number
$\beta$ of small degree, Becker's exponent is smaller. We state the
proposition once, here, and use it in Section~\ref{unequal}.

\begin{proof}
Take $W$ to be the ceiling of a sufficiently large fixed multiple of
$T$. Use partial degrees $N=W^2$ and $N_Z=W$ in $X,Z$, and impose order
$M=\lfloor W^3/(4k)\rfloor$ at zero on
\[
           t^{N+h_0^+N_Z} P\bigl(1/t,\phi_f(1/t)^{h_0}\bigr),\qquad
           h_0^+=\max(h_0,0).
\]
There are at most $kM$ rational equations, fewer than half the
$(N+1)(N_Z+1)$ columns. The coefficient estimates, common integer
denominator and box argument of Section~\ref{finish} apply in one
variable. Thus a nonzero integral solution has height $O(W^3)$.

Passing to actual partial degrees loses at most
$N+|h_0|N_Z\le2W^2$ in order. The weight $\varpi(Q)=r_X+Wr_Z$ for
partial degrees $r_X,r_Z$ and the order with shift $r_X+h_0^+r_Z$ both
add on products. Some irreducible $K$-factor $Q$ has shifted order at
least $cW\varpi(Q)$ for a fixed $c>0$. A polynomial in $X$ alone has
shifted order at most $r_X$. For $Z$ alone the leading exponents
$h_0^+r_Z-h_0j$ are distinct and at most $|h_0|r_Z$. Thus $Q$ is mixed
and $W\le\varpi(Q)\le2W^2$. Its height is $O(W^3)$ by
Lemma~\ref{factorheight}. Normalize a coefficient to 1. The resultant
\[
              R(X)=\operatorname{Res}_Z\bigl(Q(X,Z),Q(f(X),Z^d)\bigr)
\]
is nonzero by Nguyen \cite[Proposition~2.5(a)]{Ng}, as in
Section~\ref{finish}. The Sylvester determinant has $O(W)$ rows,
entry degree $O(W^2)$ and summed local logarithmic norm $O(W^3)$.
Thus $\deg R\ll W^3$ and $h(R)\ll W^4$.

Every root of $R$ has height at most $h(R)+\log(1+\deg R)$ by
Lemma~\ref{rootheight}. But $h(x_j)\asymp d^j$ for large $j$, by the
local growth at the chosen embedding and the global height
recursion. At the first $j$ with $d^j\ge C_0W^4$ for a large fixed
$C_0$ we have $R(x_j)\ne0$. At this or the next index we therefore
have $D=d^i\asymp W^4$ and $Q(x_i,\beta^D)\ne0$.

The comparison of Section~\ref{finish} uses no lower bound on the
number of coordinates. The algebraic evaluation has height
$O(W^3+\varpi(Q)D)=O(\varpi(Q)D)$, so its modulus is at least
$\exp(-C_1[\Q(\beta):\Q]\varpi(Q)D)$. The analytic evaluation at
$w^{h_0D}$ has modulus at most
$\exp(C_2W^3+C_3\varpi(Q)D-c_4W\varpi(Q)D)$ by Schwarz's lemma at
$1/x_i$ after the shift. It is smaller than half the first bound by
the choice of the multiplier in $W$. If $|w^{h_0}-\beta|\le1$,
factoring differences of powers bounds the difference of the two
evaluations by $|w^{h_0}-\beta|\exp(C_5\varpi(Q)D)$, since
$|w^{h_0}|,|\beta|\le e^{O(W)}$. This gives the exponent $1+2+4=7$.
\end{proof}

\section{Maps of different degrees}\label{unequal}
For maps of different degrees the exceptional characters are not
given by a single classification. We determine them and then prove
the measure when only one class of degrees is active. Several active
classes, and multiplicatively independent degrees at fixed starting
points, are not covered.

Let $f_1,\ldots,f_n\in K[X]$ be monic of degrees $d_i\ge2$, none
exceptional. Let $a_i\in K$ escape at the chosen embedding. As in
Section~\ref{several}, enlarging $K$ allows any algebraic starts. Write
$\phi_i$ for the normalized B\"ottcher coordinate of $f_i$. We allow
any $w_i$ with
\[
              w_i^{d_i^{\kappa_i}}=\phi_i(f_i^{\circ \kappa_i}(a_i))
\]
at a fixed index in an invariant exterior chart. All $|w_i|>1$. We
put $T=2+\|m\|_1+[\Q(\beta):\Q]+h(\beta)$ in this section.

\subsection{The exceptional characters}\label{lattice}
Partition the indices by $i\sim j$ when $d_i^u=d_j^v$ for some
positive integers $u,v$. Within each class $B$ choose a common degree
$d_B=d_i^{r_i}$ and put $\tilde f_i=f_i^{\circ r_i}$. Such a degree
exists by taking common multiples of the exponents of one reference
degree. The normalized exterior coordinate of $\tilde f_i$ is still
$\phi_i$ by the functional equation and uniqueness. Each
$\tilde f_i$ remains nonexceptional. Indeed the normalized coordinate
of an exceptional iterate is algebraic over $\C(Z)$, by the explicit
power and Chebyshev uniformizations. The same would then hold for
$f_i$, contrary to the classification of algebraic B\"ottcher
functions \cite[Theorem~1]{BB}.

For the synchronized tuple in $B$, take the closure of a sufficiently
late orbit on one residue class of a common period of the components.
The closures of consecutive tails stabilize by Noetherianity. The
finite split map maps the stable closure onto itself and permutes its
irreducible components. The tail is dense in the stable closure, so
the translates of one component are all the components. At the
period of the permutation the corresponding subsequence is dense in
its component. Escape excludes a constant coordinate. By Xie
\cite[Proposition~3.17 and Remarks~4.15--4.17]{Xi} this component is
a product of curves $C_J$ for a partition of $B$ into sets $J$. A
singleton uses the whole projective line. Let $e_i$ be the degree of
the projection from $C_J$ to factor $i\in J$. All $e_i$ are positive.
Two indices in $B$ belong to the same $J$ precisely when the
synchronized pair orbit is not dense. The projections of the orbit
onto one representative of each $J$ in $B$ are jointly dense. Passing
to a higher common power or advancing by a common synchronized
iterate preserves the partition and the ratios $e_i/e_j$ within each
$J$.

For $m\in\Z^n$ define
\begin{equation}\label{latticedef}
         c_J(m)=\sum_{i\in J} e_i m_i,\qquad
         \mathcal L=\{m:c_J(m)=0\text{ for every }J\}.
\end{equation}
Within $B$, Xie \cite[Theorem~4.18]{Xi} shows that the product of
powers is a root of unity precisely when the sums for the sets $J$
in $B$ vanish. We apply this theorem far along the common orbit,
where every coordinate value is the given $w_i$ raised to the same
power $d_B^{t}$. A number is a root of unity exactly when a positive
integral power is one. Thus the conclusion holds for the prescribed
choices. In particular, for $i,j\in J$,
\[
                   w_i^{e_j}/w_j^{e_i}\in\mu_\infty .
\]
Choose one $j(J)$ per curve and a fixed multiple $e$ of all the
$e_{j(J)}$. There is a fixed finite group of roots of unity such that
for every $m$
\begin{equation}\label{reduction}
     \Bigl(\prod_i w_i^{m_i}\Bigr)^{e}
         =\zeta(m)\prod_J w_{j(J)}^{\,e c_J(m)/e_{j(J)}}
\end{equation}
with $\zeta(m)$ in this group. Every vector in $\mathcal L$ therefore
gives a root of unity. The converse within a single class follows
from the same theorem. For a product involving distinct classes the
converse is not covered by our results.

Only the representative values with nonzero exponent in
\eqref{reduction} need be retained. Their new exponents have sum of
absolute values $O(\|m\|_1)$. Replacing $\beta$ by
$\beta^{e}/\zeta(m)$ costs a fixed factor in degree and height. If
$\xi=\prod_i w_i^{m_i}$ and $|\xi-\beta|\le1$, then
\[
                  |\xi^{e}-\beta^{e}|\le |\xi-\beta|\exp(C(1+\|m\|_1))
\]
by the difference of powers. Thus a measure for the representatives
with any exponent at least $1$ transfers with the same exponent.

The density of the original orbit does not ensure $\mathcal L=0$.
For $f=X^2-1$, $f^{\circ2}$ and a common large positive integer start
the orbit is dense, as in the introduction. Synchronizing replaces
the maps by two copies of $f^{\circ2}$, and the diagonal gives
$e_1=e_2=1$. The lattice consists of the vectors with $m_1+m_2=0$.

\subsection{One active class}
A degree class is active when at least one of its $c_J(m)$ is
nonzero. Let $r_B$ be the number of remaining representatives.

\begin{proposition}\label{oneclass}
If there is exactly one active class $B$, then
\[
                      \log|\xi-\beta|\ge -C T^{A}
\]
with $A=7$ for $r_B=1$, $A=45+5\log_2 d_B$ for $r_B=2$, and
$A=(2r_B+2)B(r_B,d_B)+r_B+2$ for $r_B\ge3$. A maximum over the
finitely many possibilities works uniformly in $m$.
\end{proposition}

The fixed data for the reduction include the projection degrees and
the roots of unity in \eqref{reduction}.

\begin{proof}
For $r_B\ge2$ the representative tuple is dense under the
synchronized action. The maps $\tilde f_i$ have the common degree
$d_B$ and the same normalized exterior coordinates. The prescribed
values satisfy the tail condition for them at every sufficiently
large common index. Apply Theorem~\ref{measure}\,(ii) or
Theorem~\ref{ncomplex} with comparison number $\beta^{e}/\zeta(m)$, and
use \eqref{reduction}.

For $r_B=1$ the right side of \eqref{reduction} is a single value
$w_{j(J)}^{h_0}$ with $h_0=ec_J(m)/e_{j(J)}\ne0$ and $|h_0|\ll\|m\|_1$.
Apply Proposition~\ref{singlevalue} to the map $\tilde f_{j(J)}$ with
the comparison number $\beta^e/\zeta(m)$, and use \eqref{reduction}.
This gives the exponent $7$.
\end{proof}

\section{Inverse values at a common argument}\label{invsec}
This section is the counterpart of the forward measure for the inverse
coordinate $\psi_f=\phi_f^{-1}$. For a complex number $z$ of large
modulus, $\psi_f(z)$ is the point whose B\"ottcher coordinate is $z$.
For $f$ nonexceptional with algebraic coefficients, Becker and
Bergweiler \cite[Theorem~2]{BB} proved that $\psi_f(z)$ is
transcendental at algebraic arguments $z$ of sufficiently large
modulus. Several inverse values at one argument raise a question.
How small can $P(\psi_1(a),\ldots,\psi_n(a))$ be for a polynomial $P$
of given degree and height? Theorem~\ref{inverseorder} gives a
polynomial answer, with the optimal exponent $n$ for the order of
vanishing at infinity, and with no hypothesis on the critical orbits or
on the filled Julia sets.

We bound the order by a multiplicity estimate of Zorin. We apply it to
a rational self-map of a product of projective spaces. The map is built
from the $f_i$, and it fixes the point that corresponds to infinity.
The geometry of the Julia sets plays no role. The input is the
algebraic independence of $\psi_1,\ldots,\psi_n$ over $\C(z)$, which is
due to Nguyen and rests on the classification of Medvedev and Scanlon.
We pass from the order to the values by Lemma~\ref{ordertovalue}.

Let $n\ge2$. Let $K\subset\C$ be a number field and let
$f_1,\ldots,f_n\in K[X]$ be monic of the same degree $d\ge2$. Write
$\phi_i=\phi_{f_i}$ for the normalized coordinate of
Section~\ref{local}, so that $\phi_i(z)\sim z$ and
$\phi_i(f_i(z))=\phi_i(z)^d$. Let $\psi_i=\phi_i^{-1}$ be the inverse
on an exterior neighborhood of infinity. Thus
$\psi_i(z)\sim z$ and $\psi_i(z^d)=f_i(\psi_i(z))$. We use the notation
of Section~\ref{local} for each $f_i$ in place of $f$ and $g$. The field
$K$, the radii $\rho_\nu$ and the constants $C_\nu$ are chosen so that
they serve all the maps. The inverse series of Section~\ref{local} are
$A_i=A_{f_i}$, with $\psi_i(z)=1/A_i(1/z)$.

\begin{theorem}\label{inverseorder}
Suppose that no $f_i$ is exceptional. Suppose that for every pair
$i\ne j$ and every integer $m\ge1$ there are no polynomial $\theta$ and
no nonconstant polynomials $\pi,\varrho$ over $\C$ with
\begin{equation}\label{noconj}
 f_i^{\circ m}\circ\pi=\pi\circ\theta,\qquad
 f_j^{\circ m}\circ\varrho=\varrho\circ\theta .
\end{equation}
There is $C\ge1$ depending only on the maps such that the following
holds. Let $N\ge1$ and let $P$ be a nonzero polynomial in $n$ variables
over $\C$ of total degree at most $N$. Put
\[
 A_P(t)=t^NP\bigl(\psi_1(1/t),\ldots,\psi_n(1/t)\bigr).
\]
Then
\begin{equation}\label{inverseordereq}
 \operatorname{ord}_0A_P\le C(N+1)^n .
\end{equation}
Suppose that $P$ has algebraic coefficients. Write $[P]$ for the
projective point of its coefficients, $H=h([P])$, $E=[K([P]):\Q]$,
and let $\|P\|$ be the largest coefficient modulus at the chosen
embedding. For $a\in\C^\times$ put $L=\log|a|$. If
\begin{equation}\label{inversethreshold}
 L\ge CE\bigl(H+(N+1)^n\bigr),
\end{equation}
then
\begin{equation}\label{inversevalue}
 \log\frac{|P(\psi_1(a),\ldots,\psi_n(a))|}{\|P\|\,|a|^N}
 \ge -C(N+1)^nL .
\end{equation}
\end{theorem}

The hypothesis \eqref{inversethreshold} puts $|a|$ in the disk of
convergence of the inverse series, so that $\psi_i(a)$ is defined. The
absolute value of $a$ is the only datum about the argument in the
bound. Neither its degree nor its height occurs. The threshold grows
with the polynomial test. Theorem~\ref{inverseorder} therefore excludes
every relation of bounded size at a given $a$ of large modulus. It
gives no assertion of independence against unbounded tests at a fixed
$a$. Section~\ref{fixsec} quantifies the failure of the value threshold for relations transported from a minimally dependent list to the forward points of a fixed argument. Nguyen \cite[Question~6.1]{NgLocal} asks whether the values
$\psi_1(a),\ldots,\psi_n(a)$ are algebraically independent over $\Q$
for every algebraic $a$ of sufficiently large modulus, when the $f_i$
are nonexceptional of a common degree and no two have iterates
semiconjugate to a common polynomial. His question has a different
order of quantifiers from \eqref{inversevalue}, and the theorem does
not settle it. For a fixed test the bound \eqref{inversevalue} also
bounds the nonzero absolute value from below.

The theorem makes no assumption on the critical orbits or on the
filled Julia sets. It assumes \eqref{noconj}, which concerns the maps
only and is of the form of the semiconjugacy diagrams that Pakovich
\cite[Theorem~1.3]{Pak} uses to describe algebraic dependencies
between B\"ottcher functions. This hypothesis cannot be dropped. For two copies of one map with the same normalization the
polynomial $X_1-X_2$ vanishes at every argument. The exponent $n$ in
\eqref{inverseordereq} is optimal, by the dimension count in
Section~\ref{invsharp}. The proof of Theorem~\ref{inverseorder} uses
the nonexceptional hypothesis and \eqref{noconj} only through the
independence of $\psi_1,\ldots,\psi_n$ over $\C(z)$. Hence
\eqref{inverseordereq} holds for monic polynomials over $\C$ of a
common degree whenever these functions are independent. The equal
degrees give the single return $t\mapsto t^d$ and a common multiplier
in Lemma~\ref{contactlemma}. Independence over $\C(z)$ in this theorem concerns distinct charts
evaluated at one common input. In the Poincar\'e example
\cite[Example~5.5]{LitAS}, the first output equals the second input.
The two outputs are thus dependent over the field containing both
inputs, even though they are algebraically independent over $\C$.

\subsection{The germs and a rational map}\label{invgerms}
Put $\bar n=n-1$ and $x_i(t)=\psi_i(1/t)$. By Section~\ref{local} the series
$A_i(t)=1/x_i(t)$ is holomorphic near $t=0$, and it has the form
$t\,u_i(t)$ with $u_i(0)=1$. Put
\[
 \Xi_i(t)=t\psi_i(1/t)=t/A_i(t)=1/u_i(t),
\]
so that $\Xi_i(0)=1$. We write $f_i(X)=X^d+\sum_{j=1}^da_{ij}X^{d-j}$.
Substituting $z=1/t$ in $\psi_i(z^d)=f_i(\psi_i(z))$ and multiplying by
$t^d$ gives
\begin{equation}\label{invfe}
 \Xi_i(t^d)=\Xi_i(t)^d+\sum_{j=1}^da_{ij}t^j\Xi_i(t)^{d-j}.
\end{equation}

We change the parameter to the first output. Let
$s=A_1(t)=1/x_1(t)$. It has the form $t+O(t^2)$ and its inverse is
$t=B_1(s)=1/\phi_1(1/s)$. For $2\le i\le n$ put
\[
 g_i(s)=s\,x_i(B_1(s))=s\,\psi_i(\phi_1(1/s)).
\]
Thus $g_i(A_1(t))=x_i(t)/x_1(t)$ and $g_i(0)=1$. Recall
$\Theta_1=\Theta_{f_1}$ and $\tau_1=\tau_{f_1}$ from Section~\ref{local}, and put
$p=\tau_1$. For $2\le i\le n$ and a variable $y$ put
$\widehat f_i(s,y)=s^df_i(y/s)$. This is a homogeneous polynomial of
degree $d$ in $(s,y)$. By \eqref{inversefe} we have $A_1(t^d)=p(A_1(t))$.
Hence $x_i(t^d)=f_i(x_i(t))$ gives
\begin{equation}\label{gfe}
 g_i(p(s))=\frac{\widehat f_i(s,g_i(s))}{\Theta_1(s)}.
\end{equation}
Indeed $g_i(p(s))=x_i(t^d)/x_1(t^d)$ with $s=A_1(t)$, and
$s^d/\Theta_1(s)=1/f_1(1/s)$.

\begin{lemma}\label{invindep}
The series $x_1,\ldots,x_n$ are algebraically independent over $\C(t)$.
The series $g_2,\ldots,g_n$ are algebraically independent over
$\C(s)$.
\end{lemma}

\begin{proof}
We apply Nguyen \cite[Theorem~1.3]{NgLocal} over $\C$ to $f_1,\ldots,f_n$.
The functional equation $\psi_i(z^d)=f_i(\psi_i(z))$ with the leading
coefficient $1$ gives one of his local conjugacies. His theorem
asserts the following. There are $u_1,\ldots,u_n$ in the set $M_d$ of
polynomials commuting with an iterate of $z^d$ such that
$\psi_1(u_1),\ldots,\psi_n(u_n)$ are algebraically dependent over
$\C(z)$ if and only if for some $i\ne j$ an iterate of $f_i$ and an
iterate of $f_j$ are semiconjugate to a common polynomial. The identity
belongs to $M_d$. Suppose that $f_i^{\circ N}\circ\pi=\pi\circ\theta$
and $f_j^{\circ N'}\circ\varrho=\varrho\circ\theta$ with $\pi,\varrho$
nonconstant. Comparing degrees gives $d^N=\deg\theta=d^{N'}$. Thus
$N=N'$, and \eqref{noconj} excludes this. Hence $\psi_1,\ldots,\psi_n$
are algebraically independent over $\C(z)$ for the identity
substitution. The substitution $z=1/t$ gives the first assertion.

The field $\C(t,x_1,\ldots,x_n)$ has transcendence degree $n+1$ over
$\C$. It is generated by $t$, by $s=1/x_1$ and by $y_i=x_i/x_1$ for
$2\le i\le n$. These $n+1$ elements are therefore algebraically
independent over $\C$. A relation $Q(s,g_2(s),\ldots,g_n(s))=0$ with
$Q$ a nonzero polynomial over $\C$ would give $Q(s,y_2,\ldots,y_n)=0$
in $\C((t))$, since $g_i(s)=y_i$ when $s=A_1(t)$. This is impossible.
\end{proof}

Take $X=\mathbb P^1\times\mathbb P^{\bar n}$ with coordinates
$([U:V],[Y_0:Y_2:\cdots:Y_n])$. Put $s=V/U$ and $y_i=Y_i/Y_0$.
Let $\mathcal A(U,V)=V^df_1(U/V)$. This is a homogeneous polynomial of
degree $d$. Define
\begin{equation}\label{invmap}
 \Sigma=\Bigl([\mathcal A(U,V):V^d],\
 [\mathcal A(U,V)Y_0^d:\widehat f_2(VY_0,UY_2):\cdots:
 \widehat f_n(VY_0,UY_n)]\Bigr).
\end{equation}
The two base forms have degree $d$. The fibre forms are bihomogeneous of
bidegree $(d,d)$. In the chart $U=Y_0=1$ the map is
\[
 (s,y)\longmapsto
 \Bigl(p(s),\ \bigl(\widehat f_i(s,y_i)/\Theta_1(s)\bigr)_{2\le i\le n}\Bigr),
\]
since $\mathcal A(1,s)=\Theta_1(s)$ and $s^d/\Theta_1(s)=p(s)$. Let
$q_0=(s,y)=(0,1,\ldots,1)$. At $q_0$ the form $\mathcal A$ equals
$\Theta_1(0)=1$, and $\widehat f_i(0,1)=1$ because $f_i$ is monic. Hence
$\Sigma$ is regular at $q_0$ and $\Sigma(q_0)=q_0$. Every iterate of $\Sigma$ is
regular in a neighborhood of $q_0$, which may depend on the iterate.

On the open set where $UVY_0\ne0$ put
$x_1=1/s$ and $x_i=y_i/s$. This is a birational map to
$\mathbb A^n$. In these coordinates $\Sigma$ is
$\Phi(x)=(f_1(x_1),\ldots,f_n(x_n))$. Indeed the new base coordinate
is $s'=s^d/\Theta_1(s)=1/f_1(1/s)$, so $x_1'=f_1(x_1)$. The new fibre
coordinate satisfies $y_i'/s'=f_i(y_i/s)$. Since $\Phi$ is finite and
surjective, $\Sigma$ is dominant.

Put $\gamma(s)=\bigl([1:s],[1:g_2(s):\cdots:g_n(s)]\bigr)$. This is a
point of $X$ over $\C((s))$. By \eqref{gfe} the point
$\Sigma(\gamma(s))$ equals $\gamma(p(s))$. For a bihomogeneous polynomial
$Q$ of bidegree $(a,c)$, substitution of the vector
$(1,s;1,g(s))$ into \eqref{invmap} gives the vector
$\Theta_1(s)\,(1,p(s);1,g(p(s)))$ on both factors. Hence
\begin{equation}\label{orderscale}
 (Q\circ \Sigma)(1,s;1,g(s))=\Theta_1(s)^{a+c}\,Q\bigl(1,p(s);1,g(p(s))\bigr).
\end{equation}
Here $\Theta_1(0)=1$ and $p(s)=s^d/\Theta_1(s)$ has order $d$. Therefore
\begin{equation}\label{orderdd}
 \operatorname{ord}_s(Q\circ \Sigma)(1,s;1,g(s))
 =d\operatorname{ord}_sQ(1,s;1,g(s)),
\end{equation}
including the case of infinite order. The unnormalized substitution
requires $Q$ to be bihomogeneous. If one added forms of different
bidegrees, the factors $\Theta_1^{a+c}$ would differ and the order of the sum
could drop.

Finally let $P$ be a nonzero polynomial over $\C$ of total degree at
most $N$ and put
\begin{equation}\label{Rpoly}
 R(s,y)=s^NP(1/s,y_2/s,\ldots,y_n/s)
 =\sum_\alpha c_\alpha s^{N-|\alpha|}\prod_{i=2}^ny_i^{\alpha_i}.
\end{equation}
The exponents of $s,y_2,\ldots,y_n$ determine $\alpha_1$ too, so
distinct monomials of $P$ give distinct monomials of $R$. Thus
$R\ne0$, with degree at most $N$ in $s$ and total degree at most $N$ in
$y$. At $s=A_1(t)$ we have $R(s,g(s))=(s/t)^NA_P(t)$. The factor
$s/t=u_1(t)$ is a unit. Hence
\begin{equation}\label{orderequal}
 \operatorname{ord}_0A_P=\operatorname{ord}_sR(s,g(s)).
\end{equation}

\subsection{Contact with stable subvarieties}\label{invcontact}
Let $\Omega$ be an algebraically closed field that contains $\C((s))$
and is complete for a valuation $\operatorname{ord}$ extending
$\operatorname{ord}_s$. For a nonzero vector $\xi$ with entries in
$\Omega$ put $\operatorname{ord}\xi$ for the least order of an entry.
For two points $\xi,\xi'$ of a projective space over $\Omega$, choose
representatives of order $0$. Let $\operatorname{ord}(\xi,\xi')$ be the
least order of the $2\times2$ minors of the two vectors. It does not
depend on the choice of representatives. For two points of $X$ take the
smaller of the values on the two factors. For a subvariety $W\subset X$
put
\[
 \operatorname{ord}_\gamma W=\sup_{\xi\in W(\Omega)}\operatorname{ord}(\gamma,\xi).
\]
This is the quantity of Zorin \cite[Definition~2.17, (39)--(41)]{ZorOrd}.
A subvariety $W\subset X$ is \emph{$\Sigma^m$-stable} if the image of the
points of $W$ at which $\Sigma^m$ is defined is dense in $W$. We only use the
inclusion of this image in $W$.

\begin{lemma}\label{contactlemma}
For every $m\ge1$ and every proper irreducible $\Sigma^m$-stable subvariety
$W\subset X$ defined over $\C$,
\begin{equation}\label{contactone}
 \operatorname{ord}_\gamma W\le1 .
\end{equation}
\end{lemma}

\begin{proof}
Suppose that $\operatorname{ord}_\gamma W>1$. Take $\xi\in W(\Omega)$
with $\operatorname{ord}(\gamma,\xi)>1$, with representatives
$(U',V')$ and $(Y_0',Y_2',\ldots,Y_n')$ of order zero. On the first
factor the minor of $(1,s)$ and $(U',V')$ is $V'-sU'$. If $U'$ were not
a unit, $V'$ would be a unit and this minor would have order zero.
Hence $U'$ is a unit, and we may take $U'=1$. Put $\sigma=V'$. The same
argument with the minors $Y_i'-g_iY_0'$ shows that $Y_0'$ is a unit.
Take $Y_0'=1$ and put $y_i=Y_i'$. Then
\begin{equation}\label{closepoint}
 \operatorname{ord}(\sigma-s)>1,\qquad
 \operatorname{ord}(y_i-g_i(s))>1\quad(2\le i\le n).
\end{equation}
Hence $\operatorname{ord}\sigma=1$ and $y_i\equiv1$ modulo the
maximal ideal. The point $\xi=(\sigma,y)$ reduces to $q_0$, and
it lies in the chart $U=Y_0=1$.

We introduce coordinates near $q_0$ in which $\Sigma$ is monomial. By
Section~\ref{local} the series $\Upsilon_i=\Upsilon_{f_i}$ are
holomorphic near $0$ with $\Upsilon_i(0)=1$. Put
\[
 u=B_1(s),\qquad
 v_i=\log\frac{y_i\,\Upsilon_i(s/y_i)}{\Upsilon_1(s)}\quad(2\le i\le n),
\]
with the branch of the logarithm at $1$ near $(s,y)=q_0$. Since
$\Upsilon_i(\sigma)=\sigma\phi_i(1/\sigma)$, the ratio is
$\phi_i(y_i/s)/\phi_1(1/s)$. The Jacobian of $(s,y)\mapsto(u,v)$ at
$q_0$ is triangular with entries $1$, because $u=s+O(s^2)$ and
$v_i=\log y_i+O(s)$. Hence $(u,v)$ are local analytic coordinates at
$q_0$. On $\gamma$ we have $y_i/s=x_i(t)$ and $1/s=x_1(t)$, so
$\phi_i(y_i/s)=\phi_1(1/s)=1/t$. Therefore $\gamma$ is the curve
$v=0$.

In these coordinates $\Sigma$ is $(u,v)\mapsto(u^d,dv)$. Indeed
$B_1(p(s))=B_1(s)^d$ by Section~\ref{local}. For the fibre,
$y_i'/s'=f_i(y_i/s)$ and $1/s'=f_1(1/s)$. The functional equations
$\phi_i(f_i(z))=\phi_i(z)^d$ then multiply each ratio inside the
logarithm by its $d$th power. This identity of germs gives
$\Sigma^m:(u,v)\mapsto(u^D,Dv)$ for $D=d^m$.

Let $(u_*,v_*)$ be the coordinates of $\xi$. They are obtained by
evaluating convergent power series at points of positive order, which
is possible in the complete field $\Omega$. We have
$\operatorname{ord}u_*=1$. Every entry of $v_*$ has order at least $1$.
Indeed $\sigma$ has order $1$, and $y_i-1=(y_i-g_i(s))+(g_i(s)-1)$ has
order at least $1$ since $g_i(0)=1$. Each $v_i$ is a convergent series
without constant term in $\sigma$ and $y-1$, with complex coefficients.
The images $\Sigma^{mk}(\xi)$ reduce to $q_0$ for every $k\ge0$, so every
iterate is defined there and has coordinates $(u_*^{D^k},D^kv_*)$. By
stability each $\Sigma^{mk}(\xi)$ lies in $W$.

Since $W$ is proper and irreducible and meets the chart, there is a
nonzero polynomial $Q(s,y)$ over $\C$ that vanishes on $W$ in the chart.
Let $G(u,v)=Q(s,y)$ expressed in the coordinates $(u,v)$ and write
$G=\sum_{j\ge0}u^jG_j(v)$. Then
\begin{equation}\label{Gzero}
 G(u_*^{D^k},D^kv_*)=0\qquad(k\ge0).
\end{equation}
Since $u_*$ has order $1$, the terms with $j\ge1$ in \eqref{Gzero}
have order at least $D^k$. Hence $G_0(D^kv_*)$ has order at least
$D^k$. Fix an integer $l\ge1$ and work modulo elements of order at least
$l$. Each monomial of degree at least $l$ in $v_*$ has order at least $l$ and
vanishes there. So
$G_0(Zv_*)$ is a polynomial in $Z$ of degree less than $l$ with
coefficients in the quotient ring. It vanishes at $Z=D^k$ for all
$k$ with $D^k\ge l$. These values are distinct integers. Their
pairwise differences are nonzero complex constants, hence units, since
the valuation is trivial on $\C$. The Vandermonde determinant is a unit
in the quotient, even though the quotient need not be a field.
Therefore every coefficient of the polynomial vanishes. As $l$ is
arbitrary, each homogeneous part of $G_0$ vanishes at $v_*$. In
particular $G_0(Zv_*)=0$ for every $Z$, and the constant term of $G_0$
is zero.

Subtract the term $j=0$ from \eqref{Gzero} and divide by
$u_*^{D^k}\ne0$. The remaining terms have order at least $D^k$ again.
The same argument gives $G_1(Zv_*)=0$ for every $Z$ and $G_1(0)=0$.
Repeating, we obtain $G_j(0)=0$ for every $j$. Hence $G(u,0)=0$, so
$Q$ vanishes identically on $\gamma$. This contradicts the
independence of $s,g_2,\ldots,g_n$ over $\C$ in Lemma~\ref{invindep}.
\end{proof}

\subsection{The order estimate}\label{invorder}
We use the multiplicity estimate of Zorin in the following form. It is
the case $n_1=1$ of Theorem~6.12 of \cite{ZorOrd}.

\begin{theorem}[Zorin]\label{zorin}
Let $\mathbb F$ be a field and let $\bar n\ge1$. Let $\Sigma$ be a dominant rational
self-map of $\mathbb P^1\times\mathbb P^{\bar n}$ given by
\[
 \Sigma=\bigl([A_0':A_1'],[A_0:\cdots:A_{\bar n}]\bigr),
\]
where $A_0',A_1'$ are homogeneous of degree $d_0$ in $(U,V)$ and
$A_0,\ldots,A_{\bar n}$ are bihomogeneous of bidegree $(d_1,d_2)$ in $(U,V)$
and $(Y_0,\ldots,Y_{\bar n})$. Let $g_1,\ldots,g_{\bar n}\in\mathbb F[[s]]$ be algebraically
independent over $\mathbb F(s)$ and put
$\gamma(s)=\bigl([1:s],[1:g_1(s):\cdots:g_{\bar n}(s)]\bigr)$. Suppose that
there is $\lambda>0$ such that
\[
 \operatorname{ord}_s(Q\circ \Sigma)(1,s;1,g(s))\ge\lambda\operatorname{ord}_sQ(1,s;1,g(s))
\]
for every bihomogeneous $Q$. Suppose that there is $\mathcal K_0>0$ such that
every proper irreducible subvariety $W\subset\mathbb P^1\times\mathbb P^{\bar n}$
defined over $\mathbb F$ and stable under some $\Sigma^N$ with $1\le N\le N_0$
satisfies
\[
 \operatorname{ord}_\gamma W<\mathcal K_0\bigl(\deg_{(0,\dim W)}W+\deg_{(1,\dim W-1)}W\bigr).
\]
Here $N_0$ depends only on $\bar n,d_0,d_1,d_2$. Then there is $\mathcal K_1>0$ such that
for every nonzero bihomogeneous $P$,
\[
 \operatorname{ord}_sP(1,s;1,g(s))\le \mathcal K_1\bigl(\deg_{(U,V)}P+\deg_YP+1\bigr)
 \bigl(\deg_YP+1\bigr)^{\bar n} .
\]
\end{theorem}

Here $\deg_{(i,j)}W$, with $i+j=\dim W$, is the degree of the
intersection of $W$ with $i$ general hyperplane sections pulled back
from the first factor and $j$ from the second. The contact is computed
as in Section~\ref{invcontact}. The order condition is required for
bihomogeneous polynomials, as in the discussion before Theorem~1.1 of
\cite{ZorOrd}. An affine test is homogenized first, as in Remark~2.5
there. The auxiliary index condition in \cite{ZorOrd} is automatic for
$n_1=1$ by Definition~2.26 and Remark~2.27 there.

\begin{proof}[Proof of \eqref{inverseordereq}]
We apply Theorem~\ref{zorin} with $\mathbb F=\C$, with $\bar n=n-1$ and with the map
\eqref{invmap}, for which $d_0=d_1=d_2=d$. The series $g_2,\ldots,g_n$
are independent over $\C(s)$ by Lemma~\ref{invindep}. The map is
dominant. The order condition holds with $\lambda=d$ by
\eqref{orderdd}.

Let $W$ be a proper irreducible subvariety, stable under some iterate
$\Sigma^N$. By Lemma~\ref{contactlemma}, $\operatorname{ord}_\gamma W\le1$.
Let $r=\dim W$. A nonempty irreducible variety $W$ has positive degree
with respect to the class of $\mathcal O(1,1)$. This degree equals
$\deg_{(0,r)}W+r\deg_{(1,r-1)}W$, since the square of the hyperplane
class of $\mathbb P^1$ vanishes, and for $r=0$ it is the number of
points. So $\deg_{(0,r)}W+\deg_{(1,r-1)}W\ge1$. The contact hypothesis
therefore holds with $\mathcal K_0=2$, for every iterate.

Let $P$ be a nonzero polynomial over $\C$ of total degree at most $N$,
and let $R$ be as in \eqref{Rpoly}. Its bihomogenization
$\widetilde R(U,V,Y_0,Y_2,\ldots,Y_n)=U^NY_0^NR(V/U,Y_2/Y_0,\ldots)$
is nonzero and bihomogeneous of bidegree $(N,N)$. Its value at
$(1,s;1,g(s))$ is $R(s,g(s))$, which is not zero by
Lemma~\ref{invindep}. By Theorem~\ref{zorin} and
\eqref{orderequal},
\[
 \operatorname{ord}_0A_P\le \mathcal K_1(2N+1)(N+1)^{n-1}\le 2\mathcal K_1(N+1)^n .
\]
The constant $\mathcal K_1$ depends only on $\Sigma$ and $\gamma$, hence only on the
maps. This proves \eqref{inverseordereq}.
\end{proof}

\subsection{From the order to the values}\label{invvalues}
The passage from the order of vanishing of a series to a lower bound
for its value is a product formula argument. We state it once.

\begin{lemma}[From order to value]\label{ordertovalue}
Let $K_P\subset\C$ be a number field of degree $E$ and let
$A(t)=\sum_{j\ge0}b_jt^j$ be a nonzero series with $b_j\in K_P$ and
finite order $m=\operatorname{ord}_0A$. Let $N\ge1$ and $c_1,c_2,H\ge0$
be such that, for every $j$ with $b_j\ne0$,
\[
 |b_j|\le\exp\bigl(c_1(N+j)\bigr),\qquad h(b_j)\le H+c_2(N+j).
\]
Let $t\in\C$ with $|t|=e^{-L}$, where $L\ge c_1+\log2$ and
\[
 L\ge E\bigl(H+c_2(N+m)\bigr)+c_1(N+m+1)+\log4 .
\]
Then $\log|A(t)|\ge-(m+1)L$.
\end{lemma}

\begin{proof}
The product formula at the embedding in $\C$, which has weight at least
$1/E$, gives $\log|b_m|\ge-E\,h(b_m)\ge-E(H+c_2(N+m))$. Next
\[
 \bigl|t^{-m}A(t)-b_m\bigr|\le\sum_{j>m}e^{c_1(N+j)}e^{-L(j-m)}
 \le2\exp\bigl(c_1(N+m+1)-L\bigr),
\]
since $L-c_1\ge\log2$. By the hypothesis on $L$ the right side is at most
$|b_m|/2$. Hence $|A(t)|\ge\tfrac12|b_m|e^{-mL}$, and
\[
 \log|A(t)|\ge-mL-E\bigl(H+c_2(N+m)\bigr)-\log2\ge-(m+1)L .\qedhere
\]
\end{proof}

We now bound the coefficients of the series. They are controlled by the
recursion \eqref{invfe}. Write $\Xi_i(t)=1+\sum_{r\ge1}\Xi_{i,r}t^r$.

\begin{lemma}\label{invcoeffs}
The coefficients $\Xi_{i,r}$ lie in $K$. At every finite place $\nu$ of
$K$,
\[
 |\Xi_{i,r}|_\nu\le C_\nu^{2r-1}\qquad(r\ge1),
\]
where $C_\nu=|d|_\nu^{-1}\max\bigl(1,\max_{i,j}|a_{ij}|_\nu\bigr)$. At
every infinite place $\nu$ the series $\Xi_i$ is holomorphic on
$|t|<\rho_\nu/2$, where $|\Xi_i|\le 2$.
\end{lemma}

\begin{proof}
At each index $r\ge1$ the unknown $\Xi_{i,r}$ occurs on the right of
\eqref{invfe} only as the term $d\Xi_{i,r}$ from
$\Xi_i^d$. On the left the series $\Xi_i(t^d)$ contributes
$\Xi_{i,r/d}$ if $d\mid r$. In the term $a_{ij}t^j\Xi_i^{d-j}$ with
$j\ge1$ only $\Xi_{i,r'}$ with $r'\le r-1$ occur. Hence the coefficients
are determined recursively, they lie in $K$, and they specialize to
the series of the conjugate maps under every embedding of $K$.

Take a finite place. The integer multiplicities have norm at most one.
Suppose that the bound holds below $r$. A product of $l\ge2$ positive
indices summing to $r$ in $\Xi_i^d$ has norm at most
$C_\nu^{2r-l}\le C_\nu^{2r-2}$. A product from
$[\Xi_i^{d-j}]_{r-j}$ with $j\ge1$ has norm at most $C_\nu^{2r-2j}$,
and the factor $a_{ij}$ has norm at most $|d|_\nu C_\nu$. For
$d\mid r$ the term $\Xi_{i,r/d}$ has norm at most
$C_\nu^{2r/d-1}\le C_\nu^{2r-2}$ when $r\ge2$. For $r=1$ the left side
is zero and $d\Xi_{i,1}=-a_{i1}$. Dividing by $|d|_\nu$ and using
$|d|_\nu^{-1}\le C_\nu$ gives $|\Xi_{i,r}|_\nu\le C_\nu^{2r-1}$.

At an infinite place, Section~\ref{local} gives $|A_i(s)|\le2|s|<\rho_\nu$
and $|B_i(z)-z|\le|z|/9$ on $|z|\le\rho_\nu$. Since $B_i(A_i(s))=s$, we
get $|s|\le\tfrac{10}{9}|A_i(s)|$ on $|s|<\rho_\nu/2$. Hence
$|\Xi_i(t)|=|t/A_i(t)|\le10/9<2$ there.
\end{proof}

\begin{proof}[Proof of \eqref{inversevalue}]
Let $P$ have algebraic coefficients. Put $K_P=K([P])$, so that
$E=[K_P:\Q]$. Use the absolute values of $K_P$ extending the usual ones
of $\Q$, with weights $n_{\nu'}=[(K_P)_{\nu'}:\Q_{\nu'}]/E$. The weights
of the places $\nu'$ above a place $\nu$ of $K$ add up to the weight of
$\nu$ in Section~\ref{local}. Divide $P$ by a coefficient of largest
modulus at the chosen embedding. The resulting polynomial $P_0$ has
coefficients in $K_P$, one coefficient equal to $1$, $\|P_0\|=1$ at the
chosen embedding, and $h([P_0])=H$. Also $\|P_0\|_{\nu'}\ge1$ at every
place $\nu'$. Write $A_{P_0}(t)=\sum_{j\ge0}b_jt^j$. The coefficient
$b_j$ is a sum of coefficients $c_\alpha$ of $P_0$ times coefficients of
$t^{N-|\alpha|}\prod_i\Xi_i(t)^{\alpha_i}$.

At a finite place $\nu'$ above $\nu$, Lemma~\ref{invcoeffs} and the
ultrametric inequality give $|b_j|_{\nu'}\le\|P_0\|_{\nu'}C_\nu^{2j}$. At
an infinite place choose $R=\min_\nu\rho_\nu/4<1$. Cauchy's estimate on
$|t|=R$, with at most $\binom{N+n}{n}$ monomials, gives
\[
 |b_j|_{\nu'}\le\|P_0\|_{\nu'}\tbinom{N+n}{n}2^NR^{-j}
 \le\|P_0\|_{\nu'}\exp\bigl(c_1(N+j)\bigr),
\]
where $c_1$ depends only on the maps. At the chosen embedding this is
the first hypothesis of Lemma~\ref{ordertovalue}, since $\|P_0\|=1$.
Summing the logarithms with the weights gives
$h(b_j)\le H+c_2(N+j)$ with $c_2=c_1+2C_*$, where
$C_*=\sum_\nu n_\nu\log C_\nu$ as in Section~\ref{local}.

Let $m=\operatorname{ord}_0A_{P_0}$. By \eqref{inverseordereq},
$N+m+1\le c_3(N+1)^n$. Take $t=1/a$ and $L=\log|a|$. Enlarge $C$ in
\eqref{inversethreshold} so that the hypothesis implies the two
conditions on $L$ in Lemma~\ref{ordertovalue}. That lemma gives
$\log|A_{P_0}(1/a)|\ge-(m+1)L$. Now
$A_{P_0}(1/a)=a^{-N}P_0(\psi_1(a),\ldots,\psi_n(a))$, and $P_0=P/c$
with $|c|=\|P\|$. So the left side is the logarithm in
\eqref{inversevalue}. Since $m+1\le C_0(N+1)^n$ by
\eqref{inverseordereq}, increasing $C$ proves the assertion. No place
of a field containing $a$ enters the argument.
\end{proof}

\subsection{Sharpness and examples}\label{invsharp}
Let $M_N=\binom{N+n}{n}$ be the number of monomials of degree at most
$N$. The map $P\mapsto A_P$ is linear and injective on this space, by
independence. The first $M_N-1$ coefficients of $A_P$ are linear forms
in the coefficients of $P$ over the field $K$, by \eqref{invfe}. Hence
there is a nonzero $P$ over $K$ with $\operatorname{ord}_0A_P\ge M_N-1$.
So the exponent $n$ in \eqref{inverseordereq} cannot be lowered. For
such a test $P$ and $a\to\infty$ through positive integers,
$\log|A_P(1/a)|/\log a$ tends to $-\operatorname{ord}_0A_P$. This shows
that the factor $(N+1)^n$ on the right of \eqref{inversevalue}
cannot be lowered for any threshold that depends only on the test. It
makes no assertion about the threshold itself.

For an example take $f_1=X^2-1$ and $f_2=X^2+1$. The finite critical
point of $f_1$ has exact period two. The critical orbit of $f_2$ is
$0,1,2,5,\ldots$. A power map has a fixed critical point. A signed
Chebyshev quadratic has a strictly preperiodic one. These
properties are preserved by affine conjugacy, so neither map is
exceptional. We verify \eqref{noconj} at every iterate. For a
nonconstant polynomial $A$ let $S(A)$ be the set of finite critical
values. The chain rule and the surjectivity of $B$ on $\C$ give
\[
 S(A\circ B)=S(A)\cup A(S(B)).
\]
Thus $S(A^{\circ j})$ is the union of the images of the finite critical
points under $A,\ldots,A^{\circ j}$. Its cardinality is bounded in $j$
if and only if $A$ is postcritically finite, and the same holds along
the multiples of any positive integer. If $A^{\circ j}\circ\pi=\pi\circ B^{\circ j}$,
then
\[
 S(A^{\circ j})\cup A^{\circ j}(S(\pi))=S(\pi)\cup\pi\bigl(S(B^{\circ j})\bigr).
\]
The set $S(\pi)$ is fixed, and the fibres of $\pi$ have at most $\deg\pi$
points. Hence $A$ is postcritically finite if and only if $B$ is. If
\eqref{noconj} held, then $\theta$ would be postcritically finite
because $f_1$ is, and then $f_2^{\circ m}$ would be, because
$f_2^{\circ m}\circ\varrho=\varrho\circ\theta$. This contradicts the
critical orbit of $f_2$. Hence \eqref{inverseordereq} and
\eqref{inversevalue} hold for this pair with $n=2$.

The recursion \eqref{invfe} gives
$\psi_{X^2+c}(1/t)=1/t-(c/2)t+O(t^2)$. For $N=1$ and $P=X_1-X_2$
we get $A_P(t)=t^2+O(t^3)$. This attains the value
$M_1-1=2$. Nothing here requires a point on the boundary that is
accessible from a common basin.

The proof of \eqref{inverseordereq} used the equal degrees through the
single return $t\mapsto t^d$ of the parameter and the common multiplier
$d$ in the local form $(u,v)\mapsto(u^D,Dv)$. It does not extend to
maps of different degrees.

\section{Relations at a fixed argument}\label{fixsec}
Theorem~\ref{inverseorder} excludes a relation at an argument whose
modulus is large compared with the degree and the height of the test.
At a fixed argument $a$ Mahler's method works with the points
$a^{d^j}$, where the values are linked by the polynomial dynamics:
$\psi_i(a^{d^j})=f_i^{\circ j}(\psi_i(a))$. A relation at $a$ therefore
produces a relation at every point $a^{d^j}$. For a minimally dependent list, we determine the minimum degree and the optimal height order of such relations. Even the defining equation lies outside the range of the value estimate \eqref{inversevalue} along the forward orbit. We then reformulate the remaining independence question for two maps.

We keep the notation of Section~\ref{invsec}. Thus
$f_1,\ldots,f_n\in K[X]$ are monic of degree $d\ge2$, and $\psi_i$ is
the normalized inverse of the B\"ottcher coordinate $\phi_i$ of $f_i$.
By Section~\ref{local} each $\psi_i(z)=1/A_i(1/z)$ is holomorphic and
injective on
\[
 \mathcal Z=\{z\in\C:|z|>2/\rho_*\}.
\]
There $\psi_i(z^d)=f_i(\psi_i(z))$ by \eqref{inversefe}, and
$\phi_i(\psi_i(z))=z$. As in Section~\ref{invgerms} put
$\Phi(x)=(f_1(x_1),\ldots,f_n(x_n))$. For $a\in\mathcal Z$, $j\ge0$ and
$D=d^j$ put
\[
 \mathbf x_j=\bigl(\psi_1(a^D),\ldots,\psi_n(a^D)\bigr)
 =\Phi^{\circ j}(\mathbf x_0).
\]
We say that $\mathbf x_0$ is \emph{minimally dependent} if its
coordinates are algebraically dependent over $\Qbar$ and any $n-1$ of
them are algebraically independent over $\Qbar$. For a polynomial $Q$
we write $h([Q])$ for the projective height of its coefficients, as in
Theorem~\ref{inverseorder}, and $\deg_iQ$ for its degree in $X_i$.

\subsection{Statements}\label{fixstatements}
\begin{theorem}\label{fixpair}
Let $n=2$ and let $f_1,f_2$ satisfy the hypotheses of
Theorem~\ref{inverseorder}. Let $a\in\mathcal Z$ be algebraic. There are
$c>0$ and $j_0\ge0$, depending on $f_1$, $f_2$ and $a$, such that for
every $j\ge j_0$ and every nonzero $Q\in\Qbar[X_1,X_2]$ with
$Q(\mathbf x_j)=0$,
\begin{equation}\label{pairheight}
 h([Q])\ge c\,d^{2j}.
\end{equation}
\end{theorem}

There is no restriction on the degree of $Q$ or on its field of
coefficients. If $\psi_1(a)$ and $\psi_2(a)$ are algebraically
independent, then no such $Q$ exists and the theorem is empty. Its
content concerns a hypothetical relation, and it follows from the next
theorem.

\begin{theorem}\label{fixlist}
Let $f_1,\ldots,f_n$ satisfy the hypotheses of
Theorem~\ref{inverseorder}. Let $a\in\mathcal Z$ be such that
$\mathbf x_0$ is minimally dependent. For each $j$ the polynomials over
$\Qbar$ that vanish at $\mathbf x_j$ form a principal prime ideal. Let
$P_j$ be a generator. There are $c_1,c_2>0$ such that for every $j\ge0$
and $D=d^j$
\begin{equation}\label{listdegree}
 c_1D^{n-1}\le\deg_iP_j\le\deg P_j\le c_2D^{n-1}\qquad(1\le i\le n)
\end{equation}
and
\begin{equation}\label{listupper}
 h([P_j])\le c_2D^n .
\end{equation}
For every sufficiently large $j$, every nonzero
$Q\in\Qbar[X_1,\ldots,X_n]$ with $Q(\mathbf x_j)=0$ satisfies
\begin{equation}\label{listlower}
 \deg Q\ge\deg P_j,\qquad h([Q])\ge c_1D^n .
\end{equation}
\end{theorem}

Thus the minimum degree and the infimum of the projective heights of a nonzero polynomial
vanishing at $\mathbf x_j$ have the orders $D^{n-1}$ and $D^n$, and the
irreducible equation $P_j$ minimizes the degree and attains the optimal height order. The theorem does not
assert that $P_j$ has exactly the least height. The constants depend on
the maps and on $a$, and they are not effective.

\begin{remark}\label{fixthreshold}
Theorem~\ref{fixlist} shows where Theorem~\ref{inverseorder} stops at a
fixed argument. Apply Theorem~\ref{inverseorder} at the argument $a^D$, to a nonzero relation $Q$ with $Q(\mathbf x_j)=0$.
Put \(N=\deg Q\), \(E=[K([Q]):\mathbb Q]\) and \(L=D\log|a|\). By Theorem~\ref{fixlist}, \(N\ge\deg P_j\gg D^{n-1}\) and \(h([Q])\gg D^n\). Hence the right side of \eqref{inversethreshold} is \(\gg D^{n(n-1)}\) for every relation. For \(Q=P_j\), Lemma~\ref{transport} bounds \(E\) and \eqref{listdegree}--\eqref{listupper} give an upper bound of the same order. Thus the smallest possible ratio of the right side to the left side is of order \(D^{n(n-1)-1}\) up to constants, and every relation lies outside the range of the value estimate for sufficiently large \(j\).
\end{remark}

\begin{remark}\label{fixarith}
Theorem~\ref{fixlist} does not use that $a$ is algebraic. The
arithmetic of $a$ enters Theorem~\ref{fixpair} only through the
transcendence of $\psi_1(a)$ and $\psi_2(a)$. Some arithmetic input is
unavoidable in Nguyen's Question~6.1, since relations occur at complex
arguments. For $f_1=X^2-1$ and $f_2=X^2+1$ the expansion in
Section~\ref{invsharp} gives $\psi_1(z)-\psi_2(z)=z^{-1}+O(z^{-2})$ at
infinity. By the inverse function theorem, for every large integer $m$
there is $a\in\mathcal Z$ near $m$ with $\psi_1(a)-\psi_2(a)=1/m$.
\end{remark}

\medskip
\noindent\emph{Remark on the domain.}
The domain $\mathcal Z$ is explicit but not maximal. By
\cite[Proposition~2.1]{LitAS}, the normalized chart
$w\mapsto\psi_i(1/w)$ has a largest punctured disk of holomorphy
$0<|w|<R_i$, where $0<R_i\le1$ and $R_i=1$ when the Julia set is
connected. This disk is stable under $w\mapsto w^d$, so the identity
theorem extends the functional equation throughout it. Thus
$\psi_i(z^d)=f_i(\psi_i(z))$ for $|z|>1/R_i$.

Let $|a|>\max_i R_i^{-1}$. Then $|a|>1$, all forward arguments remain
in the common extended domain, and $b=a^{d^{j_1}}\in\mathcal Z$ for some
$j_1\ge0$. The list at level $k$ based at $b$ is $\mathbf x_{j_1+k}$
based at $a$. The monic equations in the proof of
Lemma~\ref{transport}\,(i) apply on the extended domain: for each
sublist the field over $\Qbar$ at level zero is algebraic over the
corresponding field at level $j$. In particular the transcendence
degrees of all sublists are preserved.

Under the map hypotheses of Theorem~\ref{fixpair}, algebraicity of
$a$ implies algebraicity of $b$, and that theorem gives the estimate
at $a$ for $j\ge j_1+j_0$, with $c$ replaced by $c d^{-2j_1}$.
Under the map hypotheses of Theorem~\ref{fixlist}, minimal dependence
at $a$ implies minimal dependence at $b$. Applying the theorem at
$b$ gives its assertions on the tail at $a$, with
$d^{j-j_1}=D/d^{j_1}$ in place of $D$ and the fixed factors absorbed
into the constants. The lower height bound holds for sufficiently
large $j$. At each earlier level minimal dependence gives a
height-one prime ideal with an irreducible generator of positive
degree in each variable. Adjusting the constants to cover this
finite prefix gives the degree and upper height bounds for all $j$.
\medskip

The proofs combine three ingredients. The first is a bound for the
generic degree of the map from the locus of $\mathbf x_0$ to the locus
of $\mathbf x_j$. For curves it is contained in a theorem of Saleh and
Yap \cite[Theorem~1.1]{SY}. They determine the eventual bidegrees of
the images of a curve that is not preperiodic under a split polynomial
map, also for maps of different degrees. We give a direct proof in our
setting (Lemma~\ref{curvedegree}). It avoids checking that hypothesis,
uses only Nguyen's functional independence, and applies to every irreducible complex curve with both projections dominant. We need this generality, since higher dimension is reduced to
curves in slices by two coordinates (Proposition~\ref{bounded}). The
second ingredient is the dynamical Bogomolov theorem of Ghioca, Nguyen
and Ye \cite[Theorem~1.1]{GNY1}, \cite[Theorem~1.1(2)]{GNY2}. It
provides many algebraic points of large height on the image varieties.
This is the deep input of the section. The third ingredient is
elementary. The lexicographically initial coefficient of a product is the product of the initial coefficients of its factors. This retains the compulsory roots, which Jensen's formula counts without a charge for the remaining roots. The upper bound \eqref{listupper} is a norm computation. For
the height of forward images of a hypersurface under a morphism of
projective space, with the same scaling by degrees, compare Hutz
\cite[Theorems~4.5 and~4.9]{Hutz}.

The remaining gap is described in Section~\ref{fixgap}. There we
construct explicit algebraic points near $\mathbf x_0$ at which a
hypothetical relation is exponentially small, and we state the lower
bound that would exclude it as Problem~\ref{pairproblem}.

\subsection{Transport of a relation}\label{fixtransport}
\begin{lemma}\label{transport}
Let $a\in\mathcal Z$, $j\ge0$ and $D=d^j$.
\begin{enumerate}
\item The field $\Qbar(\mathbf x_0)$ contains $\Qbar(\mathbf x_j)$ and is
algebraic over it. For every set $I$ of indices, the coordinates of
$\mathbf x_0$ with index in $I$ are algebraically independent over
$\Qbar$ if and only if those of $\mathbf x_j$ are.
\item Suppose that $\mathbf x_0$ is minimally dependent. Then so is
$\mathbf x_j$. The ideal of polynomials over $\Qbar$ vanishing at
$\mathbf x_j$ is generated by an irreducible polynomial $P_j$, which
involves every variable. Its zero set $\mathcal V_j$ is
$\Phi^{\circ j}(\mathcal V_0)$. If $K_0\supset K$ is a number field
containing the coefficients of $P_0$, then $P_j$ can be chosen with
coefficients in $K_0$.
\item Under the hypothesis of (ii) put
$e_j=[\Qbar(\mathbf x_0):\Qbar(\mathbf x_j)]$. Then for every $i$
\begin{equation}\label{projformula}
 e_j\deg_iP_j=D^{n-1}\deg_iP_0 .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Each coordinate $\psi_i(a)$ of $\mathbf x_0$ is a root of the monic
polynomial $f_i^{\circ j}(X)-\psi_i(a^D)$ over $\Qbar(\mathbf x_j)$.
This proves (i), since transcendence degrees do not change in algebraic
extensions.

For (ii), $\mathbf x_j$ is minimally dependent by (i). Its ideal is a
prime ideal of $\Qbar[X_1,\ldots,X_n]$ whose quotient has transcendence
degree $n-1$. It has height one, so it is principal because the
polynomial ring is factorial. If the generator $P_j$ did not involve
$X_i$, the other $n-1$ coordinates would be dependent. The map $\Phi$ is
finite, since each $f_i$ is monic. Hence $\Phi^{\circ j}(\mathcal V_0)$
is closed and irreducible of dimension $n-1$. It lies in
$\mathcal V_j$, since $P_j\circ\Phi^{\circ j}$ vanishes at $\mathbf x_0$
and is therefore divisible by $P_0$. Both are irreducible hypersurfaces,
so they coincide. An automorphism of $\Qbar$ over $K_0$ fixes
$\mathcal V_0$ and $\Phi$, hence fixes $\mathcal V_j$. So $P_j$,
normalized to have one coefficient equal to $1$, has coefficients in
$K_0$.

For (iii) let $\hat{\mathbf x}_j$ denote $\mathbf x_j$ without its
coordinate $i$. Since $P_0$ is irreducible and involves $X_i$, Gauss's
lemma shows that it is irreducible over $\Qbar(X_l:l\ne i)$. The
coordinates of $\hat{\mathbf x}_0$ are independent, so
$[\Qbar(\mathbf x_0):\Qbar(\hat{\mathbf x}_0)]=\deg_iP_0$. In the same
way $[\Qbar(\mathbf x_j):\Qbar(\hat{\mathbf x}_j)]=\deg_iP_j$. If $u$
is transcendental over a field $k$, then $f_l^{\circ j}(T)-u$ is
irreducible over $k(u)$ by Gauss's lemma, since it has degree one in
$u$. Adjoining the coordinates of $\hat{\mathbf x}_0$ one at a time
therefore gives
$[\Qbar(\hat{\mathbf x}_0):\Qbar(\hat{\mathbf x}_j)]=D^{n-1}$. Computing
$[\Qbar(\mathbf x_0):\Qbar(\hat{\mathbf x}_j)]$ through
$\Qbar(\hat{\mathbf x}_0)$ and through $\Qbar(\mathbf x_j)$ gives
\eqref{projformula}.
\end{proof}

By \eqref{projformula}, the partial degrees of $P_j$ have the order
$D^{n-1}$ precisely when $e_j$ is bounded. The next three results prove
that it is.

\subsection{Curves}\label{fixcurves}
For curves that are not preperiodic under any map
$(f_1^{\circ a},f_2^{\circ b})$, the following lemma is a special case
of Saleh and Yap \cite[Theorem~1.1]{SY}.
Theorem~1.1(1) of Saleh and Yap applies to the projective closures of the curves below. Indeed, if such a curve were preperiodic under \((f_1^{\circ a},f_2^{\circ b})\), a periodic image and its normalization would give a self-map of degree both \(d^{am}\) and \(d^{bm}\), where \(m\) is the period, by composing with the two projections. Hence \(a=b\), and the Medvedev--Scanlon invariant-curve classification as used in Nguyen's proof of Theorem~1.3 gives the common polynomial semiconjugacy excluded by \eqref{noconj}. The same projection degree formula as in \eqref{projformula} turns the eventual bidegree formula into bounded generic degree. We give a direct proof below.

\begin{lemma}\label{curvedegree}
Let $f_1,f_2$ satisfy the hypotheses of Theorem~\ref{inverseorder} with
$n=2$. Let $\Gamma\subset\mathbb A^2$ be an irreducible curve over $\C$
on which both coordinate functions are nonconstant. For $j\ge0$ let
$\Gamma_j=\Phi^{\circ j}(\Gamma)$, and let $e_j(\Gamma)$ be the degree
of the map $\Gamma\to\Gamma_j$ induced by $\Phi^{\circ j}$. Then
$e_j(\Gamma)$ is bounded independently of $j$.
\end{lemma}

\begin{proof}
Since $\Phi$ is finite, $\Gamma_j$ is an irreducible closed curve on
which both coordinate functions are nonconstant. Let
$\widetilde\Gamma_j$ be the smooth projective curve with function field
$\C(\Gamma_j)$, and let $X_j,Y_j$ be the two coordinate functions,
viewed as rational functions on $\widetilde\Gamma_j$. The map $\Phi$
induces a finite surjective map
$\pi_j:\widetilde\Gamma_j\to\widetilde\Gamma_{j+1}$ with
$\pi_j^*X_{j+1}=f_1(X_j)$ and $\pi_j^*Y_{j+1}=f_2(Y_j)$. Its degree is
$e_{j+1}(\Gamma)/e_j(\Gamma)$.

Let $S_j$ be the set of points of $\widetilde\Gamma_j$ at which $X_j$
or $Y_j$ has a pole. It is not empty. Since $f_1$ and $f_2$ are
polynomials, $f_1(X_j)$ or $f_2(Y_j)$ has a pole exactly where $X_j$
or $Y_j$ has one. Hence $\pi_j^{-1}(S_{j+1})=S_j$. Thus
$\pi_j(S_j)=S_{j+1}$, and the cardinality of $S_j$ does not increase.
It equals some $r\ge1$ for all $j\ge j_1$. For such $j$ every point of
$S_{j+1}$ has exactly one preimage under $\pi_j$, and $\pi_j$ is
totally ramified there.

Suppose that $e_j(\Gamma)$ is unbounded. The composite map
$\widetilde\Gamma_{j_1}\to\widetilde\Gamma_j$ has degree
$E=e_j(\Gamma)/e_{j_1}(\Gamma)$, which tends to infinity with $j$. It
is totally ramified over the $r$ points of $S_j$. Write $g(\cdot)$ for
the genus. The Riemann--Hurwitz formula gives
\[
 2g(\widetilde\Gamma_{j_1})-2\ge E\bigl(2g(\widetilde\Gamma_j)-2\bigr)+r(E-1).
\]
For large $j$ this forces $g(\widetilde\Gamma_j)=0$ and $r\le2$. Since
$e_{j_2+j}(\Gamma)=e_{j_2}(\Gamma)e_j(\Gamma_{j_2})$, we may replace
$\Gamma$ by $\Gamma_{j_2}$ for a large $j_2$. So we may assume that
every $\widetilde\Gamma_j$ is a projective line, that $S_j$ has $r\le2$
points for all $j$, and that the degree $E_j$ of the composite map
$\Pi_j:\widetilde\Gamma_0\to\widetilde\Gamma_j$ tends to infinity. Here
$\Pi_j^{-1}(S_j)=S_0$, and $\Pi_j$ is totally ramified over $S_j$.

\emph{The case $r=2$.} Every point of $S_0$ is a pole of $X_0$ or of
$Y_0$. Interchanging the two coordinates if necessary, which preserves
the hypotheses, we choose a point of $S_0$ at which $X_0$ has a pole.
Choose coordinates $s$ on $\widetilde\Gamma_0$ and $\sigma$ on
$\widetilde\Gamma_j$ such that this point is $s=\infty$, the other point
of $S_0$ is $s=0$, and $S_j=\{0,\infty\}$ with $\Pi_j(\infty)=\infty$.
Then $\Pi_j(s)=c_js^{E_j}$ with $c_j\ne0$. Let $p\ge1$ be the order of
the pole of $X_0$ at $s=\infty$. For large $|s|$ the function
$\phi_1(X_0(s))$ is defined and
\[
 \phi_1(X_0(s))=\lambda s^p\Bigl(1+\sum_{k\ge1}\beta_ks^{-k}\Bigr),
 \qquad\lambda\ne0,
\]
with a convergent series. The functional equation of $\phi_1$ gives
\[
 \phi_1(X_0(s))^D=\phi_1\bigl(f_1^{\circ j}(X_0(s))\bigr)
 =\phi_1\bigl(X_j(c_js^{E_j})\bigr).
\]
The right side is invariant under $s\mapsto\zeta s$ for every $\zeta$
with $\zeta^{E_j}=1$. Suppose that some $\beta_k$ is nonzero, and let
$k$ be the least such index. Comparing the coefficients of $s^{pD}$ and
of $s^{pD-k}$ in $\phi_1(X_0(\zeta s))^D=\phi_1(X_0(s))^D$ gives
$\zeta^{pD}=1$ and then $\zeta^{k}=1$, since $D\beta_k\ne0$. Hence $E_j$
divides $k$, which is impossible for large $j$. Therefore
$\phi_1(X_0(s))=\lambda s^p$, and $X_0(s)=\psi_1(\lambda s^p)$ for large
$|s|$. Then $\psi_1(z)$ belongs to $\C(s)$ with $s^p=z/\lambda$, so
$\psi_1$ is algebraic over $\C(z)$. This contradicts
Lemma~\ref{invindep}.

\emph{The case $r=1$.} Now $X_0$ and $Y_0$ are polynomials in a
coordinate $s$ on $\widetilde\Gamma_0$, of degrees $p,q\ge1$.
Similarly $X_j$ and $Y_j$ are polynomials in a coordinate $\sigma$ on
$\widetilde\Gamma_j$, and $\Pi_j$ is a polynomial of degree $E_j$. For
large $|s|$ put
\[
 G(s)=\frac{\phi_2(Y_0(s))^p}{\phi_1(X_0(s))^q} .
\]
It is a convergent series in $s^{-1}$ with nonzero constant term. Define
$H_j(\sigma)$ in the same way from $X_j$ and $Y_j$, with the same
exponents $p$ and $q$. The functional equations give
$G(s)^D=H_j(\Pi_j(s))$. Suppose that $G$ is not constant, and let $k$
be the order in $s^{-1}$ of its first nonconstant term. Then $G^D$ has
its first nonconstant term in the same order $k$. In particular $H_j$
is not constant, and it has a finite nonzero limit at infinity. If its
first nonconstant term has order $k'\ge1$ in $\sigma^{-1}$, then that of
$H_j\circ\Pi_j$ has order $k'E_j\ge E_j$. This is impossible once
$E_j>k$. Hence $G$ is constant.

Choose a branch $u=\phi_1(X_0(s))^{1/p}$ near $s=\infty$. It is a local
coordinate there with a simple pole. Since $G$ is constant,
$\phi_2(Y_0(s))=bu^q$ with a constant $b\ne0$. Hence, for large $|u|$,
\[
 X_0=\psi_1(u^p),\qquad Y_0=\psi_2(bu^q).
\]
For $i=1,2$ and $k\ge1$ let $L_{i,k}$ be the polynomial part of the
Laurent expansion of $\phi_i(Z)^k$ at $Z=\infty$. It is monic of degree
$k$, and $L_{i,k}(\psi_i(w))=w^k+O(w^{-1})$ as $w\to\infty$. The
function
\[
 L_{2,p}\bigl(f_2^{\circ j}(Y_0)\bigr)-b^{pD}L_{1,q}\bigl(f_1^{\circ j}(X_0)\bigr)
\]
is a polynomial in $s$. Since $f_1^{\circ j}(X_0)=\psi_1(u^{pD})$ and
$f_2^{\circ j}(Y_0)=\psi_2(b^Du^{qD})$, it tends to zero as
$s\to\infty$. So it vanishes identically. Put $v=u^D$, which ranges
over a neighborhood of infinity. For every $j\ge0$ we obtain
\begin{equation}\label{Lidentity}
 L_{2,p}\bigl(\psi_2(b^Dv^q)\bigr)=b^{pD}L_{1,q}\bigl(\psi_1(v^p)\bigr).
\end{equation}
Write $L_{2,p}(\psi_2(w))=w^p+\sum_{m\ge1}\lambda_mw^{-m}$. Some
$\lambda_m$ is nonzero, since otherwise $\psi_2$ would be algebraic over
$\C(w)$, contrary to Lemma~\ref{invindep}. Let $k$ be the least index
with $\lambda_k\ne0$, and let $\mu$ be the coefficient of $v^{-qk}$ in
$L_{1,q}(\psi_1(v^p))$. Only the term $m=k$ contributes to $v^{-qk}$ on
the left of \eqref{Lidentity}. Comparing these coefficients gives
$\lambda_kb^{-kD}=\mu b^{pD}$ for every $j$. Hence $b^{(p+k)d^j}$ does
not depend on $j$, and $b$ is a root of unity. For large $j$ the root
of unity $\zeta=b^{d^j}$ has order prime to $d$. Then \eqref{Lidentity}
shows that $\psi_1(v^p)$ and $\psi_2(\zeta v^q)$ satisfy the nonzero
polynomial $L_{2,p}(X_2)-\zeta^pL_{1,q}(X_1)$. Nguyen
\cite[\S1]{NgLocal} defines $M_d$ as the set of polynomials $\xi v^m$
with $m\ge1$ and $\xi$ a root of unity of order prime to $d$. Both
$v^p$ and $\zeta v^q$ belong to $M_d$. Nguyen's Theorem~1.3
\cite{NgLocal} therefore gives iterates of $f_1$ and $f_2$ that are
semiconjugate to a common polynomial. As in the proof of
Lemma~\ref{invindep}, the two iterates have the same order, and
\eqref{noconj} excludes this.
\end{proof}

\subsection{Branches of one map}\label{fixbranches}
\begin{lemma}\label{branchfinite}
Let $f$ be one of the maps $f_1,\ldots,f_n$ and let $A\ge1$. Only
finitely many irreducible curves in $\mathbb A^2_\C$ are components of
a curve $f^{\circ j}(X)=f^{\circ j}(Y)$ for some $j\ge0$ and have degree
at most $A$ in each variable.
\end{lemma}

\begin{proof}
Write $\phi=\phi_f$ and $\psi=\psi_f$, and let $D=d^j$. The polynomial
$f^{\circ j}(X)-f^{\circ j}(Y)$ is monic in $Y$ up to sign, of degree
$D$. For each $\zeta$ with $\zeta^D=1$ the Laurent series
$y_\zeta=\psi(\zeta\phi(X))$ in $X^{-1}$ is a root, since
$f^{\circ j}(y_\zeta)=\psi(\phi(X)^D)=f^{\circ j}(X)$. These $D$ series
are distinct, so they are all the roots. Every irreducible factor has
constant leading coefficient in $Y$ and positive degree in $Y$. So it
vanishes at some $y_\zeta$, and $y_\zeta$ determines the factor up to a
scalar as its minimal polynomial over $\C(X)$. A factor of degree at most
$A$ in $Y$ has at most $A$ such roots. Hence it suffices to show that
only finitely many roots of unity $\zeta$ have the property that
$y_\zeta$ satisfies a nonzero polynomial of degree at most $A$ in each
variable.

Write $\psi(w)=w+\sum_{m\ge0}c_mw^{-m}$ and $\mu=\zeta^{-1}$. Then
\[
 \zeta^{-1}y_\zeta=\phi(X)+\sum_{m\ge0}c_m\mu^{m+1}\phi(X)^{-m}.
\]
Since $\phi(X)^{-m}$ has order $m$ in $X^{-1}$, only finitely many
terms contribute to a given power of $X$. Hence every Laurent
coefficient of $X^i(\zeta^{-1}y_\zeta)^k$ is a polynomial in $\mu$. A
polynomial relation for $y_\zeta$ of degree at most $A$ in each variable
is a linear dependence of the $(A+1)^2$ series
$X^i(\zeta^{-1}y_\zeta)^k$, $0\le i,k\le A$. It means that every
maximal minor of the matrix of their Laurent coefficients vanishes.
These minors are polynomials in $\mu$. If infinitely many $\zeta$ had
the property, every minor would vanish identically, and in particular at
$\mu=0$. At $\mu=0$ the series are $X^i\phi(X)^k$. Their dependence
would make $\phi$ algebraic over $\C(X)$, and then also its inverse
$\psi$. This contradicts Lemma~\ref{invindep}.
\end{proof}

\subsection{Bounded generic degree}\label{fixbounded}
\begin{proposition}\label{bounded}
Under the hypotheses of Theorem~\ref{fixlist} the degrees $e_j$ of
Lemma~\ref{transport} are bounded independently of $j$.
\end{proposition}

\begin{proof}
For $n=2$ the curve $\mathcal V_0$, taken over $\C$, satisfies the
hypotheses of Lemma~\ref{curvedegree}. Its two coordinate functions are
nonconstant by minimal dependence. Degrees of extensions of function
fields do not change when the algebraically closed field $\Qbar$ is
replaced by $\C$. So $e_j=e_j(\mathcal V_0)$ is bounded.

Let $n\ge3$. Put $\mathbf x=\mathbf x_0$, $F_i=f_i^{\circ j}$ and
$F=\Phi^{\circ j}$. Each $\Qbar(\mathbf x_j)$-embedding of
$\Qbar(\mathbf x)$ into $\C$ sends $\mathbf x$ to a point
$\mathbf y\in\mathcal V_0(\C)$ with $F(\mathbf y)=F(\mathbf x)$, and
distinct embeddings give distinct points. There are $e_j$ embeddings.
Each such $\mathbf y$ is the image of $\mathbf x$ under an isomorphism
over $\Qbar$, so it is minimally dependent with ideal $(P_0)$. It
suffices to bound, for each $i$, the number of values $y_i$ that occur,
independently of $j$.

Fix $i$ and choose $l\ne i$. Let $k$ be the algebraic closure in $\C$ of
the field generated over $\Qbar$ by the $n-2$ coordinates $x_m$ with
$m\ne i,l$. These coordinates are algebraically independent. Each $y_m$
is algebraic over $\Qbar(x_m)$ and conversely, since
$F_m(y_m)=F_m(x_m)$. So $k$ is also the algebraic closure of the field
generated by the $y_m$ with $m\ne i,l$, and these are independent too.
The isomorphism $x_m\mapsto y_m$ over $\Qbar$ therefore extends to an
automorphism $\tau$ of $k$.

The pair $(x_i,x_l)$ has transcendence degree one over $k$, and each of
$x_i$ and $x_l$ is transcendental over $k$, by minimal dependence. So
$(x_i,x_l)$ is a generic point over $k$ of an irreducible curve
$\Gamma'\subset\mathbb A^2$, on which both coordinates are
nonconstant. It is a component of the plane curve
$P_0(x_m;X_i,X_l)=0$, where the $x_m$ with $m\ne i,l$ are substituted.
In the same way $(y_i,y_l)$ defines a component $\Gamma''$ of
$P_0(y_m;X_i,X_l)=0$. Since $P_0$ has coefficients in $\Qbar$, the
automorphism $\tau$ maps the components of the first plane
curve onto those of the second. It preserves the degrees of their maps
under $(F_i,F_l)$, since these maps are defined over $\Qbar$. The first
plane curve has finitely many components, and they do not depend on $j$
or on $\mathbf y$. Lemma~\ref{curvedegree}, applied after extension of
scalars from $k$ to $\C$ to the components with both coordinates
nonconstant and to the pair
$(f_i,f_l)$, gives a bound $B$, independent of $j$ and $\mathbf y$, for
\[
 \bigl[L_1:L'\bigr]\quad\text{and}\quad\bigl[L_2:L'\bigr],
 \qquad L_1=k(x_i,x_l),\quad L_2=k(y_i,y_l),\quad
 L'=k\bigl(F_i(x_i),F_l(x_l)\bigr).
\]
Here $L'\subset L_1\cap L_2$, since
$F_i(y_i)=F_i(x_i)$ and $F_l(y_l)=F_l(x_l)$.

The degree of $x_l$ over $k(x_i)$ is at most $\deg_lP_0$, and likewise
for $y_l$ over $k(y_i)$. By the compositum bound
$[L_1L_2:L_1]\le[L_2:L']$,
\[
 [k(x_i,y_i):k(x_i)]\le[L_1L_2:L_1]\,
 [L_1:k(x_i)]\le B\deg_lP_0 ,
\]
and the degree of $k(x_i,y_i)$ over $k(y_i)$ has the same bound. Put
$A=B\deg_lP_0$. Since $x_i$ is transcendental over $k$, the pair
$(x_i,y_i)$ is a generic point over $k$ of an irreducible curve with
degree at most $A$ in each variable. Its equation divides
$F_i(X)-F_i(Y)$ over $k$. The irreducible factors of this polynomial
over $\Qbar$ remain irreducible over the algebraically closed field $k$.
So the curve is one of the components over $\Qbar$ of
$F_i(X)=F_i(Y)$. By Lemma~\ref{branchfinite} these components lie in a
finite set $Z_1,\ldots,Z_M$ independent of $j$. Each equation
$Z_\nu(x_i,Y)$ is a nonzero polynomial in $Y$ of degree at most $A$,
since its leading coefficient in $Y$ is constant. Hence $y_i$ takes at
most $MA$ values. Here $M$ and $A$ depend on $i$ but not on $j$. The
product of these bounds over $i$ bounds $e_j$.
\end{proof}

\subsection{The upper bound for the height}\label{fixupper}
\begin{lemma}\label{normlemma}
Under the hypotheses of Theorem~\ref{fixlist}, let $K_0$ be as in
Lemma~\ref{transport}, with $P_0$ over $K_0$. For $j\ge0$ let
\[
 \mathcal N_j(U_1,\ldots,U_n)=\prod P_0(\mathbf r),
\]
the product over the $D^n$ points $\mathbf r$ with
$f_i^{\circ j}(r_i)=U_i$ for all $i$, counted with multiplicity.
Then $\mathcal N_j$ is a polynomial over $K_0$, and
$\mathcal N_j=c_jP_j^{e_j}$ with $c_j\in K_0^\times$ for $P_j$ over
$K_0$. There is $c>0$, independent of $j$, with
$h([P_j])\le cD^n/e_j$.
\end{lemma}

\begin{proof}
The product is symmetric in the roots of each monic polynomial
$f_i^{\circ j}(X)-U_i$. So it is a polynomial in $U$ with coefficients
in $K_0$. Its zero set is $\Phi^{\circ j}(\mathcal V_0)=\mathcal V_j$.
Hence $\mathcal N_j=c_jP_j^e$ for some $e\ge1$ and $c_j\in K_0^\times$.

To find $e$, choose $u\in\mathcal V_j(\C)$ with the following
properties. The point $u$ is smooth on $\mathcal V_j$ and
$\nabla P_j(u)\ne0$. The $D^n$ points of $(\Phi^{\circ j})^{-1}(u)$ are
distinct, exactly $e_j$ of them lie on $\mathcal V_0$, and
$\nabla P_0$ does not vanish at those. Each condition excludes a proper
closed subset of $\mathcal V_j$. For the distinctness, the branch locus
of $\Phi^{\circ j}$ is a finite union of hyperplanes $U_i={\rm const}$,
and $\mathcal V_j$ is in none of them because it dominates every
coordinate. For the count, the finite map
$\mathcal V_0\to\mathcal V_j$ has degree $e_j$. For the gradient, its
zero set on $\mathcal V_0$ is proper and closed, so its image is proper
and closed. Near $u$ the local inverses $\xi_1,\ldots,\xi_{D^n}$ of
$\Phi^{\circ j}$ are holomorphic, and
$\mathcal N_j=\prod_k P_0\circ\xi_k$. A factor with
$\xi_k(u)\notin\mathcal V_0$ does not vanish at $u$. If
$\xi_k(u)\in\mathcal V_0$, then $\Phi^{\circ j}$ maps the germ of
$\mathcal V_0$ at $\xi_k(u)$ biholomorphically onto a hypersurface germ
in $\mathcal V_j$, hence onto the germ of $\mathcal V_j$ at the smooth
point $u$. The function $P_0\circ\xi_k$ has nonzero gradient at $u$ and
vanishes on this germ, so it is a unit times $P_j$ near $u$. Hence
$\mathcal N_j$ is a unit times $P_j^{e_j}$ near $u$, and $e=e_j$.

For the height, let $\nu$ be a place of $K_0$ and use the absolute
values of Section~\ref{local}. At an infinite place choose $R_\nu\ge1$
with $|f_i(z)|\ge2|z|$ for $|z|\ge R_\nu$ and all $i$. At a finite
place let $R_\nu$ be the maximum of $1$ and the absolute values of the
coefficients of the $f_i$. If $|z|_\nu>R_\nu$ at a finite place, then
$|f_i(z)|_\nu=|z|_\nu^d>R_\nu$. In both cases the roots of
$f_i^{\circ j}(X)=U_i$ with $|U_i|_\nu\le1$ satisfy
$|r_i|_\nu\le R_\nu$. Hence on the closed unit polydisk
\[
 |\mathcal N_j(U)|_\nu\le C_\nu^{D^n},\qquad
 C_\nu=M_\nu\|P_0\|_\nu R_\nu^{\deg P_0},
\]
where $M_\nu$ is the number of monomials of $P_0$ at an infinite place
and $M_\nu=1$ at a finite place. Here $C_\nu=1$ for all but finitely
many $\nu$. At an infinite place Cauchy's estimate bounds the
coefficients of $P_j$ by the supremum of $|P_j|$ on the unit torus,
which is at most $(C_\nu^{D^n}/|c_j|_\nu)^{1/e_j}$. At a finite place
the Gauss norm is multiplicative and equals the supremum on the closed
unit polydisk over the completion of an algebraic closure. In both cases
\[
 e_j\log\|P_j\|_\nu\le D^n\log C_\nu-\log|c_j|_\nu .
\]
Summing with the weights $n_\nu$ and using the product formula for
$c_j$ gives the assertion with $c=\sum_\nu n_\nu\log C_\nu$.
\end{proof}

\subsection{Points of small height}\label{fixsmall}
For a polynomial $f$ of degree $d\ge2$ over $\Qbar$, the canonical
height $\hat h_f(z)=\lim_kd^{-k}h(f^{\circ k}(z))$ exists for
$z\in\Qbar$. It satisfies $\hat h_f(f(z))=d\hat h_f(z)$ and
$|\hat h_f(z)-h(z)|\le c_f$. Indeed the elementary local estimates give
$|h(f(z))-dh(z)|\le c'_f$, and Tate's telescoping argument gives
$c_f=c'_f/(d-1)$. These are the canonical heights of the rational maps
$f$ used by Ghioca, Nguyen and Ye. Their theorems exclude exceptional
rational maps, a class that is a priori larger than ours.

\begin{lemma}\label{gnyexc}
A polynomial over $\C$ of degree $d\ge2$ that is not exceptional is
not conjugate by a M\"obius transformation to $z^{\pm d}$, to $\pm C_d$
or to a Latt\`es map.
\end{lemma}

\begin{proof}
Let $f$ be such a polynomial. Then $f^{-1}(\infty)=\{\infty\}$. A
Latt\`es map $g$ satisfies $g\circ\Theta=\Theta\circ L$, where
$\Theta$ is a finite map from a complex torus $T$ onto $\mathbb P^1$
and $L$ is an affine endomorphism of $T$ of degree $d$, so that every
fibre of $L$ has $d$ points. If $f$ were conjugate to
$g$, some point $p$ would satisfy $g^{-1}(p)=\{p\}$. The finite set
$\Theta^{-1}(p)$ would then contain $L^{-1}(\Theta^{-1}(p))$, which has
$d$ times as many points. This is impossible. Suppose that $\eta\circ
f\circ\eta^{-1}=g$ with $g\in\{z^d,z^{-d},\pm C_d\}$. Then
$p=\eta(\infty)$ satisfies $g^{-1}(p)=\{p\}$. For $z^{-d}$ no point has
this property. For $\pm C_d$ only $p=\infty$ has it. A finite such
point would give $g(z)=p+\lambda(z-p)^d$, with a single critical point
fixed by $g$. But for $d\ge3$ the polynomial $C_d$ has the $d-1$
distinct critical points $2\cos(\pi k/d)$, and for $d=2$ its critical
point $0$ is not fixed by $\pm C_2$. For $z^d$ the point $p$ is $0$ or
$\infty$, and $z\mapsto1/z$ commutes with $z^d$. In all cases we may
take $\eta(\infty)=\infty$. Then $\eta$ is affine, and $f$ is
exceptional, a contradiction.
\end{proof}

\begin{lemma}\label{smallpoints}
Under the hypotheses of Theorem~\ref{fixlist} there are $\epsilon>0$
and a proper Zariski closed subset $W\subset\mathcal V_0$ defined over
$\Qbar$ such that
\[
 \sum_{i=1}^n\hat h_{f_i}(y_i)\ge\epsilon
 \qquad\text{for all }\mathbf y\in\mathcal V_0(\Qbar)\setminus W .
\]
\end{lemma}

\begin{proof}
Suppose not. The proper Zariski closed subsets of $\mathcal V_0$
defined over $\Qbar$ form a countable set $W_1,W_2,\ldots$. For each $k$
choose $\mathbf y_k\in\mathcal V_0(\Qbar)$ outside
$W_1\cup\cdots\cup W_k$ with height sum below $1/k$. The Zariski closure
of $\{\mathbf y_k\}$ is defined over $\Qbar$. It is not proper, since it
would be some $W_m$, which omits $\mathbf y_k$ for $k\ge m$. So the
sequence is Zariski dense in the closure $\overline{\mathcal V}_0$ of
$\mathcal V_0$ in $(\mathbb P^1)^n$, and the height sums tend to zero.
The maps $f_i$ are not exceptional as rational maps by
Lemma~\ref{gnyexc}. Theorem~1.1(2) of Ghioca, Nguyen and Ye \cite{GNY2}
gives a finite set $S$ of pairs $(i,i')$, positive integers
$\ell_i,\ell_{i'}$ with $d^{\ell_i}=d^{\ell_{i'}}$, and curves
$C_{i,i'}\subset(\mathbb P^1)^2$ preperiodic under
$(f_i^{\circ\ell_i},f_{i'}^{\circ\ell_{i'}})$ such that
$\overline{\mathcal V}_0$ is an irreducible component of
$\bigcap_{(i,i')\in S}\pi_{i,i'}^{-1}(C_{i,i'})$. Here $\pi_{i,i'}$ is
the projection to the coordinates $i,i'$. For $n=2$ the curve case is
\cite[Theorem~1.1]{GNY1}.

Consider a pair with $i=i'$. The variety $\mathcal V_0$ dominates the
coordinate $i$, so $C_{i,i}$ contains the diagonal. Then $C_{i,i}$ is
the diagonal and $\pi_{i,i}^{-1}(C_{i,i})$ is the whole space. Consider
a pair with $i\ne i'$. Then $\pi_{i,i'}(\overline{\mathcal V}_0)\subset
C_{i,i'}$. If $n\ge3$, any two coordinates are independent on
$\mathcal V_0$, so this projection is dense in $(\mathbb P^1)^2$, which
is impossible. If $n=2$, then $\overline{\mathcal V}_0=C_{1,2}$, and
$\ell_1=\ell_2=\ell$. So $\mathcal V_0$ is preperiodic under
$\Phi^{\circ\ell}$, and the curves $\mathcal V_{\ell k}$, $k\ge0$, form a
finite set. But $\deg_1P_j\to\infty$ by \eqref{projformula} and
Proposition~\ref{bounded}. Hence no pair with $i\ne i'$ occurs. Then
$\overline{\mathcal V}_0$ is a component of $(\mathbb P^1)^n$, which is
false for a hypersurface.
\end{proof}

\subsection{The lower bound for every multiple}\label{fixlower}
We count points of large height on every multiple of $P_j$ through one
coefficient. The first lemma bounds the heights of any selection of
roots of a polynomial without charging the other roots. This is why the
degree of the multiple does not enter.

\begin{lemma}\label{jensen}
Let $R\in\Qbar[Y]$ be nonzero and let $\lambda_1,\ldots,\lambda_b$ be a
submultiset of its roots, counted with multiplicity. Then
\[
 \sum_{\beta=1}^bh(\lambda_\beta)\le h([R])+(b+1)\log2 .
\]
\end{lemma}

\begin{proof}
Work in a number field containing the coefficients and the roots of
$R$, and let $r$ be the leading coefficient. At an infinite place apply
Jensen's formula to $Z^{\deg R}R(1/Z)$ on the circle of radius $1/2$.
Its value at $0$ is $r$, its zeros in the disk are the $1/\lambda$ with
$|\lambda|>2$, and its supremum on the circle is at most twice the
largest coefficient modulus. Hence
\[
 \log|r|+\sum_{\text{all roots}}\log^+\frac{|\lambda|}2\le\log(2\|R\|).
\]
Keep only the selected roots and use
$\log^+|\lambda|\le\log^+(|\lambda|/2)+\log2$. This gives
$\log|r|+\sum_\beta\log^+|\lambda_\beta|\le\log\|R\|+(b+1)\log2$. At a
finite place Gauss's lemma gives
$\log|r|+\sum_\beta\log^+|\lambda_\beta|\le\log\|R\|$. Sum with the
weights. The product formula removes $r$.
\end{proof}

The second lemma locates many roots of large height. Fix the coordinate
$X_n$ and write $F_i=f_i^{\circ j}$. Give each root of $F_i(X)=0$ the
mass of its multiplicity divided by $D$, and let $\mu_j$ be the product
of these measures for $i=1,\ldots,n-1$. It is a probability measure on
$\mathbb A^{n-1}$ carried by the tuples
$\mathbf r=(r_1,\ldots,r_{n-1})$ of roots.

\begin{lemma}\label{atoms}
Every atom of the measure for one $F_i$ has mass at most
$((d-1)/d)^{\lfloor j/2\rfloor}$. For every proper Zariski closed
subset $W'\subset\mathbb A^{n-1}$ over $\C$ we have
$\mu_j(W')\to0$ as $j\to\infty$.
\end{lemma}

\begin{proof}
By the chain rule the multiplicity of a root $\eta$ of $F_i$ is the
product of the local degrees of $f_i$ at $\eta,f_i(\eta),\ldots,
f_i^{\circ(j-1)}(\eta)$. A monic polynomial of degree $d$ has local
degree $d$ at a finite point $z_0$ only if $f_i(z)=f_i(z_0)+(z-z_0)^d$.
So there is at most one such point. It is not fixed, since otherwise
$f_i$ would be conjugate to $z^d$ by a translation. Hence of two
consecutive points of the orbit at least one has local degree at most
$d-1$. This proves the first assertion.

For the second we argue by induction on $m=n-1$. Choose a nonzero
polynomial $G$ vanishing on $W'$ and write it as a polynomial in the
last variable with coefficients $G_k$ in the others. If $m=1$, then
$W'$ has at most $\deg G$ points, and its mass is at most $\deg G$
times the largest atom. If $m\ge2$, the tuples whose first $m-1$
entries are common zeros of the $G_k$ have mass tending to zero by
induction. For any other first $m-1$ entries, $G$ has at most $\deg G$
roots in the last variable. Their mass is at most $\deg G$ times the
largest atom.
\end{proof}

For a polynomial $Q$ in $U_1,\ldots,U_{n-1}$ and $Y=U_n$, write
$Q=\sum_\alpha U^\alpha q_\alpha(Y)$ with $\alpha\in\mathbb N^{n-1}$.
Let ${\rm in}(Q)=q_{\alpha_0}(Y)$, where $\alpha_0$ is the
lexicographically least $\alpha$ with $q_\alpha\ne0$. Since the
lexicographic order is a monomial order and $\Qbar[Y]$ is a domain,
\[
 {\rm in}(Q_1Q_2)={\rm in}(Q_1)\,{\rm in}(Q_2).
\]
The coefficients of ${\rm in}(Q)$ are some of those of $Q$, so
$h([{\rm in}(Q)])\le h([Q])$.

\begin{lemma}\label{initial}
Let $\mathbf r$ run over the root tuples of $F_i(X)=0$,
$i<n$, with multiplicity. Call $\mathbf r$ good if the leading
coefficient of $P_0$ in $X_n$ does not vanish at $\mathbf r$.
Then ${\rm in}(\mathcal N_j)$ is divisible by
\begin{equation}\label{goodproduct}
 \prod_{\rm good}\ \prod_{z}\bigl(Y-F_n(z)\bigr),
\end{equation}
where for each good tuple $\mathbf r$ the inner product runs over the
roots $z$ of $P_0(\mathbf r,X_n)$ with multiplicity.
\end{lemma}

\begin{proof}
Choose positive integers $\sigma_1,\ldots,\sigma_{n-1}$, with $\sigma_1$
much larger than $\sigma_2$, and so on, such that on the finite support
of $\mathcal N_j$ the weight $\sum_i\sigma_i\alpha_i$ attains its least
value only at the lexicographically least exponent. Substitute
$U_i=T^{\sigma_i}$ for $i<n$. The coefficient of the lowest power of $T$
in $\mathcal N_j(T^{\sigma_1},\ldots,T^{\sigma_{n-1}},Y)$ is then
${\rm in}(\mathcal N_j)$. In particular this substitution is nonzero.

Work over the field of Puiseux series in $T$ over $\Qbar$. The roots of
$F_i(X)=T^{\sigma_i}$ are integral over $\Qbar[[T]]$, since the equation
is monic. Their constant terms are the roots of $F_i(X)=0$ with the
correct multiplicities, by reducing the factorization modulo $T$. For a
tuple $\mathbf r(T)$ of such roots put
\[
 N(\mathbf r(T),Y)=\prod_{F_n(z')=Y}P_0(\mathbf r(T),z').
\]
This is the evaluation of a polynomial in $(\mathbf r,Y)$ over
$\Qbar$, and $\mathcal N_j(T^{\sigma},Y)$ is the product of these
factors over all tuples. Each factor is nonzero, since the product is.
The lowest coefficient in $T$ of a product of polynomials in $Y$ is the
product of their lowest coefficients. For a good tuple the factor at
$T=0$ is $N(\mathbf r(0),Y)$, which by the resultant formula
equals $\pm\ell^D\prod_z(F_n(z)-Y)$ over the roots $z$ of
$P_0(\mathbf r(0),X_n)$. Here
$\ell\ne0$ is the leading coefficient of this polynomial.
This is nonzero, so it is the lowest coefficient of that factor. A bad
tuple contributes some nonzero polynomial in $Y$. Taking the product
proves the lemma. No genericity of the fibre over the origin is needed.
\end{proof}

\subsection{Proofs of Theorems~\ref{fixlist} and~\ref{fixpair}}\label{fixproofs}
\begin{proof}[Proof of Theorem~\ref{fixlist}]
The ideal and its generator are given by Lemma~\ref{transport}. By
Proposition~\ref{bounded} there is $E$ with $e_j\le E$ for all $j$.
Then \eqref{projformula} gives
$D^{n-1}/E\le\deg_iP_j\le D^{n-1}\deg_iP_0$. The total degree lies
between the largest partial degree and their sum. This proves
\eqref{listdegree}. Lemma~\ref{normlemma} gives \eqref{listupper}. If
$Q(\mathbf x_j)=0$, then $P_j$ divides $Q$, so $\deg Q\ge\deg P_j$.

It remains to bound $h([Q])$. Let $\epsilon$ and $W$ be as in
Lemma~\ref{smallpoints}. Let $W'\subset\mathbb A^{n-1}$ be the union of
the zero set of the leading coefficient of $P_0$ in $X_n$ and the
closure of the projection of $W$ that forgets $X_n$. It is a proper
closed subset, since $P_0$ involves $X_n$ and $\dim W\le n-2$. By
Lemma~\ref{atoms}, at least $(1-o(1))D^{n-1}$ root tuples
$\mathbf r$, counted with multiplicity, lie outside $W'$. They are
good. For each of them, $P_0(\mathbf r,X_n)$ has degree
$\deg_nP_0$. Let $z$ be one of its roots. The point
$\mathbf y=(\mathbf r,z)$ lies on $\mathcal V_0(\Qbar)$ and
outside $W$. Its image is
$\Phi^{\circ j}(\mathbf y)=(0,\ldots,0,F_n(z))$. So
\[
 \hat h_{f_n}(F_n(z))=D\sum_i\hat h_{f_i}(y_i)-\sum_{i<n}\hat h_{f_i}(0)
 \ge\epsilon D-c_3,
\]
and $h(F_n(z))\ge\epsilon D-c_4$. These are at least
$(1-o(1))D^{n-1}\deg_nP_0$ roots of \eqref{goodproduct}, counted with
multiplicity.

By Lemmas~\ref{normlemma} and~\ref{initial},
${\rm in}(\mathcal N_j)=c_j\,{\rm in}(P_j)^{e_j}$ is divisible by
\eqref{goodproduct}. A root of multiplicity $\mu$ in
\eqref{goodproduct} is a root of ${\rm in}(P_j)$ of multiplicity at
least $\mu/e_j$. So ${\rm in}(P_j)$ has at least
$b=(1-o(1))D^{n-1}\deg_nP_0/E$ roots, counted with multiplicity, of
height at least $\epsilon D-c_4$. Since $Q=P_jG$ for some $G$, we have
${\rm in}(Q)={\rm in}(P_j)\,{\rm in}(G)$, and these roots form a
submultiset of the roots of ${\rm in}(Q)$. Lemma~\ref{jensen} gives
\[
 b(\epsilon D-c_4)\le h([{\rm in}(Q)])+(b+1)\log2\le h([Q])+(b+1)\log2 .
\]
For large $j$ this gives $h([Q])\ge c_1D^n$ after decreasing $c_1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fixpair}]
Since $\psi_i(a^{d^j})=f_i^{\circ j}(\psi_i(a))$, the number
$\psi_i(a)$ is algebraic if and only if $\psi_i(a^{d^j})$ is. For large
$j$ the algebraic number $a^{d^j}$ has large modulus, and Becker and
Bergweiler \cite[Theorem~2]{BB} show that $\psi_i(a^{d^j})$ is transcendental. So
$\psi_1(a)$ and $\psi_2(a)$ are transcendental. If they are
algebraically independent over $\Qbar$, then so are the coordinates of
$\mathbf x_j$ by Lemma~\ref{transport}, and no nonzero $Q$ vanishes at
$\mathbf x_j$. Otherwise $\mathbf x_0$ is minimally dependent, and
\eqref{listlower} with $n=2$ gives \eqref{pairheight}.
\end{proof}

\subsection{Comparison points and the remaining estimate}\label{fixgap}
The proofs above do not use the value of a relation anywhere. We now
evaluate a hypothetical relation at explicit algebraic points near
$\mathbf x_0$. Let $a\in\mathcal Z$ be algebraic. Write
$f_i(X)=X^d+\sum_{k=1}^da_{ik}X^{d-k}$ as in Section~\ref{invgerms}. The
functional equation of $\phi_i$ gives
$\phi_i(X)=X+\gamma_i+O(X^{-1})$ with $\gamma_i=a_{i1}/d\in K$. Fix an
index $l$. For $D=d^j$ put $t_D=a^{-D}$, $b_i=-\gamma_i$ for $i\ne l$
and $b_l=1-\gamma_l$. For large $j$ put
\begin{equation}\label{comparisonpoints}
 z_{i,D}=\psi_i\Bigl(a\exp\Bigl(\frac1D\log\bigl(t_D\,\phi_i(t_D^{-1}+b_i)\bigr)\Bigr)\Bigr),
 \qquad\mathbf z_D=(z_{1,D},\ldots,z_{n,D}),
\end{equation}
with the principal branch of the logarithm. Its argument is
$1+O(t_D)$.

\begin{proposition}\label{comparison}
Let $f_1,\ldots,f_n$ satisfy the hypotheses of
Theorem~\ref{inverseorder}, let $a\in\mathcal Z$ be algebraic, and fix
$l$. For large $j$ the numbers $z_{i,D}$ are algebraic, with
$f_i^{\circ j}(z_{i,D})=a^D+b_i$, $[K(a,\mathbf z_D):K(a)]\le D^n$ and
$h(z_{i,D})\le c$ for a constant $c$ independent of $j$. Suppose that
$\mathbf x_0$ is minimally dependent, with irreducible relation $P=P_0$.
Then $\partial P/\partial X_l$ does not vanish at $\mathbf x_0$, and
\begin{equation}\label{nearvalue}
 P(\mathbf z_D)=a\,\psi_l'(a)\,\frac{\partial P}{\partial X_l}(\mathbf x_0)
 \,\frac{t_D}{D}+O\Bigl(\frac{|t_D|^2}D\Bigr).
\end{equation}
In particular $P(\mathbf z_D)\ne0$ and
$\log|P(\mathbf z_D)|=-D\log|a|-\log D+O(1)$. The product formula gives
only $\log|P(\mathbf z_D)|\ge-c'D^n$.
\end{proposition}

\begin{proof}
Put $w_i=a\exp(D^{-1}\log(t_D\phi_i(t_D^{-1}+b_i)))$. For large $j$ it
lies in $\mathcal Z$, and $w_i^D=a^Dt_D\phi_i(a^D+b_i)=\phi_i(a^D+b_i)$.
Hence $f_i^{\circ j}(z_{i,D})=\psi_i(w_i^D)=a^D+b_i$. So $z_{i,D}$ is a
root of a polynomial of degree $D$ over $K(a)$, which gives the degree
bound. For the height,
\[
 h(z_{i,D})\le\hat h_{f_i}(z_{i,D})+c_{f_i}
 =\frac{\hat h_{f_i}(a^D+b_i)}{D}+c_{f_i}
 \le\frac{Dh(a)+h(b_i)+\log2+c_{f_i}}D+c_{f_i}.
\]

Next, $t\phi_i(t^{-1}+b_i)=1+(b_i+\gamma_i)t+O(t^2)$. Taking the
logarithm, dividing by $D$ and exponentiating gives
$w_i=a+a(b_i+\gamma_i)t_D/D+O(|t_D|^2/D)$. Taylor's formula for
$\psi_i$ at $a$ gives
\[
 z_{i,D}=\psi_i(a)+a\psi_i'(a)(b_i+\gamma_i)\frac{t_D}D+O\Bigl(\frac{|t_D|^2}D\Bigr).
\]
By the choice of the $b_i$, only the coordinate $l$ moves to first
order, by $a\psi_l'(a)t_D/D$. Since $P(\mathbf x_0)=0$, Taylor's formula
for $P$ gives \eqref{nearvalue}. The partial derivative
$\partial P/\partial X_l$ is a nonzero polynomial, because $P$ involves
$X_l$, and its degree is smaller than that of $P$. So it is not in the
ideal $(P)$ and does not vanish at $\mathbf x_0$. Also
$\psi_l'(a)\ne0$, since $\psi_l$ is injective on $\mathcal Z$. The
asymptotic formula for the logarithm follows from $|t_D|=|a|^{-D}$.

Choose a number field \(K_0\supset K\) containing the coefficients of \(P\). Then \(P(\mathbf z_D)\) lies in a field of degree at most \([K_0(a):\mathbb Q]D^n\) and has bounded height, so the product formula gives the claimed lower bound.
\end{proof}

The gap between $-c'D^n$ and the true size $-D\log|a|-\log D+O(1)$ is
the obstruction. For two maps the following problem asks for a bound
linear in $D$ with a constant slightly better than $\log|a|$.

\begin{problem}\label{pairproblem}
Let $f_1,f_2$ satisfy the hypotheses of Theorem~\ref{inverseorder}, and
let $a\in\mathcal Z$ be algebraic. Show that for every irreducible
$P\in\Qbar[X_1,X_2]$ involving both variables there are
$l\in\{1,2\}$, $\delta>0$ and infinitely many $j$ such that the points
\eqref{comparisonpoints} satisfy $P(\mathbf z_D)\ne0$ and
\[
 \log|P(\mathbf z_D)|\ge-(\log|a|-\delta)D .
\]
\end{problem}

A positive answer would settle the case $n=2$ of Nguyen's
Question~6.1. Indeed, if $\psi_1(a)$ and $\psi_2(a)$ were dependent,
then $\mathbf x_0$ would be minimally dependent, as in the proof of
Theorem~\ref{fixpair}, and \eqref{nearvalue} for its relation would
contradict the bound. Conversely, if the two values are independent,
then $P(\mathbf z_D)\to P(\mathbf x_0)\ne0$ for every $P$, and the bound
holds with any $\delta<\log|a|$. So Problem~\ref{pairproblem} is equivalent to the independence of $\psi_1(a)$ and $\psi_2(a)$. The assertion for all algebraic \(a\in\mathcal Z\) is equivalent to the assertion for all algebraic arguments of sufficiently large modulus, because every such orbit reaches arbitrarily large modulus and Lemma~\ref{transport} preserves algebraic independence. It is a
reformulation, not a reduction to an easier statement. Its interest is
its form. The numbers $\mathbf z_D$ are explicit algebraic points of
bounded height in fields of degree at most $D^2$ over $K(a)$, and the
polynomial $P$ is fixed. The problem asks for a separation estimate
linear in $D$, where the product formula gives a quadratic one. For $n$
values the product formula gives $D^n$ against the same linear target.
The degree and height bounds of Theorem~\ref{fixlist} do not provide
this improvement.

\section{Inverse values at rational powers}\label{ratsec}
Section~\ref{invsec} treats several maps at one argument. We now return to
one map and ask how well algebraic numbers approximate an inverse value at
a power of a B\"ottcher value. Let $x$ be a positive algebraic number in
the exterior chart and put $w=\phi(x)$. Take a positive algebraic number
$\gamma$ and a rational exponent $\vartheta=p/q$. Consider the point
$Y$ whose coordinate is $\gamma w^{\vartheta}$. For $\gamma=1$ and
$\vartheta=d$ we have $Y=f(x)$, and for $\vartheta=1/d$ the point $Y$ is
a preimage of $x$ when it is defined. More generally $Y$ is algebraic
when $\gamma=1$ and $\vartheta$ or $1/\vartheta$ is the degree of a
polynomial commuting with an iterate of $f$. Theorem~\ref{inversepowers}
shows that these are the only algebraic values. This part follows from Nguyen \cite{Ng} and the classification of invariant curves \cite{MS}. The lower bound is new. In every other case it
bounds from below the distance of $Y$ to every algebraic number, with a
dependence on $p$, $q$ and on the degree and height of the algebraic
number. The exponent is rational. Algebraic irrational exponents, as in the
Gelfond--Schneider theorem, are not covered.

The result is a consequence of the forward measure. If an algebraic
number $y$ is close to $Y$, then $\phi(y)$ is close to $\gamma w^\vartheta$.
The two algebraic points $x$ and $y$ then satisfy an approximate
multiplicative relation between their coordinates. When the orbit of the
pair $(x,y)$ is Zariski dense, Theorem~\ref{uniform} excludes such a
relation. Since $y$ varies, the version of Theorem~\ref{uniform}
uniform in the starting points is needed. When the orbit is not dense,
the classification of invariant curves leaves only the exceptional
cases.

\subsection{Statement}\label{ratstatement}
Let $f\in(\Qbar\cap\R)[X]$ be monic of degree $d\ge2$, and suppose that
$f$ is not exceptional. Write $\phi$ for its normalized coordinate and
$\psi$ for the inverse. We use the positive exterior branches on
invariant neighborhoods of infinity. The coordinate is positive there,
and the arguments of $\psi$ exceed $1$. Powers of positive real numbers
use the real logarithm. Let $\mathcal D_f$ be the set of degrees of all
nonconstant monic polynomials over $\C$ that commute with $f^{\circ m}$
for some $m\ge1$, including the identity. Put
\[
 \mathcal E_f=\mathcal D_f\cup\{1/k:k\in\mathcal D_f\}.
\]
All heights are absolute logarithmic Weil heights. For a polynomial we
use the projective height of the coefficient vector. For $y\in\Qbar$ put
$\Delta_y=[\Q(y):\Q]$.

\begin{theorem}\label{inversepowers}
Fix a positive algebraic number $x$ in the exterior chart and put
$w=\phi(x)>1$. Fix a positive algebraic number $\gamma$. Fix compact
intervals $I\subset(0,\infty)$ and $J\subset(1,\infty)$, with $J$ in the
positive inverse chart. For coprime positive integers $p,q$ with
$\vartheta=p/q\in I$ and $z_0=\gamma w^\vartheta\in J$ put
$Y=\psi(z_0)$. Then
\begin{equation}\label{exceptional}
 Y\in\Qbar\quad\Longleftrightarrow\quad\gamma=1\ \text{and}\
 \vartheta\in\mathcal E_f .
\end{equation}
In every other case, simultaneously for every $y\in\Qbar$,
\begin{equation}\label{inversemeasure}
 \log|Y-y|\ge-C\bigl(2+p+q+\Delta_y(1+h(y))\bigr)^{45}.
\end{equation}
The constant depends only on $f,x,\gamma$ and the fixed ranges. It is
effective given rational bounds for the ranges, with the lower bound for
$J$ strictly greater than $1$.
\end{theorem}

Rational outer bounds need not assert that the inverse extends outside
its given domain. It suffices that the actual targets use the stated
branches. For example $\vartheta=3/2$ is never exceptional. An estimate
without the exclusions would fail even for nonexceptional polynomials,
by the cases $\gamma=1$, $\vartheta=d$ and $\vartheta=1/d$ above. The
hypothesis that $f$ is not exceptional is also needed. For $f=X^d$ the
coordinate and its inverse are the identity, so $Y=\gamma x^\vartheta$ is
algebraic for $\vartheta=1$ and every algebraic $\gamma$. The theorem
concerns rational exponents and algebraic scalars. It makes no assertion
about an algebraic irrational exponent or a repelling fixed point.

\subsection{A uniform passage to large positive arguments}\label{ratlarge}
We make the compactness effective. We use the local construction of
Section~\ref{local} at the real place, with $\rho=\rho_*$. This is an
effective radius $0<\rho\le1/8$ with
\[
 B(z)=1/\phi(1/z),\qquad |B(z)/z-1|\le1/9\quad(|z|\le\rho).
\]
The inverse $A$ of $B$ is holomorphic on $|z|<\rho/2$, with
$|A(z)|\le2|z|$. Hence for $v>2/\rho$ the identity $B(A(1/v))=1/v$
gives
\begin{equation}\label{psibounds}
 (8/9)v\le\psi(v)\le(10/9)v.
\end{equation}
For $t>10/\rho$ we have $(9/10)t\le\phi(t)\le(9/8)t$. The derivative
$\phi'$ is bounded effectively there by Cauchy's estimate applied to
$z/B(z)$ on the disk, since $\phi(t)=t\,(z/B(z))|_{z=1/t}$.

Fix $j_0\ge0$, put $M=d^{j_0}$, and set
\[
 a=f^{\circ j_0}(x),\qquad W_0=\phi(a)=w^M,\qquad
 b_*=f^{\circ j_0}(Y)=\psi(z_0^M).
\]
We arrange $a>40/\rho$ and $(\inf J)^M>50/\rho$. The first condition
follows by escape and uses only algebraic comparisons. The second uses a
rational lower bound for $\inf J$. By \eqref{psibounds}, $a$ and $b_*$
belong to a fixed effective closed interval in $(30/\rho,\infty)$.
Increase its upper bound to include $2a$. Choose a closed interval
$\Xi_+\subset(20/\rho,\infty)$ with rational endpoints that contains this
entire interval with margin at least $1$. Then
\begin{equation}\label{doublebounds}
 1<\frac{\log\phi(2a)}{\log W_0}<2
\end{equation}
by the bounds for $\phi$.

The ordinary root bound for the monic polynomial $f^{\circ j_0}(X)-b_*$
gives an effective bound for $|Y|$. Bound the derivative of
$f^{\circ j_0}$ on the resulting real interval enlarged by $1$. There are
effective constants $0<\epsilon\le1$ and $C_1$ such that for every real
algebraic $y$ with $|y-Y|<\epsilon$, writing $b=f^{\circ j_0}(y)$ and
$V=\phi(b)$, we have
\begin{equation}\label{closeaway}
 b\in \Xi_+,\quad |V-z_0^M|\le C_1|y-Y|,\quad h(b)\le C_1(1+h(y)),\quad
 [\Q(f,x,\gamma,b):\Q]\le C_1\Delta_y .
\end{equation}
The last two estimates use the elementary height bound for polynomial
values and field inclusion, with $\Q(f)$ the coefficient field. The
argument uses no lower bound for $\psi'$ near the inner boundary of a
maximal chart.

\subsection{Pairs that are not dense}\label{ratnondense}
\begin{lemma}\label{nondense}
Suppose that $a,b\in \Xi_+$ and that the forward orbit of $(a,b)$ under
$(f,f)$ is not Zariski dense in the plane. Then
\begin{equation}\label{ratiodegree}
 \frac{\log\phi(b)}{\log\phi(a)}\in\mathcal E_f .
\end{equation}
In particular the pair $(a,2a)$ of \eqref{doublebounds} is dense.
\end{lemma}

\begin{proof}
Both forward coordinates tend to positive infinity. The Zariski closures
of the orbit tails stabilize. Their common value is a union of curves,
possibly with isolated points. The split map is finite, so it maps the
stabilized closure onto itself and permutes its curve components. By
escape, the orbit eventually avoids all isolated points and all
components with a constant projection. Choose a tail point on a curve
$\Gamma$ with both projections dominant. Some iterate $(h,h)$ with
$h=f^{\circ m}$ fixes $\Gamma$.

The iterate $h$ is not exceptional. Suppose that an affine conjugation
takes $h$ to a power or to a signed Chebyshev polynomial. It takes $f$
to a polynomial $g$ that commutes with the resulting map $H_0$ of degree
$d^m$. For a power, $g(z^{d^m})=g(z)^{d^m}$ forces a monomial, by
comparing the highest term and the first lower nonzero term. For
$H_0=\delta C_{d^m}$ with $\delta=\pm1$, put $J_0(z)=z+z^{-1}$. Near
infinity choose the Laurent germ $G\sim cz^d$ with
$J_0(G(z))=g(J_0(z))$. Commutation gives
$G(\delta z^{d^m})=\delta G(z)^{d^m}$, since both sides tend to infinity
and have the same image under $J_0$. After the leading term, a first
relative correction of order $z^{-l}$ on the right has no counterpart on
the left. Thus $G=cz^d$. The invariance of $g(J_0(z))$ under
$z\mapsto1/z$ gives $c=c^{-1}$, so $g=\pm C_d$. Both alternatives
contradict the assumption that $f$ is not exceptional.

By Medvedev and Scanlon \cite[Theorem~6.24]{MS}, $\Gamma$ is the graph,
in one orientation, of a polynomial $g$. The graph is invariant under
$(h,h)$, so $h\circ g=g\circ h$. Put $k=\deg g$. In exterior coordinates
the germ $G=\phi\circ g\circ\psi$ satisfies $G(z^{d^m})=G(z)^{d^m}$. The
same Laurent comparison gives
\begin{equation}\label{graphpower}
 G(z)=\zeta z^k,\qquad\zeta^{d^m-1}=1 .
\end{equation}
Its leading coefficient equals that of $g$. Along the chosen
subsequence of tail points in $\Gamma$, both coordinates and both
exterior values are eventually positive. Hence \eqref{graphpower}
forces $\zeta=1$, and $g$ is monic. Taking logarithms cancels the common
iterate degree and gives \eqref{ratiodegree} with $k$ or its
reciprocal. By \eqref{doublebounds} the ratio for the pair $(a,2a)$ lies
in $(1,2)$, and $\mathcal E_f$ has no element there. So this pair is
dense.
\end{proof}

Every polynomial $g$ in \eqref{graphpower} is defined over $\Qbar$.
Indeed $g(X)=\psi(\zeta\phi(X)^k)$ near infinity, and both normalized
Laurent series have algebraic coefficients by the local construction.
Suppose that $\gamma=1$ and $\vartheta=k\in\mathcal D_f$, and take a
corresponding monic $g$. At every sufficiently large common iterate $j$,
\eqref{graphpower} gives
\[
 f^{\circ j}(Y)=g(f^{\circ j}(x)).
\]
For $\vartheta=1/k$ reverse the equation. In both cases $Y$ solves a
nonconstant polynomial equation with algebraic coefficients. This proves
the implication from right to left in \eqref{exceptional}. The converse
follows from \eqref{inversemeasure}, without a further transcendence
theorem.

\subsection{Dense pairs}\label{ratdense}
The next proposition lets both algebraic starting points vary. We use it
for the pair $(x,y)$ and once for the fixed pair of \eqref{doublebounds}.
It is the case of Theorem~\ref{uniform} for two equal maps and positive
values.

\begin{proposition}\label{densepair}
Let $f$ be as in Theorem~\ref{inversepowers}. Let $K$ be a real number
field containing its coefficients and let $\Xi_+$ be an interval as in
Section~\ref{ratlarge}. For algebraic $a,b\in \Xi_+$ with dense orbit under
$(f,f)$, integers $(m,n)\ne(0,0)$ and nonzero $\beta\in\Qbar$ put
\[
 L=[K(a,b,\beta):\Q],\qquad h_{ab}=1+h(a)+h(b),\qquad
 S=2+|m|+|n|+h(\beta)+L\,h_{ab} .
\]
Then there is an effective constant $C$, depending only on $f,K,\Xi_+$,
such that
\begin{equation}\label{densebound}
 \log\bigl|\phi(a)^m\phi(b)^n-\beta\bigr|\ge-CS^{45}.
\end{equation}
\end{proposition}

\begin{proof}
We apply Theorem~\ref{uniform} with $g=f$, with $\kappa=0$ and
with the values $w=\phi(a)$ and $v=\phi(b)$. The hypotheses hold. The
polynomial $f$ is not exceptional. The orbit pair is dense by assumption.
Since $a,b>20/\rho$ we have $|x_0|,|y_0|>10/\rho_*$, so both orbits stay
in the exterior chart and escape. Also $w,v>0$ satisfy \eqref{values} for
$\kappa=0$. The rate bounds \eqref{ratebounds} hold with
$\lambda_0=\log(9\inf \Xi_+/10)>0$ and $\lambda_1=\log(9\sup \Xi_+/8)$, by the
bounds for $\phi$ in Section~\ref{ratlarge}. The fixed data
$K,f,\kappa,\lambda_0,\lambda_1$ and the radii depend only on $f$, $K$ and
$\Xi_+$. They do not depend on $a$, $b$, $m$, $n$ or $\beta$, and neither
does the constant in Theorem~\ref{uniform}.
Theorem~\ref{uniform} gives
\[
 \log|w^mv^n-\beta|\ge-C\,T^9\Lambda^{36},\qquad
 T=2+|m|+|n|+h(\beta),\quad\Lambda=L\,h_{ab} .
\]
Since $T\le S$ and $\Lambda\le S$, the right side is at least $-CS^{45}$.
\end{proof}

\subsection{Proof of Theorem~\ref{inversepowers}}\label{ratproof}
Assume that the condition on the right of \eqref{exceptional} fails. Put
$S_y=2+p+q+\Delta_y(1+h(y))$. If $y$ is not real, then $2|Y-y|\ge|y-\bar y|$.
The number $y-\bar y$ is nonzero of degree at most $\Delta_y^2$, and
\[
 \log|y-\bar y|\ge-\Delta_y^2\bigl(2h(y)+\log2\bigr)
\]
by the product formula. This implies \eqref{inversemeasure}. A distance
at least $\epsilon$ also suffices, after a fixed enlargement of the
constant. We can therefore assume that $y$ is real and use the numbers
$b,V$ of \eqref{closeaway}.

Put $\eta=\gamma^{Mq}$. Since $(z_0^M)^qW_0^{-p}=\eta$,
\begin{equation}\label{rattransfer}
 \bigl|V^qW_0^{-p}-\eta\bigr|=W_0^{-p}\bigl|V^q-(z_0^M)^q\bigr|
 \le\exp\bigl(C_8(1+p+q)\bigr)\,|Y-y| .
\end{equation}
We used \eqref{closeaway} and the bound $q\max(V,z_0^M)^{q-1}$ for the
difference quotient. Both bases have a fixed effective upper bound.
It suffices to bound the left side of \eqref{rattransfer} from below by
$\exp(-C_9S_y^{45})$. This is an inequality of absolute values, so no
nonvanishing at $Y=y$ is assumed.

\emph{Dense pair.} Suppose that $(a,b)$ has dense orbit. Apply
Proposition~\ref{densepair} with $(m,n)=(-p,q)$ and $\beta=\eta$.
Take $K$ to contain the coefficients of $f$, $x$ and $\gamma$. Then
$\eta\in K$ and $h(\eta)=Mq\,h(\gamma)$. By \eqref{closeaway},
\[
 [K(a,b,\eta):\Q]\le[K:\Q]\Delta_y,\qquad 1+h(a)+h(b)\ll1+h(y).
\]
Hence $S\ll S_y$, which gives the required lower bound.

\emph{Pair that is not dense.} By Lemma~\ref{nondense},
$e=\log V/\log W_0\in\mathcal E_f$. Write $e=A/B$ with positive coprime
integers $A,B$. One of $A,B$ equals $1$. Both are bounded by an effective
constant, since the logarithms of $\phi$ on $\Xi_+$ are bounded above and
away from zero. No algorithm for the commuting polynomials is needed.

Suppose first that $e=\vartheta$. Then $V^qW_0^{-p}=1$, and the
exclusion gives $\gamma\ne1$. The distance from $1$ to $\gamma^{Mq}$ is
at least $|1-\gamma^M|>0$. Otherwise $Aq-Bp\ne0$ and
\[
 (V^qW_0^{-p})^B=W_0^{Aq-Bp},\qquad\eta^B=\gamma^{MqB}.
\]
Apply Proposition~\ref{densepair} to the fixed dense pair $(a,2a)$ of
Lemma~\ref{nondense}, with exponents $(Aq-Bp,0)$ and the number
$\eta^B$. The field degree is fixed, and $h(\eta^B)=MqB\,h(\gamma)$.
Hence $S\ll2+p+q$, and
\[
 \bigl|(V^qW_0^{-p})^B-\eta^B\bigr|\ge\exp\bigl(-C_{10}(2+p+q)^{45}\bigr).
\]
For nonnegative $u,v$ we have
$|u^B-v^B|\le B\max(1,u,v)^{B-1}|u-v|$. Here the logarithm of the factor
before $|u-v|$ is $O(1+p+q)$, since $B$ is bounded. This gives the same
lower bound as in the dense case.

Combining the two cases with \eqref{rattransfer} proves
\eqref{inversemeasure} for all algebraic $y$. In particular $Y$ is not
algebraic in these cases. Together with Section~\ref{ratnondense} this
proves \eqref{exceptional}. \qed

The character estimate applies because a rational power permits a
comparison after an integer power $q$. Ordinary rational approximation to
an algebraic irrational exponent does not give the exponentially small
error that the comparison needs. The proof uses polynomial iteration, the
two-value measure of Section~\ref{finish} and the classification of
invariant curves.

\section*{Use of AI}
The author posed the problems, directed the work and is responsible
for the results. The project used Claude Opus 5.5, Claude Sonnet 5.5
and Claude Haiku 5.5 from Anthropic in Claude Code. It also used
GPT-6.2 Sol and GPT-6.3 Astra from OpenAI in Codex.

\let\originalbibitem\bibitem
\renewcommand{\bibitem}{\rightskip=0pt plus 2em\relax\originalbibitem}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}